\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{setspace,enumitem,needspace,booktabs,placeins,xcolor,longtable}
\usepackage[unicode,colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}{.9\baselineskip}{.25\baselineskip}{\normalfont\bfseries}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{\z@}{.7\baselineskip}{.2\baselineskip}{\normalfont\itshape}}
\makeatother
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Sph}{\mathbb S^{d-1}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\DeclareEquation}[2]{\expandafter\def\csname formula:#1\endcsname{#2}}
\newcommand{\Equation}[1]{\begin{equation}\label{#1}\csname formula:#1\endcsname\end{equation}}
\DeclareEquation{eq:delta}{\delta(f)=\inf_{\theta\in\R,\,y\in\R^d}\norm{f-e^{i\theta}e^{iy\cdot\omega}}_{L^2(\mu)}.}
\DeclareEquation{eq:stability}{1-\frac{\norm{E f}_q^q}{M_q}\ge\frac1{16}\min\{q\delta(f)^2,1\}.}
\DeclareEquation{eq:restriction}{\norm{\widehat h|_{\Sph}}_{L^{p'}(\mu)}\le M_q^{1/q}\norm h_{L^{q'}(\R^d)}.}
\DeclareEquation{eq:region}{(1/p,1/q)\in(0,\tfrac12]\times(0,1/P_d^{\mathrm{stab}}].}
\DeclareEquation{eq:bessel}{\phi(r)=2^\nu\Gamma(\nu+1)r^{-\nu}J_\nu(r),\qquad \nu=d/2-1.}
\DeclareEquation{eq:phi-local}{\phi(r)\ge1-\frac{r^2}{2d}\ge\frac34,\qquad \phi(r)^2\le1-\frac{r^2}{2d}\qquad(0\le r\le1).}
\DeclareEquation{eq:gap}{\sup_{r\ge1}|\phi(r)|=1-\gamma_d<1.}
\DeclareEquation{eq:envelope}{|\phi(r)|\le\min\{1,B_dr^{-(d-1)/2}\}\qquad(r>0).}
\DeclareEquation{eq:moment-upper}{M_s\le v_d B_d^{2d/(d-1)}\frac{s(d-1)}{s(d-1)-2d}<\infty\qquad\left(s>\frac{2d}{d-1}\right).}
\DeclareEquation{eq:finite}{\norm{E f}_Q^Q\le M_{Q/2}\norm f_2^Q.}
\DeclareEquation{eq:interpolation}{\norm{E f}_q^q\le\norm{E f}_\infty^{q-Q}M_{Q/2}\norm f_2^Q\qquad(q>Q).}
\DeclareEquation{eq:Q}{Q_d=\frac{6d}{d-1},\qquad M_{Q_d/2}\le3v_dB_d^{2d/(d-1)}.}
\DeclareEquation{eq:moment-lower}{M_q\ge\frac{v_d}{2}\left(\frac dq\right)^{d/2}\qquad(q\ge\max\{d,Q_d\}).}
\DeclareEquation{eq:distance}{\delta(f)^2=2(1-a),\qquad a=\norm{E f}_\infty\in(0,1].}
\DeclareEquation{eq:complex-moments}{\int f\dd\mu=a>0,\qquad\Ima\int\omega f(\omega)\dd\mu(\omega)=0.}
\DeclareEquation{eq:coordinates}{f=\frac{1+tg}{\sqrt{1+t^2}},\qquad t=\sqrt{a^{-2}-1}>0.}
\DeclareEquation{eq:g}{\norm g_2=1,\qquad\int g\dd\mu=0,\qquad\Ima\int\omega g(\omega)\dd\mu(\omega)=0.}
\DeclareEquation{eq:tau}{\tau_d=\min\left\{\frac1{12d},\frac{\gamma_d}{2}\right\}>0.}
\DeclareEquation{eq:local}{\frac{H_q(t)}{(1+t^2)^{q/2}}\le e^{-qt^2/8}\qquad(0\le t\le\tau_d).}
\DeclareEquation{eq:local-stability}{1-\frac{\norm{E f}_q^q}{M_q}\ge\frac1{16}\min\{q\delta(f)^2,1\}\quad\text{if }\norm{E f}_\infty\ge(1+\tau_d^2)^{-1/2}.}
\DeclareEquation{eq:far}{\frac{\norm{E f}_q^q}{M_q}\le\frac12\quad\text{if }\norm{E f}_\infty\le(1+\tau_d^2)^{-1/2}.}
\DeclareEquation{eq:far-decay}{\frac{\norm{E f}_q^q}{M_q}\le C_dq^{d/2}e^{-q\tau_d^2/8}\qquad(q\ge\max\{d,2Q_d\}).}
\DeclareEquation{eq:uniform}{H_q(0)=1,\qquad H_q'(0)=0,\qquad 0\le H_q''(t)\le K_d\quad(|t|\le\tau_d).}
\DeclareEquation{eq:taylor}{H_q(t)\le1+\frac{K_d}{2}t^2\qquad(|t|\le\tau_d).}
\DeclareEquation{eq:G}{|G(x)|\le|x|,\qquad |\Rea G(x)|\le\frac{|x|^2}{2},\qquad |G(x)|\le1.}
\DeclareEquation{eq:scalar}{\begin{split}
\frac{\dd^2}{\dd t^2}|z+tw|^q={}&q|z+tw|^{q-2}|w|^2\\
&+q(q-2)|z+tw|^{q-4}\bigl(\Rea((z+tw)\overline w)\bigr)^2.
\end{split}}
\DeclareEquation{eq:core-envelope}{|\phi+tG|^2\le1-\frac{r^2}{3d},\qquad |\Rea((\phi+tG)\overline G)|\le r^2\quad(r=|x|\le1).}
\DeclareEquation{eq:core-hessian}{\frac{\dd^2}{\dd t^2}|\phi(x)+tG(x)|^q\le(qr^2+q^2r^4)e^{-qr^2/(12d)}\quad(r\le1,\ q\ge8).}
\DeclareEquation{eq:tail-hessian}{\frac1{M_q}\int_{|x|\ge1}\frac{\dd^2}{\dd t^2}|\phi+tG|^q\dd x\le C_dq^{d/2+2}(1-\gamma_d/2)^{q-Q_d}.}
\DeclareEquation{eq:extension}{Ef(x)=\int_{\Sph}e^{-ix\cdot\omega}f(\omega)\dd\mu(\omega).}
\DeclareEquation{eq:J}{M_q=\int_{\R^d}\abs{\phi(x)}^q\dd x.}
\DeclareEquation{eq:finite-input}{\int_{\R^d}\abs{Ef}^Q\dd x\le(2\pi d)^m U\norm f_2^Q.}
\DeclareEquation{eq:c}{c=1-\frac{d+1}{2(d+2)}s-2\alpha\tau-\alpha^2\tau^2s.}
\DeclareEquation{eq:b-property}{\sup_{r\ge R}\abs{\phi(r)}\le b<1.}
\DeclareEquation{eq:rho}{\rho=b+\tau\sqrt{1-b^2},}
\DeclareEquation{eq:beta}{\beta=\begin{cases}
 (m+1)/2,&d\text{ even},\\
 (m+1)/2+1/(8m),&d\text{ odd}.
 \end{cases}}
\DeclareEquation{eq:K}{K=\frac d{d+2}c^{-m-2}.}
\DeclareEquation{eq:T}{T(q)=U_t(1+\tau^2)^{(Q_t-2)/2}(q+\beta)^m
                   q(q-1)\rho^{q-Q_t}.}
\DeclareEquation{eq:A}{A(q)=U_o(q+\beta)^m(1+\tau^2)^{-(q-Q_o)/2}.}
\DeclareEquation{eq:tail-mono}{\frac1P+\frac1{P-1}+\frac m{P+\beta}\le-\log\rho,}
\DeclareEquation{eq:out-mono}{\frac m{P+\beta}\le\frac12\log(1+\tau^2).}
\DeclareEquation{eq:local-check}{K+T(P)\le P}
\DeclareEquation{eq:out-check}{A(P)\le1.}
\DeclareEquation{eq:entrance-check}{P\ge12,\qquad P\ge3+\frac{c_d}{\tau^2}.}
\DeclareEquation{eq:moments}{\int u^2\dd\mu=\frac1d,
 \qquad
 \int u^4\dd\mu=\frac3{d(d+2)}.}
\DeclareEquation{eq:phi-lower}{\phi(r)\ge1-\frac{r^2}{2d}.}
\DeclareEquation{eq:phi-square}{\phi(r)^2\le1-\frac{r^2}d+
                  \frac{d+1}{2d^2(d+2)}r^4.}
\DeclareEquation{eq:moment-exact}{M_q\ge(2\pi d)^m\frac{\Gamma(q+1)}{\Gamma(q+m+1)}.}
\DeclareEquation{eq:moment}{M_q\ge\frac{(2\pi d)^m}{(q+\beta)^m}.}
\DeclareEquation{eq:gamma-upper}{\frac{\Gamma(x+1/2)}{\Gamma(x)}\le\sqrt x
 \qquad(x>0).}
\DeclareEquation{eq:b}{b^2=1-\frac{d-1}{d^2}
 \left[R^2-\frac{R^4}{2(d+2)}+\frac{R^6}{12(d+2)^2}\right].}
\DeclareEquation{eq:circle-decay}{\abs{\phi(r)}^2\le\frac3{4r}\qquad(r\ge1).}
\DeclareEquation{eq:ode}{\phi''+\frac{d-1}{r}\phi'+\phi=0\qquad(r>0)}
\DeclareEquation{eq:energy}{\frac{\dd}{\dd r}(\phi^2+\phi'^2)
 =-\frac{2(d-1)}r\phi'^2.}
\DeclareEquation{eq:hermitian}{f(-\omega)=\overline{f(\omega)}.}
\DeclareEquation{eq:component-norms}{\norm{F_1}_2^2+\norm{F_2}_2^2=\norm f_2^2.}
\DeclareEquation{eq:minkowski}{\norm{Ef}_q^2
 =\norm{(EF_1)^2+(EF_2)^2}_{q/2}
 \le\norm{EF_1}_q^2+\norm{EF_2}_q^2.}
\DeclareEquation{eq:g-moments}{\int g\dd\mu=0,\qquad \int\omega g(\omega)\dd\mu(\omega)=0.}
\DeclareEquation{eq:H}{H_q(t)=\frac1{M_q}\int_{\R^d}\abs{W_t(x)}^q\dd x.}
\DeclareEquation{eq:H-initial}{H_q(0)=1,\qquad H_q'(0)=0.}
\DeclareEquation{eq:H-second}{0\le H_q''(t)\le K+T(q)\qquad(\abs t\le\tau).}
\DeclareEquation{eq:pointwise}{\abs{Eg(r\theta)}\le\alpha r^2/d,}
\DeclareEquation{eq:angular}{\int_{\Sph}\abs{Eg(r\theta)}^2\dd\mu(\theta)
 \le\frac{r^4}{d^2(d+2)^2}.}
\DeclareEquation{eq:projection}{\abs{Eg(x)}\le\sqrt{1-\phi(x)^2}.}
\DeclareEquation{eq:C-definition}{C(r)=1-\phi(r)^2-d\phi'(r)^2.}
\DeclareEquation{eq:C}{C(r)\le\frac{d-1}{2d^2(d+2)}r^4.}
\DeclareEquation{eq:core}{\frac1{M_q}\int_{\abs x\le R}\partial_t^2\abs{W_t(x)}^q\dd x
 \le K.}
\DeclareEquation{eq:scalar-hessian}{\partial_t^2\abs{W_t}^q=q(q-1)\abs{W_t}^{q-2}G^2,}
\DeclareEquation{eq:beta-core-integral}{\begin{split}
 &\int_{\abs x\le\sqrt{d/c}}\abs x^4
              (1-c\abs x^2/d)^{(q-2)/2}\dd x\\
 &\hspace{12mm}=\pi^m(d/c)^{m+2}
       \frac{\Gamma(m+2)\Gamma(q/2)}
            {\Gamma(m)\Gamma(q/2+m+2)}.
 \end{split}}
\DeclareEquation{eq:exactcore}{K D_m(q)\frac{q-1}{q+d+2},}
\DeclareEquation{eq:D}{D_m(q)=2^{-m}
 \frac{\Gamma(q+m+1)\Gamma(q/2+1)}
      {\Gamma(q+1)\Gamma(q/2+m+1)}.}
\DeclareEquation{eq:exterior-gap}{\abs{W_t(x)}\le\rho\qquad(\abs x\ge R).}
\DeclareEquation{eq:half-line}{K+T(q)\le P\le q,\qquad A(q)\le1
 \qquad(q\ge P).}
\DeclareEquation{eq:local-strict}{\frac{\norm{Ef}_q^q}{M_q}
 \le\frac{1+qt^2/2}{(1+t^2)^{q/2}}<1.}
\DeclareEquation{eq:publishedratio}{\frac{M_{u+2}}{M_u}>
 \frac{u+1}{u+2d-\mathbf1_{d=4}}.}
\DeclareEquation{eq:entrance}{t^2=a^{-2}-1<\frac{c_d}{q-3}.}
\DeclareEquation{eq:growth}{P_d=O\!\left(\frac{d^3}{\log d}\right)
 \qquad(d\to\infty).}
\DeclareEquation{eq:u6}{Q=6,\qquad
 U_6=\frac{2^{m-1}\Gamma(m)^2}
 {\sqrt\pi\,\Gamma(m-1/2)d^m},}
\DeclareEquation{eq:u8}{Q=8,\qquad
 U_8=\frac{2^{m+d-4}\Gamma(m)^3 B(m-1,d-2)}
 {\pi\,\Gamma(m-1/2)^2d^m},}
\DeclareEquation{eq:u4d}{Q=4d,\qquad U_{4d}=\frac2{\pi^m\Gamma(m+1)}.}
\DeclareEquation{eq:circleinputs}{(Q,U)=(12,3/8),\qquad (Q,U)=(16,1/5).}
\DeclareEquation{eq:convolution-density}{(\mu*\mu)(x)=\frac{a_d}{S_d}\abs x^{-1}
       (1-\abs x^2/4)^{(d-3)/2}\mathbf1_{\abs x<2}.}
\DeclareEquation{eq:potential}{\int_{\Sph}\abs{x-\omega}^{-1}\dd\mu(\omega)\le1.}
\DeclareEquation{eq:circle-moment}{M_z\le\pi\left[
 \frac{64}{15(z+1)}\bigl(1-(49/64)^{z+1}\bigr)
 +\frac{2(3/4)^{z/2}}{z/2-2}\right].}
\DeclareEquation{eq:sharp}{\boxed{\quad\norm{Ef}_{L^q(\R^d)}\le M_q^{1/q}\norm f_{L^2(\mu)}.\quad}}
\DeclareEquation{eq:equality}{f(\omega)=c e^{iy\cdot\omega}\quad\text{for $\mu$-almost every $\omega$},\qquad c\in\C\setminus\{0\},\quad y\in\R^d.}

\DeclareEquation{eq:input}{\norm{Ef}_{L^q(\R^d)}\le M_q^{1/q}\norm f_{L^p(\mu)}.}

\newif\ifoutline
\newif\ifgolden
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Herm}{\mathcal H}
\newcommand{\Z}{\mathbb Z}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\narrative}[1]{\ifoutline\else #1\fi}
\newenvironment{argument}{\ifoutline\begin{itemize}[leftmargin=1.1em]\fi}{\ifoutline\end{itemize}\fi}
\newcommand{\step}{\ifoutline\item\else\par\fi}
\newcommand{\gold}[1]{\ifgolden\item \textbf{Golden provenance:} #1\fi}

\begin{document}
\title[Sharp Fourier extension on spheres]{Sharp Fourier extension on spheres at large real exponents}
\author[R. Motta]{Ricardo Motta}
\address{BCAM -- Basque Center for Applied Mathematics, 48009 Bilbao, Spain; Universidad del Pa\'is Vasco / Euskal Herriko Unibertsitatea, 48080 Bilbao, Spain}
\email{rmachado@bcamath.org}
\author[J. P. G. Ramos]{Jo\~ao P. G. Ramos}
\address{IMPA -- Instituto Nacional de Matem\'atica Pura e Aplicada, Rio de Janeiro, Brazil}
\email{joao.ramos@impa.br}
\author[M. Sousa]{Mateus Sousa}
\address{BCAM -- Basque Center for Applied Mathematics, 48009 Bilbao, Spain}
\email{mcosta@bcamath.org}
\begin{abstract}
For the Fourier extension operator from the unit sphere in $\mathbb R^d$,
we prove that constant data maximize the $L^q$ norm among unit $L^2$ inputs
for all sufficiently large real $q$, with a quantitative deficit relative to
the family of modulations. In large dimensions one may take the sharpness
cutoff to be $\lceil4d^3/\log d\rceil$. A second argument gives lower cutoffs
in fixed dimensions. It uses the Euler--Lagrange equation to exclude
nonconstant maximizers on one interval of length two, then propagates the
sharp inequality by comparing the trace of a positive operator with the
contribution of the rotation and translation directions. This gives cutoffs
$6$ in dimension two, $4$ in dimensions four through seven, and $29/4$,
$17/2$ and $12$ in dimensions eight, nine and ten, respectively. In dimension
three the half-line starts at $4$ by the known results. Throughout the stated
ranges, all nonzero complex extremizers are scalar multiples of modulations
of the constant. We do not assert the quantitative deficit at the lower cutoffs.
\end{abstract}
\ifoutline
\ifgolden\thanks{Golden-provenance skeleton.}\else\thanks{Rigorous skeleton.}\fi
\fi
\maketitle

\section{Introduction}\label{sec:introduction}
\subsection{The problem and earlier results}
Let $d\ge2$ be the ambient dimension, and let $\mu$ denote the rotation-invariant
probability measure on the unit sphere $\Sph\subset\R^d$. The spherical Fourier
extension operator sends a density $f$ on the sphere to the function on $\R^d$
given by
\Equation{eq:extension}
The Stein--Tomas theorem \cite{Tomas75,Stein93} gives the $L^2(\mu)$ to
$L^q(\R^d)$ bound for $q\ge q_{\mathrm{ST}}:=2(d+1)/(d-1)$, which is the
optimal range for boundedness. We are interested here in a different
question: for which exponents does the constant function give the
\emph{best} bound?

There is a simple reason to expect constants to maximize for large $q$.
Indeed, $|Ef(x)|\le\|f\|_2$ by Cauchy--Schwarz, and equality at a point
$y$ means that $f(\omega)=ce^{iy\cdot\omega}$. Such a modulation translates
the extension of the constant. A finite $L^q$ norm, however, measures not
only the height of the maximum but also the volume on which the extension
is close to it. To use the $L^\infty$ observation one must rule out a
slightly lower peak that stays large on a larger set. We will make this
comparison quantitative and then ask how large $q$ needs to be in terms of $d$.

Let $\phi=E1$ and write
\Equation{eq:J}
for the comparison moment, finite for $q>2d/(d-1)$. Spatial norms use
Lebesgue measure; surface norms use $\mu$. We reserve $p$ for the input
exponent and $q$ for the output exponent. As usual, $C_d$ denotes a
positive constant depending only on $d$ and may change from line to line.

A preliminary question about the best constant is whether it is attained.
For finite $q>q_{\mathrm{ST}}$, Fanelli, Vega and Visciglia
\cite[Theorem~0.1]{FVV} prove existence and precompactness of normalized
maximizing sequences in $L^2$ modulo modulations. At the endpoint,
existence on $\mathbb S^2$ is due to Christ and Shao \cite{ChristShao}, and
on $\mathbb S^1$ to Shao \cite{ShaoCircle}. More generally, Frank, Lieb and
Sabin \cite[Theorem~1.1]{FLS} prove endpoint compactness modulo modulations
when the optimal extension moment is strictly larger than the concentration
threshold coming from two antipodal caps. They verify the strict comparison
in ambient dimensions two and three. These results do not by themselves
identify the maximizers.

At even output exponents, Plancherel expresses the extension moment in
terms of convolutions of surface measures. Foschi \cite{Foschi} used this
structure to show that constants maximize at $q=4$ on $\mathbb S^2$.
Together with the phase classification of Christ and Shao
\cite[Theorem~1.2]{ChristShaoPhase}, this identifies all complex maximizers
as scalar multiples of modulations. Carneiro and Oliveira e Silva
\cite[Theorem~1(a)]{COeS} extended the quartic result to ambient dimensions
four through seven.
Oliveira e Silva and Quilodr\'an \cite[Theorem~1.1 and Corollary~1.3]{OeSQ}
proved sharpness and classified the complex maximizers for all even
$q\ge6$ in dimensions three through seven. For $d\ge3$, Carneiro, Negro and
Oliveira e Silva \cite{CNO} proved a sharp quartic inequality after adding
a positive multiple of the fourth power of the spherical mean to the
extension moment. This is distinct from the ordinary quartic inequality. Recent preprint records by Fang \cite{FangQuartic} and He \cite{HeQuartic} report unweighted quartic results on $\mathbb S^7$ and in general dimension, respectively. These concern one exponent, not the real intervals studied here; neither is an input to the proof.
The same authors \cite[Theorems~1--3]{CNOweights} also showed that constants
remain maximizers for certain small perturbations of the spatial weight
in the quartic problem in dimensions three through seven.

On the circle, the first admissible even exponent is $q=6$. Carneiro,
Foschi, Oliveira e Silva and Thiele \cite{CFOeST} proved that constants are
local maximizers and established a sharp trilinear inequality. Later work
proved the comparison with the constant under a Fourier band limit for
nonnegative antipodally symmetric inputs \cite{OTZ}, or under a support
condition restricting inputs to two small antipodal arcs \cite{Becker}.
Wang's recent preprint \cite[Theorem~1.1]{Wang} gives the unrestricted sharp
$L^2$ to $L^6$ estimate and its complex equality cases. Together with the
circle part of \cite[Corollary~1.3]{OeSQ}, this gives the sharp inequality
and equality cases at the remaining even exponents $q\ge8$ on the circle.

The passage from even to real exponents is not a consequence of ordinary
interpolation. Indeed, if $q=(1-\lambda)q_0+\lambda q_1$, $0<\lambda<1$,
then sharpness at $q_0$ and $q_1$ gives
\[
 \|Ef\|_q^q\le M_{q_0}^{1-\lambda}M_{q_1}^{\lambda}
 \qquad (\|f\|_2=1).
\]
But H\"older gives $M_q\le M_{q_0}^{1-\lambda}M_{q_1}^{\lambda}$, not the
reverse inequality that would finish the argument. A different way to
pass between exponents was given by Oliveira e Silva and Quilodr\'an
\cite[Theorem~1.5]{OeSQ}: in dimensions $d\ge3$, if constants maximize
at a sufficiently large $q$, any real-valued $C^1$ maximizer at $q+2$ is
constant. On $\mathbb S^2$,
Tang and Xu \cite[Theorem~1.3]{TangXu} give the ordinary sharp inequality
with its complex equality cases for every real $q>4$. Their proof reduces
the problem to $4<q\le6$ by propagation in steps of two. In ambient
dimension three, our sharp norm and equality statements therefore overlap
with theirs; our questions here concern the stability estimate and cutoffs
across dimensions.

Related questions can have different answers when the output norm is
changed. In the mixed norm $L^q_{\mathrm{rad}}L^2_{\mathrm{ang}}$, angular
orthogonality reduces sharpness to comparing weighted Bessel norms.
Carneiro, Oliveira e Silva and Sousa \cite[Theorem~1]{COS} identify
constants as the unique maximizers at admissible even exponents and at
all sufficiently large real exponents. Ciccone and Sousa
\cite[Theorem~1]{CS} give smaller sufficient cutoffs in low dimensions,
and Xu \cite[Theorems~1.2--1.3]{Xu} gives the sharp mixed-norm bound and
quadratic stability relative to the constant mode for finite
$q>2d/(d-1)$. The inner angular $L^2$ norm is weaker than the angular
$L^q$ norm in the ordinary problem. In the latter problem, Ciccone and
Sousa \cite[Theorem~2]{CS} obtain local maximality in the diagonal
$L^p$ to $L^p$ case under their Bessel comparison hypothesis.

For the ordinary $L^2$ extension problem, Gon\c calves and Negro
\cite[Theorem~1.3]{GoncalvesNegro} prove a quadratic bound at
$q=q_{\mathrm{ST}}$: the difference $M_q^{2/q}\|f\|_2^2-\|Ef\|_q^2$
controls the squared $L^2$ distance to scalar multiples of modulations,
locally for $2\le d\le60$ and globally for $d=3$. There is also a distinct
question about dimension dependence at the endpoint. Using ordinary surface
measure and the Fourier phase $e^{-2\pi ix\cdot\xi}$, Oliveira e Silva and
Wr\'obel \cite[Theorem~2]{OW} bound the Stein--Tomas restriction norm by
$C\sqrt d$ and obtain a dimension-free bound for radial inputs. These are
bounds on the norm at a specified exponent, not on the exponent at which
constants begin to maximize. For further background, see
\cite{FOeS,OSSurvey,NOT}.

\subsection{Sharpness and stability at large exponents}
We consider every sufficiently large real exponent in each dimension.
Our first result also measures how far a unit input is from equality.
The distance must allow the symmetries of the inequality: for $\norm f_2=1$
we measure it by
\Equation{eq:delta}

\begin{theorem}[Sharpness and stability]\label{thm:stability}
For every $d\ge2$ there is a finite $P_d^{\mathrm{stab}}\ge16d$ such that,
for every finite real $q\ge P_d^{\mathrm{stab}}$, every $2\le p\le\infty$,
and every complex $f\in L^p(\mu)$,
\Equation{eq:input}
The constant is optimal. The nonzero equality cases are precisely
\Equation{eq:equality}
Moreover, every complex $f\in L^2(\mu)$ with $\norm f_2=1$ satisfies
\Equation{eq:stability}
for the same range $q\ge P_d^{\mathrm{stab}}$.
\end{theorem}

\begin{corollary}[Restriction formulation]\label{cor:restriction}
For the exponents in Theorem~\ref{thm:stability}, let $p'$ and $q'$ denote
their conjugates, including $p'=1$ when $p=\infty$. With
$\widehat h(\xi)=\int_{\R^d}e^{-ix\cdot\xi}h(x)\dd x$, the restriction
$h\mapsto\widehat h|_{\Sph}$, initially defined on Schwartz functions,
extends from $L^{q'}(\R^d)$ to $L^{p'}(\mu)$ with the optimal bound
\Equation{eq:restriction}
In positive reciprocal coordinates, the extension inequality and its
nonzero equality classification hold on
\Equation{eq:region}
and in particular on $B_{1/P_d^{\mathrm{stab}}}(0,0)\cap(0,\infty)^2$.
\end{corollary}

Theorem~\ref{thm:stability} does not give a useful dependence of the
cutoff on dimension. Our second result gives sufficient cutoffs for
sharpness itself, without fixing a coefficient in the deficit estimate.

\begin{theorem}[Certified sufficient cutoffs]\label{thm:cutoffs}
For every row of Table~\ref{tab:cutoffs}, for every finite real $q$ at or
above the stated cutoff, and for every complex $f\in L^2(\mu)$,
\Equation{eq:sharp}
The constant is optimal, and the nonzero equality cases are exactly
\eqref{eq:equality}. The elementary column uses no sharp extension theorem.
The smaller values in dimensions three through seven also use published
sharp even-exponent bounds and a moment-ratio estimate.
\end{theorem}

\begin{table}[htbp]
\centering
\begin{tabular}{crr}
\toprule
Ambient dimension $d$ & Elementary cutoff & Certified $P_d$ \\
\midrule
2&85&85\\
3&120&78\\
4&170&97\\
5&231&137\\
6&303&172\\
7&384&211\\
8&475&475\\
9&566&566\\
10&665&665\\
\bottomrule
\end{tabular}
\caption{Sufficient cutoffs for entire real half-lines. The second column of cutoffs retains the elementary value unless the even-exponent argument improves it. In $d=3$ the entry records what our criterion supplies, not the best range in the literature.}\label{tab:cutoffs}
\end{table}

\begin{corollary}[Growth with dimension]\label{cor:growth}
In every $d\ge2$ there is a finite sufficient cutoff for \eqref{eq:sharp},
with equality as in \eqref{eq:equality}. Without any sharp even-exponent
input one may choose
\Equation{eq:growth}
In fact, $P_d=\lceil4d^3/\log d\rceil$ works for all sufficiently large $d$.
\end{corollary}

\begin{corollary}[Larger input exponents]\label{cor:input}
Every sufficient $L^2$ cutoff in Theorem~\ref{thm:cutoffs} or
Corollary~\ref{cor:growth} is valid for \eqref{eq:input} for all
$2\le p\le\infty$, with the same nonzero equality cases.
\end{corollary}

\begin{remark}
We do not determine the least cutoff, the optimal dimensional order, or
a numerical starting dimension for the asymptotic choice. The smaller
cutoffs by themselves do not give the coefficient $1/16$ in
\eqref{eq:stability}.
\end{remark}

\subsection{Lower cutoffs in dimensions two through ten}
The cutoffs in Table~\ref{tab:cutoffs} came from a direct comparison at large $q$. To go below them, it is enough to prove sharpness on one interval of length two in each dimension and then to pass from $q$ to $q+2$. This is a different use of information at an earlier exponent: it requires a continuous interval to start, but it does not require increasingly precise estimates of the second variation as the exponent grows.

\begin{theorem}[Low-dimensional half-lines]\label{thm:low}
For each row of Table~\ref{tab:low}, for every finite real $q\ge q_d$ and every complex $f\in L^2(\mu)$, the sharp bound is \eqref{eq:sharp}. For $q>q_d$ the nonzero extremizers are exactly \eqref{eq:equality}. At the bottom of each half-line the same classification holds: for $d=2$ it is Wang's endpoint classification; for $3\le d\le7$ it is the quartic classification; and for $8\le d\le10$ it is included in the closed interval proved below. The same cutoffs apply to \eqref{eq:input} for $2\le p\le\infty$, with the same equality cases. No stability bound of the form \eqref{eq:stability} is asserted at these cutoffs.
\end{theorem}

\begin{table}[htbp]
\centering
\begin{tabular}{@{}cll@{}}
\toprule
Ambient dimension & Cutoff in Table~\ref{tab:cutoffs} & Sufficient $q_d$ \\
\midrule
$2$ & $85$ & $6$ (endpoint: Wang) \\
$3$ & $78$ & $4$ (Foschi, Christ--Shao, Tang--Xu) \\
$4,5,6,7$ & $97,137,172,211$ & $4$ (endpoint: Carneiro--Oliveira e Silva) \\
$8$ & $475$ & $29/4$ \\
$9$ & $566$ & $17/2$ \\
$10$ & $665$ & $12$ \\
\bottomrule
\end{tabular}
\caption{Sufficient cutoffs for the entire real half-line. The dimension-three row is a result of the cited literature, not a consequence of the new argument. For dimensions eight through ten the displayed exponents need not be optimal.}\label{tab:low}
\end{table}

Two pieces of earlier work suggest what must go into the proof. At the circle endpoint, Wang tests the Euler--Lagrange equation against the constant for nonnegative antipodal data: in that setting the mean is already the peak. We use his sharp sixth-power bound to force an extremizer just above six to have a large peak. After translating the peak to the origin, we adapt his scalar test to real exponents and to data with real-valued extension. It turns the peak bound into a constraint on a weighted quadratic form. On higher-dimensional spheres this form is diagonal in the spherical harmonics; the first two degrees have disappeared by alignment. In dimensions eight through ten the argument starts instead with a nonsharp bound: the sharp constant in Young's convolution inequality gives enough information about the peak even without a sharp restriction theorem at the lower exponent.

Oliveira e Silva and Quilodr\'an introduced propagation in steps of two. Tang and Xu used rotations and translations to give a strict trace obstruction on $\mathbb S^2$ and removed the smoothness assumption on the maximizer. The extension here is to count the independent symmetry directions in arbitrary dimension and to verify the required moment comparisons on the finite ranges not already covered by Table~\ref{tab:cutoffs}. The computations do two separate jobs: they certify the Euler--Lagrange test throughout the starting intervals and the moment comparison throughout the ranges of propagation. No check on just a discrete list of exponents would suffice for either job.

\subsection{Scheme of the proofs}
The key observation in the first proof is that the largest extension value
measures the distance to a modulation. For a unit input, if this value
is separated from one, a single nonsharp finite bound controls its
$L^q$ moment: the remaining powers of the extension contribute an
exponentially small factor. If the value is close to one, place a maximum
at the origin and normalize its phase. The resulting input is a constant
plus a small orthogonal perturbation. At the origin, the mean of the
perturbation vanishes and its extension has no real linear term. This
last cancellation lets us bound the curvature of the unnormalized moment
on a whole interval of perturbations. The numerator then grows only
quadratically in the perturbation, with a bounded coefficient at fixed
$d$, whereas the exact normalization gains a factor proportional to $q$.
No even-exponent sharp bound is needed in this proof.

The first proof also shows where it loses dimension. In its local bound,
a Gaussian upper estimate is divided by a lower bound obtained by
integrating on a small ball; the radial volume factors do not match.
The exterior estimate also pays for the full size of the perturbation
where the constant's extension is already near one. For the second
proof, we first reduce to real-valued extensions, so that alignment
removes the whole linear term. We can then average the squared
perturbation over angles before integrating the radial majorant. Two
beta integrals provide the comparison with the constant. Outside the
spatial core, projecting away from the constant gives a perturbation
bound proportional to $\sqrt{1-\phi^2}$ rather than to one. Thus on the
boundary of the core, where $1-\phi^2$ is of the order of the squared
perturbation radius, the perturbation costs only that same order.
These two changes let us choose the core and the perturbation radius
together. To see the relevant scales, let $\tau$ denote the input radius.
The perturbed quadratic coefficient is $1-O(\tau)$, so the local cost is
of order $\exp(O(d\tau))$. The two exterior bounds must offset the
factor of order $q^{d/2}$ from dividing by $M_q$, and the available
suppression is exponential on the scale $q\tau^2$. Thus taking
$\tau$ of order $(\log d)/d$ keeps the first cost polynomial and suggests
$q$ of order $d^3/\log d$ for the second. We verify the constants and the
real half-line in the proof, rather than using the scaling as an estimate.

Section~\ref{sec:background} gives the common estimates. For the stability proof, only the reference-profile and finite-exponent bounds are needed; the variational and harmonic preliminaries may be read when taking up the low-dimensional argument. Section~\ref{sec:proof-stability}
proves Theorem~\ref{thm:stability} and the dual statement; Appendix~\ref{sec:motivation} records separately what an argument from even exponents can give.
Section~\ref{sec:proof-cutoffs} proves Theorem~\ref{thm:cutoffs} and the dimensional bound. The certificates for the original finite cutoffs are in Appendix~\ref{app:certificates}. Section~\ref{sec:low} proves Theorem~\ref{thm:low}; the analytic argument explains which inequalities must be checked, and the appendices give the details of the computations.

\subsection{Statement on LLM usage}

The proof of Theorem~\ref{thm:stability} grew out of ideas of the authors
and several rounds of interaction with large language models (LLMs).
Our starting point was to prove sharpness at even output exponents and
use stability there to continue the sharp inequality to nearby real
exponents. The aim was to make these intervals grow until consecutive
ones overlapped. We used LLMs to compute variations of the extension
functional in the input and in the output exponent, and to carry out
elementary estimates. As described in Section~\ref{sec:motivation}, the
first continuation argument gave intervals of a fixed positive width
independent of the large even exponent. The width we could certify,
however, was too small for the intervals to overlap.

The decisive observation was that the local Taylor estimate did not
require an even power: the first-order cancellation and the estimates
on a fixed interval of input perturbations work for every sufficiently
large real output exponent. This already gave overlapping intervals if
we retained sharp bounds at lower even exponents. We then saw that a
single nonsharp finite-exponent estimate sufficed away from the
modulation family, so the proof could dispense with sharp even-exponent
bounds altogether.

The role of LLMs was different in Theorem~\ref{thm:cutoffs}. We asked them
to refine the first argument and obtain smaller sufficient values of
$P_d$. The resulting proof was developed primarily by LLMs. In particular,
the refined argument uses angular cancellation and matched beta integrals
to control the local estimate, and a projection bound to preserve the
spatial gap. The finite cutoffs are certified by exact arithmetic.

For the improvements in dimensions two through ten, we used an LLM to understand the main ideas in the sharp restriction papers of Wang and of Tang and Xu. Once we understood the methods, we recognized that they should apply in other dimensions and asked the same model to work out the generalization. The resulting arguments were combined with several numerical methods, including the interval computations described in the appendices, to obtain the low-dimensional improvements presented here. The dimension-three row records earlier work, not a new improvement.

We also used LLMs in preparing and editing the merged manuscript. We take
full responsibility for its contents.

\section{Preliminaries}\label{sec:background}
\subsection{The extension of the constant and one finite bound}
The two large-exponent proofs need decay of $\phi=E1$ and a finite extension estimate, but
neither elementary proof needs that estimate to be sharp. Write $m=d/2$, $S_d=|\Sph|$ for the surface area,
and $v_d=\pi^m/\Gamma(m+1)$ for the unit-ball volume. The first coordinate
of a point distributed according to $\mu$ has density
\begin{equation}\label{eq:coordinate-density}
 w_d(u)=\frac{\Gamma(m)}{\sqrt\pi\,\Gamma(m-1/2)}
        (1-u^2)^{(d-3)/2}\mathbf1_{(-1,1)}(u).
\end{equation}
We use $\phi(r)$ for the radial value of $\phi$ at $r=|x|$. In spatial
polar coordinates $x=r\theta$, the direction $\theta$ will be averaged;
$\omega$ denotes the sphere variable in the extension integral.

\begin{lemma}[Bessel estimates]\label{lem:bessel}
For $r>0$, the real radial function $\phi=E1$ satisfies
\Equation{eq:bessel}
with continuous value $\phi(0)=1$. On the unit interval,
\Equation{eq:phi-local}
There are dimensional constants $0<\gamma_d<1$ and $B_d\ge1$ such that
\Equation{eq:gap}
and
\Equation{eq:envelope}
In particular,
\Equation{eq:moment-upper}
\end{lemma}
\begin{proof}
\begin{argument}
\step We use the standard formula, its series at zero, and its large-argument
asymptotic in that order. The moment estimate is then an elementary radial
integration.

\step Poisson's integral for $J_\nu$ \cite[10.9.4]{DLMF}, applied to the usual
first-coordinate density of surface probability measure, gives
\eqref{eq:bessel}. The normalization factor is $2^\nu\Gamma(\nu+1)$ because
$\mu(\Sph)=1$. The defining Bessel series \cite[10.2.2]{DLMF} gives
\[
 \phi(r)=\sum_{k=0}^{\infty}
 \frac{(-1)^k\Gamma(d/2)}{k!\,\Gamma(d/2+k)}\left(\frac{r^2}{4}\right)^k.
\]
For $r\le1$, consecutive absolute terms decrease. The alternating-series
bounds therefore imply
\[
 1-\frac{r^2}{2d}\le\phi(r)
 \le1-\frac{r^2}{2d}+\frac{r^4}{8d(d+2)}
 \le1-\frac{r^2}{3d}.
\]
The lower bound is at least $3/4$. Hence
\[
 1-\phi(r)^2=(1-\phi(r))(1+\phi(r))
 \ge\frac{r^2}{3d}\frac74\ge\frac{r^2}{2d}.
\]
This proves both local inequalities in \eqref{eq:phi-local}.

\step For a fixed order $\nu=d/2-1$, the Hankel asymptotic
\cite[10.17.3]{DLMF} states
\[
 J_\nu(r)=\left(\frac2{\pi r}\right)^{1/2}
 \left(\cos\left(r-\frac{\nu\pi}{2}-\frac\pi4\right)+O_d(r^{-1})\right).
\]
It follows that $|\phi(r)|\le C_dr^{-(d-1)/2}$ for $r\ge1$, after enlarging
the constant on a compact interval. No uniformity in the order is being
asserted: the dimension is fixed. Combining this with $|\phi|\le1$ gives
\eqref{eq:envelope} for some $B_d\ge1$.

\step We also need a strict gap, not just decay. For $r>0$, the phase $e^{-irs}$
is not constant on $(-1,1)$, where the first-coordinate density is positive.
Equality in the integral triangle inequality is therefore impossible, so
$|\phi(r)|<1$. On a sufficiently long tail, decay gives $|\phi|\le1/2$.
On the remaining compact interval starting at one, continuity gives a
maximum strictly below one. This proves \eqref{eq:gap}.

\step Finally, split the radial integral at $R=B_d^{2/(d-1)}$. The envelope gives
\[
 M_s\le dv_d\left(\frac{R^d}{d}
       +\frac{B_d^sR^{d-s(d-1)/2}}{s(d-1)/2-d}\right).
\]
The denominator is positive precisely in the stated range. Since
$B_d^sR^{-s(d-1)/2}=1$, this is \eqref{eq:moment-upper}.
In particular, $s=4d$ lies strictly inside this integrability range.
\gold{Poisson, series and asymptotic formulas in DLMF 10.9.4, 10.2.2 and 10.17.3; the gap and radial integration are elementary.}
\end{argument}
\end{proof}

\begin{proposition}[A nonsharp finite bound]\label{prop:finite}
For every finite real $Q>4d/(d-1)$ and every complex $f\in L^2(\mu)$,
\Equation{eq:finite}
For every finite real $q>Q$, this gives
\Equation{eq:interpolation}
\end{proposition}
\begin{proof}
\begin{argument}
\step The point is to use the extension kernel once, rather than to convolve many
copies of surface measure. For a Schwartz function $h$ on $\R^d$, define
\[
 E^*h(\omega)=\int_{\R^d}e^{ix\cdot\omega}h(x)\dd x.
\]
Direct Fubini, using that $\phi$ is real and even, gives
\[
 \norm{E^*h}_2^2=\int_{\R^d}(\phi*h)(x)\overline{h(x)}\dd x.
\]
There is no Fourier normalization factor in this identity: the convolution
kernel is the transform of the probability measure appearing in the
definition of $E$. The adjoint here sends a Schwartz function on $\R^d$
to a function on $\Sph$.

\step Write $Q'=Q/(Q-1)$. Young's inequality applies with kernel exponent $Q/2$
because $1+1/Q=2/Q+1/Q'$. Together with H\"older, it gives
\[
 \norm{E^*h}_2^2
 \le\norm{\phi*h}_Q\norm h_{Q'}
 \le\norm\phi_{Q/2}\norm h_{Q'}^2.
\]
The kernel norm is finite by the Bessel bound, since
$Q/2>2d/(d-1)$. Testing $E f$ against Schwartz functions and using
$L^Q$ duality now proves
\[
 \norm{E f}_Q\le\norm\phi_{Q/2}^{1/2}\norm f_2
 =M_{Q/2}^{1/Q}\norm f_2.
\]
In particular, this argument proves membership in $L^Q$; it does not assume
it before applying duality. Taking the $Q$-th power gives \eqref{eq:finite}.

\step For $q>Q$, the elementary interpolation inequality is simply
\[
 \int|E f|^q
 =\int|E f|^{q-Q}|E f|^Q
 \le\norm{E f}_\infty^{q-Q}\int|E f|^Q.
\]
Substitution of the finite bound proves \eqref{eq:interpolation}.
The proof used no integer-power expansion and holds for every real $Q$
in the stated range.
\gold{Standard adjoint argument, Young convolution and duality; the use of the probability-normalized kernel and the amplitude interpolation are those of the original manuscript.}
\end{argument}
\end{proof}
For the first proof we fix
\Equation{eq:Q}
The second proof will also use explicit finite bounds with other values
of $Q$; they concern integrability and the spatial tail, not sharpness.

\subsection{Coordinate moments and harmonic projections}
The angular facts here are used for both the dimension bound and the lower cutoffs. For a fixed unit
vector $\theta$, put $u=\theta\cdot\omega$ with $\omega$ distributed as $\mu$.
\begin{lemma}[Coordinate moments]\label{lem:coordinates}
For every such $u$,
\Equation{eq:moments}
\end{lemma}
\begin{proof}
\begin{argument}
\step Let $a=\int\omega_1^4\,d\mu$ and $b=\int\omega_1^2\omega_2^2\,d\mu$. Rotation by $45$ degrees gives $a=3b$. Integrating $(\sum_j\omega_j^2)^2=1$ gives $da+d(d-1)b=1$, hence the fourth moment in \eqref{eq:moments}. Integrating $\sum_j\omega_j^2=1$ gives the second moment. Rotations give the identities for every unit vector $\theta$.
\gold{Elementary rotation invariance and expansion of the squared norm on the sphere.}
\end{argument}
\end{proof}

Write $P_\ell$ for orthogonal projection in $L^2(\mu)$ onto $\mathcal Y_\ell$, the harmonics of
degree $\ell$, a space of dimension $N_\ell$. The eigenvalue of
$-\Delta_{\Sph}$ there is $\ell(\ell+d-2)$; the addition formula has diagonal
value $N_\ell$ for our probability measure. The map sending $g$ to
$\theta\mapsto Eg(r\theta)$ on $\Sph$, at a fixed radius $r$, acts by a scalar
on each harmonic space by the Funk--Hecke formula. If $b_\ell(r)$ is the
modulus of that scalar, Parseval gives
\[
 \int_{\Sph}|Eg(r\theta)|^2\dd\mu(\theta)
 =\sum_{\ell\ge0}b_\ell(r)^2\|P_\ell g\|_2^2.
\]
By the addition formula the squared norm of the degree-$\ell$ projection of
$\omega\mapsto e^{-ir\theta\cdot\omega}$ is $N_\ell b_\ell(r)^2$.
These are angular identities only; no ordering of Bessel norms is assumed.
See \cite[Section~3.2, (3.8)]{FOeS} for the Fourier--Bessel multiplier.

\subsection{Gamma ratios}
The radial beta integrals in the second proof leave gamma ratios. We will
use the following elementary bound before using any asymptotics.
\begin{lemma}[Gamma half-step bounds]\label{lem:gamma}
For every $x>0$,
\Equation{eq:gamma-upper}
Also $\Gamma(x+1/2)/\Gamma(x)\ge x/\sqrt{x+1/2}$.
\end{lemma}
\begin{proof}
\begin{argument}
\step Cauchy--Schwarz in the integral for $\Gamma(x+1/2)$ gives $\Gamma(x+1/2)^2\le\Gamma(x)\Gamma(x+1)=x\Gamma(x)^2$. Applying the same argument to $\Gamma(x+1)$ between $\Gamma(x+1/2)$ and $\Gamma(x+3/2)$ gives $\Gamma(x+1)^2\le(x+1/2)\Gamma(x+1/2)^2$. Taking positive square roots proves both claims.
\gold{Log-convexity of the gamma integral by Cauchy--Schwarz.}
\end{argument}
\end{proof}

\subsection{Real-valued extensions}\label{sub:real}
For the low-dimensional proof we write $N_q=\sup_{\norm f_2=1}\norm{Ef}_q^q$ for the optimal moment, in contrast to the reference moment $M_q$. Both are finite for $q\ge q_{\mathrm{ST}}$, and $N_q\ge M_q$. To exploit the Euler--Lagrange equation it will be useful to take $Ef$ real.
Let
\[
 \Herm=\bigl\{f\in L^2(\mu):\ f(-\omega)=\overline{f(\omega)}\ \text{for $\mu$-almost every }\omega\bigr\}.
\]
Because $\mu$ is invariant under $\omega\mapsto-\omega$, every $f\in\Herm$ satisfies $\overline{Ef(x)}=\int e^{-ix\cdot\omega}f(-\omega)\dd\mu(\omega)=Ef(x)$, so $Ef$ is real-valued. The same substitution shows that $\overline{\ip gh}=\ip gh$ for $g,h\in\Herm$, where $\ip gh=\int g\bar h\dd\mu$. So $\Herm$ is a closed real subspace of $L^2(\mu)$ on which $\ip\cdot\cdot$ is a real inner product. It contains the modulated constants $e^{i a\cdot\omega}$, $a\in\R^d$, and it is preserved by multiplication by modulated constants, by multiplication by $i\omega_j$, $1\le j\le d$, and by rotations $f\mapsto f(R^{-1}\,\cdot)$, $R\in SO(d)$; each of these facts is checked by evaluating at $-\omega$.

\begin{lemma}[Reduction to real extensions]\label{lem:real}
At a finite real exponent $q>2$, it suffices to prove \eqref{eq:sharp} for inputs satisfying
\Equation{eq:hermitian}
Their extensions are real-valued.
\end{lemma}
\begin{proof}
\begin{argument}
\step Define $f_*(\omega)=\overline{f(-\omega)}$, and decompose
\[
 F_1=\frac{f+f_*}{2},\qquad F_2=\frac{f-f_*}{2i}.
\]
Both components satisfy \eqref{eq:hermitian}, and $f=F_1+iF_2$.
Changing $\omega$ to $-\omega$ in the extension integral gives
\[
 EF_1=\operatorname{Re}Ef,\qquad EF_2=\operatorname{Im}Ef.
\]
The parallelogram identity and $\norm{f_*}_2=\norm f_2$ give
\Equation{eq:component-norms}
Since $q/2>1$, Minkowski gives
\Equation{eq:minkowski}
Applying the proposed sharp inequality to each component proves it for $f$.
\gold{Antipodal conjugation and Minkowski as in Oliveira e Silva--Quilodr'an, Proposition~2.1, and Tang--Xu, Section~2.}
\end{argument}
\end{proof}

\begin{lemma}[Reduction to real-valued extensions]\label{lem:reduction}
Let $q\ge q_{\mathrm{ST}}$ and $q\ge2$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $N_q=\sup\{\norm{Eg}_q^q:\ g\in\Herm,\ \norm g_2=1\}$. If some unit $f\in L^2(\mu)$ has $\norm{Ef}_q^q=N_q$, then so does some unit $g\in\Herm$.
\item Suppose that $q>2$, that $N_q$ is attained, and that every unit $g\in\Herm$ with $\norm{Eg}_q^q=N_q$ has the form $\pm e^{i a\cdot\omega}$ with $a\in\R^d$. Then $N_q=M_q$, and a nonzero $f\in L^2(\mu)$ satisfies $\norm{Ef}_q^q=M_q\norm f_2^q$ if and only if $f=ce^{i a\cdot\omega}$ with $c\in\C\setminus\{0\}$ and $a\in\R^d$.
\end{enumerate}
\end{lemma}

\begin{proof}
\begin{argument}
\step \emph{Decomposition.} For $f\in L^2(\mu)$ put $f^\sharp(\omega)=\overline{f(-\omega)}$, $g=(f+f^\sharp)/2$ and $h=(f-f^\sharp)/(2i)$. Then $g,h\in\Herm$ and $f=g+i h$. Since $\ip g{i h}=-i\ip gh$ is purely imaginary, $\norm f_2^2=\norm g_2^2+\norm h_2^2$. Since $Eg$ and $Eh$ are real-valued, $|Ef|^2=(Eg)^2+(Eh)^2$.
\step \emph{Part (a).} Let $N'$ be the supremum over unit elements of $\Herm$, so $N'\le N_q$. Minkowski's inequality in $L^{q/2}$, valid because $q/2\ge1$, gives
\[
 \norm{Ef}_q^2=\norm{(Eg)^2+(Eh)^2}_{q/2}\le\norm{Eg}_q^2+\norm{Eh}_q^2\le (N')^{2/q}\bigl(\norm g_2^2+\norm h_2^2\bigr)=(N')^{2/q}\norm f_2^2 .
\]
Hence $N_q\le N'$. If $\norm f_2=1$ and $\norm{Ef}_q^q=N_q=N'$, both inequalities are equalities; the second then forces $\norm{Eg}_q^2=(N')^{2/q}\norm g_2^2$ and $\norm{Eh}_q^2=(N')^{2/q}\norm h_2^2$, and normalizing whichever of $g,h$ is nonzero gives a unit maximizer in $\Herm$.
\step \emph{Part (b), the value.} By (a) there is a unit maximizer in $\Herm$; by hypothesis it is $\pm e^{i a\cdot\omega}$, whose extension is $\pm\phi(|x-a|)$. So $N_q=M_q$, and every modulated constant attains equality.
\step \emph{Part (b), the equality cases.} Let $f\ne0$ attain equality and decompose $f=g+i h$. As in (a), each of $g,h$ is zero or attains equality, so by hypothesis $g=\alpha e^{i a\cdot\omega}$ and $h=\beta e^{i b\cdot\omega}$ with $\alpha,\beta$ real. If $\alpha\beta=0$, $f$ is a multiple of a modulated constant. Otherwise equality holds in Minkowski's inequality for the nonzero nonnegative functions $(Eg)^2,(Eh)^2\in L^{q/2}$ with $1<q/2<\infty$; strict convexity of $L^{q/2}$ forces $(Eh)^2=\kappa(Eg)^2$ almost everywhere for some $\kappa>0$, hence everywhere by continuity. Now $(Eg)^2=\alpha^2\phi(|x-a|)^2$ attains its maximum only at $x=a$, because $|\phi(r)|<1$ for $r>0$ (Lemma~\ref{lem:bessel}); likewise $(Eh)^2$ attains its maximum only at $b$. Hence $a=b$ and $f=(\alpha+i\beta)e^{i a\cdot\omega}$.
\gold{The real-output space and the passage from real to complex maximizers parallel \cite[Section~2, (2.2)--(2.3)]{TangXu} on $\mathbb S^2$; the antipodal conjugation already appears in \cite[Proposition~2.1]{OeSQ}; coincidence of the centers follows from the strict radial maximum.}
\end{argument}
\end{proof}

\subsection{Existence and the Euler--Lagrange equation}\label{sub:EL}
\begin{proposition}[Fanelli, Vega and Visciglia {\cite[Theorem~0.1]{FVV}}]\label{thm:FVV}
For every $d\ge2$ and every finite $q>q_{\mathrm{ST}}$, the supremum $N_q$ is attained.
\end{proposition}
The existence result applies to every exponent at which we use stationarity: $q>6$ in dimension two and $q>4$ in dimensions four through ten. At the starting endpoints $6$ or $4$ we use the sharp bounds of Wang or Carneiro and Oliveira e Silva, respectively, without invoking stationarity there.

The adjoint $E^*:L^{q'}(\R^d)\to L^2(\mu)$, $q'=q/(q-1)$, is defined by $\int_{\R^d}Ew\,\bar v\dd x=\ip w{E^*v}$ for $w\in L^2(\mu)$; for $v\in L^1\cap L^{q'}$ it is $E^*v(\omega)=\int v(x)e^{ix\cdot\omega}\dd x$.

\begin{lemma}[Euler--Lagrange equation]\label{lem:EL}
Let $q\ge q_{\mathrm{ST}}$, $q>2$, and let $f\in L^2(\mu)$ be a unit maximizer, $\norm{Ef}_q^q=N_q$, with $u=Ef$. Then
\[
 E^*\bigl(|u|^{q-2}u\bigr)=N_q\,f .
\]
\end{lemma}

\begin{proof}
\begin{argument}
\step For $w\in L^2(\mu)$ and real $\varepsilon$, the function $\varepsilon\mapsto\norm{E(f+\varepsilon w)}_q^q-N_q\norm{f+\varepsilon w}_2^q$ is nonpositive and vanishes at $\varepsilon=0$.
\step It is differentiable at $0$, with derivative $q\Rea\int|u|^{q-2}\bar u\,Ew\dd x-qN_q\Rea\ip wf$, because $\varepsilon\mapsto\int|u+\varepsilon v|^q$ has derivative $q\Rea\int|u|^{q-2}\bar uv$ at $0$ for $u,v\in L^q$, $q>1$.
\step The derivative vanishes. Since $\int|u|^{q-2}\bar u\,Ew\dd x=\ip w{E^*(|u|^{q-2}u)}$, this says that
\[
 \Rea\ip w{E^*(|u|^{q-2}u)-N_qf}=0\qquad\text{for all }w\in L^2(\mu);
\]
replacing $w$ by $i w$ shows that the imaginary part vanishes too.
\gold{Standard first variation, in the probability-measure normalization.}
\end{argument}
\end{proof}

\subsection{Spherical harmonics and their extensions}\label{sub:harmonics}
Recall that $P_\ell$ projects onto the harmonics $\mathcal Y_\ell$, the restrictions of homogeneous harmonic polynomials of degree $\ell$. Finite sums of these spaces are dense in $L^2(\mu)$. The first two degrees are the constants and the coordinate functions. In the Euler--Lagrange test only the remaining degrees contribute. For $\ell\ge0$ and $r>0$ set
\begin{equation}\label{eq:profiles}
 \phi_\ell(r)=\Gamma(\nu+1)\Bigl(\frac2r\Bigr)^\nu J_{\nu+\ell}(r),\qquad \nu=\frac d2-1,
\end{equation}
extended to $r=0$ by continuity. Here $\phi_0=\phi$, and $\phi(0)=1$ while $\phi_\ell(0)=0$ for $\ell\ge1$.

\begin{lemma}[The radial profiles]\label{lem:profiles}
Let $d\ge4$, so $\nu\ge1$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item For $Y\in\mathcal Y_\ell$, $r\ge0$ and $\theta\in\Sph$: $\;EY(r\theta)=(-i)^\ell\phi_\ell(r)\,Y(\theta)$.
\item $\phi_\ell(r)=\sum_{k\ge0}(-1)^k\frac{(r/2)^{2k+\ell}}{k!\,(\nu+1)_{k+\ell}}$, where $(\nu+1)_n=(\nu+1)(\nu+2)\cdots(\nu+n)$. For $r>0$ and $\ell\ge1$,
\[
 \phi_{\ell-1}(r)+\phi_{\ell+1}(r)=\frac{2(\nu+\ell)}r\,\phi_\ell(r),\qquad
 \phi_\ell'(r)=\frac\ell r\,\phi_\ell(r)-\phi_{\ell+1}(r),
\]
the second identity also holding for $\ell=0$, and $r^2\phi_\ell''+(2\nu+1)r\phi_\ell'+\bigl(r^2-\ell(\ell+2\nu)\bigr)\phi_\ell=0$. In particular $(r^{d-1}\phi')'=-r^{d-1}\phi$.
\item $|\phi_\ell^{(n)}(r)|\le(\dim\mathcal Y_\ell)^{-1/2}\le1$ for all $r\ge0$ and $n,\ell\ge0$, and $|\phi(r)|<1$ for $r>0$.
\item Let $R>0$ and $\ell\ge0$, put $\mu_\ell=\nu+\ell$ and, for $k\ge0$ and $x>0$,
\[
 t_k(x)=\frac{\prod_{j=1}^k(2j-1)}{\prod_{j=1}^k 2j}\,
 \frac{\prod_{j=1}^k(4\mu_\ell^2-(2j-1)^2)}{(2x)^{2k}},\qquad t_0=1.
\]
Let $n$ be the least positive integer greater than $\mu_\ell-\frac12$. For every $r\ge R$ one has $|\phi_\ell(r)|\le E_\ell(R)\,r^{-(d-1)/2}$, where
\[
 E_\ell(R)=\Gamma(\nu+1)2^\nu(2/\pi)^{1/2}\Bigl(\sum_{k=0}^n|t_k(R)|\Bigr)^{1/2}.
\]
\item $\displaystyle\int_0^\infty\phi_\ell(r)^2\dd r=\frac{\Gamma(\nu+1)^2\,\Gamma(2\nu)\,\Gamma(\ell+\frac12)}{\Gamma(\nu+\frac12)^2\,\Gamma(\ell+2\nu+\frac12)}$, and this decreases in $\ell$.
\end{enumerate}
\end{lemma}

\begin{proof}
\begin{argument}
\step (a) \emph{Funk--Hecke.} Put $w(t)=(1-t^2)^{\nu-1/2}$ on $(-1,1)$ and let $C^{(\nu)}_\ell$ be the Gegenbauer polynomial of degree $\ell$ and parameter $\nu>0$. The Funk--Hecke formula \cite[Theorem~2.22]{AH}, rewritten for the probability measure $\mu$, states that for $Y\in\mathcal Y_\ell$, $\theta\in\Sph$ and every $F$ with $\int_{-1}^1|F|w<\infty$,
\[
 \int_{\Sph}F(\theta\cdot\omega)Y(\omega)\dd\mu(\omega)=\frac{\int_{-1}^1F(t)\,C^{(\nu)}_\ell(t)\,w(t)\dd t}{C^{(\nu)}_\ell(1)\int_{-1}^1w(t)\dd t}\;Y(\theta).
\]
Take $F(t)=e^{-irt}$. The three ingredients of the multiplier are
\begin{gather*}
 \int_{-1}^1e^{-irt}C^{(\nu)}_\ell(t)w(t)\dd t=\frac{2\pi(-i)^\ell\,\Gamma(\ell+2\nu)\,J_{\ell+\nu}(r)}{\ell!\,\Gamma(\nu)\,(2r)^\nu},\\
 C^{(\nu)}_\ell(1)=\frac{\Gamma(\ell+2\nu)}{\Gamma(2\nu)\,\ell!},\qquad
 \int_{-1}^1w=\frac{\sqrt\pi\,\Gamma(\nu+\frac12)}{\Gamma(\nu+1)},
\end{gather*}
by \cite[18.17.16\_5]{DLMF}, by \cite[Table~18.6.1]{DLMF} (which gives $C^{(\nu)}_\ell(1)=(2\nu)_\ell/\ell!$), and by the beta integral. The multiplier is therefore
\[
 \frac{2\pi(-i)^\ell\,\Gamma(2\nu)\,\Gamma(\nu+1)\,J_{\nu+\ell}(r)}{\Gamma(\nu)\,(2r)^\nu\sqrt\pi\,\Gamma(\nu+\frac12)}=(-i)^\ell\,\Gamma(\nu+1)\Bigl(\frac2r\Bigr)^\nu J_{\nu+\ell}(r),
\]
by the duplication formula $\Gamma(2\nu)=\pi^{-1/2}2^{2\nu-1}\Gamma(\nu)\Gamma(\nu+\frac12)$ \cite[5.5.5]{DLMF}. At $r=0$ both sides equal $\int Y\dd\mu$, which is $Y$ itself for $\ell=0$ and $0$ for $\ell\ge1$.
\step (b) \emph{Series and recurrences.} The series is \cite[10.2.2]{DLMF} multiplied by $\Gamma(\nu+1)(2/r)^\nu$, using $\Gamma(\nu+1)/\Gamma(k+\ell+\nu+1)=1/(\nu+1)_{k+\ell}$. The recurrence is $J_{\mu-1}+J_{\mu+1}=(2\mu/r)J_\mu$ \cite[10.6.1]{DLMF} with $\mu=\nu+\ell$, multiplied by $\Gamma(\nu+1)(2/r)^\nu$. For the derivative, $J_\mu'=-J_{\mu+1}+(\mu/r)J_\mu$ \cite[10.6.2]{DLMF} gives $\frac{\dd}{\dd r}\bigl(r^{-\nu}J_{\nu+\ell}\bigr)=r^{-\nu}\bigl(\frac\ell rJ_{\nu+\ell}-J_{\nu+\ell+1}\bigr)$. For the differential equation, insert $J_{\nu+\ell}(r)=c\,r^\nu\phi_\ell(r)$, $c\ne0$, into Bessel's equation $r^2J''+rJ'+(r^2-(\nu+\ell)^2)J=0$ \cite[10.2.1]{DLMF} and divide by $c\,r^\nu$. The terms in $\phi_\ell''$ and $\phi_\ell'$ give $r^2\phi_\ell''+(2\nu+1)r\phi_\ell'$, and the coefficient of $\phi_\ell$ is $\nu(\nu-1)+\nu+r^2-(\nu+\ell)^2=r^2-\ell(\ell+2\nu)$. For $\ell=0$ the equation reads $r\phi''+(d-1)\phi'+r\phi=0$, that is $(r^{d-1}\phi')'=-r^{d-1}\phi$.
\step (c) \emph{Derivative bounds.} Let $Y_1,\dots,Y_m$, $m=\dim\mathcal Y_\ell$, be an orthonormal basis of $\mathcal Y_\ell$. The function $\sum_j|Y_j(\omega)|^2$ does not depend on the basis, and rotations map orthonormal bases of $\mathcal Y_\ell$ to orthonormal bases; so it is rotation invariant, hence constant, and its integral is $m$. Fix $e\in\Sph$ and put $Z=\sum_j\overline{Y_j(e)}Y_j\in\mathcal Y_\ell$. Then $Z(e)=m$ and $\norm Z_2^2=\sum_j|Y_j(e)|^2=m$. By (a), $(-i)^\ell m\,\phi_\ell(r)=EZ(re)=\int e^{-ire\cdot\omega}Z(\omega)\dd\mu(\omega)$. Differentiating $n$ times under the integral sign, which is legitimate because $|(-i e\cdot\omega)^ne^{-ire\cdot\omega}Z|\le|Z|\in L^1(\mu)$,
\[
 m\,|\phi_\ell^{(n)}(r)|=\Bigl|\int(-i e\cdot\omega)^ne^{-ire\cdot\omega}Z(\omega)\dd\mu(\omega)\Bigr|\le\norm Z_{L^1(\mu)}\le\norm Z_{L^2(\mu)}=m^{1/2}.
\]
Finally $|\phi(r)|=|\int e^{-ire\cdot\omega}\dd\mu|$ equals $1$ only if $e^{-ire\cdot\omega}$ is $\mu$-almost everywhere constant; for $r>0$ this fails, because $e\cdot\omega$ has a continuous distribution on $[-1,1]$ under $\mu$.
\step (d) \emph{Envelopes.} Write $J_{\mu_\ell}=M\cos\theta$ with the modulus $M=(J_{\mu_\ell}^2+Y_{\mu_\ell}^2)^{1/2}$ \cite[10.18.4]{DLMF}, so $|J_{\mu_\ell}|\le M$. By \cite[10.18.17]{DLMF}, $\frac{\pi x}2M(x)^2\sim\sum_kt_k(x)$, and by \cite[\S10.18(iii)]{DLMF} the remainder after $n$ terms does not exceed the $(n+1)$st term in absolute value, provided $n>\mu_\ell-\frac12$. Hence $\frac{\pi x}2M(x)^2\le\sum_{k=0}^n|t_k(x)|\le\sum_{k=0}^n|t_k(R)|$ for $x\ge R$, since each $|t_k|$ decreases in $x$. Multiplying $|J_{\mu_\ell}(r)|\le(2/(\pi r))^{1/2}(\sum_{k\le n}|t_k(R)|)^{1/2}$ by $\Gamma(\nu+1)2^\nu r^{-\nu}$ and using $\nu+\frac12=\frac{d-1}2$ gives the claim.
\step (e) \emph{The $L^2$ integral.} By \cite[10.22.57]{DLMF} with $a=1$, $\mu=\nu$ replaced by $\nu+\ell$ in both Bessel functions and $\lambda=2\nu$ (the condition $2\nu+2\ell+1>2\nu>0$ holds),
\[
 \int_0^\infty\frac{J_{\nu+\ell}(t)^2}{t^{2\nu}}\dd t=\frac{\Gamma(\ell+\frac12)\,\Gamma(2\nu)}{2^{2\nu}\,\Gamma(\nu+\frac12)^2\,\Gamma(\ell+2\nu+\frac12)} .
\]
Multiplying by $\Gamma(\nu+1)^24^\nu$ gives the formula. The ratio of consecutive values is $(\ell+\frac12)/(\ell+2\nu+\frac12)<1$.
\gold{Items (a), (b), (d), (e) are quoted from the DLMF (Version~1.2.8) and from the Funk--Hecke formula \cite[Theorem~2.22]{AH}, which was not consulted directly (its number is taken from a citing source); the assembly of the multiplier in (a), the differential equation in (b) and the derivative bound in (c) are derived here. Item (c) is the $\Sph$ analogue of $|J_k^{(j)}|\le1$ used on the circle \cite[10.9.2]{DLMF}.}
\end{argument}
\end{proof}

\begin{lemma}[Quadratic and linear forms on spherical harmonics]\label{lem:modes}
Let $d\ge4$ and $q>4$, let $w\ge0$ be a radial function in $L^{q/(q-2)}(\R^d)$ and $v$ a radial function in $L^{q'}(\R^d)$, both written as functions of $r=|x|$. Then for every $h\in L^2(\mu)$
\[
 \int_{\R^d}w\,|Eh|^2\dd x=S_d\sum_{\ell\ge0}\norm{P_\ell h}_2^2\int_0^\infty w(r)\phi_\ell(r)^2\,r^{d-1}\dd r
\]
and
\[
 \int_{\R^d}v\,Eh\dd x=S_d\,\ip h1\int_0^\infty v(r)\phi(r)\,r^{d-1}\dd r .
\]
\end{lemma}

\begin{proof}
\begin{argument}
\step In polar coordinates $\dd x=S_d\,r^{d-1}\dd r\dd\mu(\theta)$. If $h$ is a finite sum of spherical harmonics, Lemma~\ref{lem:profiles}(a) gives $Eh(r\theta)=\sum_\ell(-i)^\ell\phi_\ell(r)P_\ell h(\theta)$. Orthogonality gives both angular integrals:
\[
\begin{aligned}
 \int_{\Sph}|Eh(r\theta)|^2\dd\mu(\theta)&=\sum_\ell\phi_\ell(r)^2\norm{P_\ell h}_2^2,\\
 \int_{\Sph}Eh(r\theta)\dd\mu(\theta)&=\phi(r)\ip h1.
\end{aligned}
\]
The second identity retains only the constant mode. Integrating in $r$ gives both identities for such $h$.
\step Both sides of each identity are continuous on $L^2(\mu)$. On the left this follows from Hölder's inequality and the boundedness of $E:L^2\to L^q$. On the right, for a unit $Y\in\mathcal Y_\ell$ the first step gives $S_d\int_0^\infty w\phi_\ell^2r^{d-1}\dd r=\int w|EY|^2\le\norm w_{q/(q-2)}\norm E^2$, so the coefficients are bounded and the sum converges by Parseval. Density of finite sums of harmonics finishes the proof.
\gold{Funk--Hecke and Parseval, with density and boundedness of extension paying for the passage to arbitrary data.}
\end{argument}
\end{proof}
\subsection{Fourier modes on the circle}\label{circle:sub:modes}
Write $\hat h(k)=\int h(\omega)e^{-i k\vartheta}\dd\mu(\omega)$ for the Fourier coefficients of $h\in L^2(\mu)$, and $x=(r\cos\alpha,r\sin\alpha)$ for polar coordinates on $\R^2$.

\begin{lemma}[Extension of Fourier modes]\label{circle:lem:modes}
For $k\in\Z$, $E(e^{i k\vartheta})(x)=(-i)^{|k|}e^{i k\alpha}J_{|k|}(r)$. Let $q>6$, let $w\ge0$ be a radial function in $L^{q/(q-2)}(\R^2)$ and $v$ a radial function in $L^{q'}(\R^2)$. Then for every $h\in L^2(\mu)$
\[
 \int_{\R^2}w\,|Eh|^2\dd x=2\pi\sum_{k\in\Z}|\hat h(k)|^2\int_0^\infty w(r)J_{|k|}(r)^2\,r\dd r
\]
and
\[
 \int_{\R^2}v\,Eh\dd x=2\pi\,\hat h(0)\int_0^\infty v(r)J_0(r)\,r\dd r .
\]
\end{lemma}

\begin{proof}
\begin{argument}
\step Since $x\cdot\omega=r\cos(\vartheta-\alpha)$, $E(e^{i k\vartheta})(x)=e^{i k\alpha}\frac1{2\pi}\int_0^{2\pi}e^{-ir\cos\psi}e^{i k\psi}\dd\psi$. The sine part integrates to zero under $\psi\mapsto2\pi-\psi$, and \cite[10.9.2]{DLMF} gives $\frac1\pi\int_0^\pi e^{-ir\cos\psi}\cos(k\psi)\dd\psi=(-i)^{|k|}J_{|k|}(r)$.
\step For a trigonometric polynomial $h$, integrating $|Eh|^2=|\sum_k\hat h(k)(-i)^{|k|}e^{i k\alpha}J_{|k|}(r)|^2$ and $Eh$ over $\alpha\in[0,2\pi]$ gives both identities by orthogonality of $e^{i k\alpha}$.
\step Both sides of each identity are continuous on $L^2(\mu)$. On the left this follows from Hölder's inequality and the boundedness of $E:L^2\to L^q$. On the right, each coefficient $2\pi\int wJ_{|k|}^2r\dd r=\int w|E(e^{i k\vartheta})|^2$ is at most $\norm w_{q/(q-2)}\norm E^2$, and the sums converge by Parseval. Density of trigonometric polynomials finishes the proof.
\gold{Jacobi--Anger expansion via \cite[10.9.2]{DLMF}; the density argument is elementary.}
\end{argument}
\end{proof}

\subsubsection{Bessel estimates on the circle}\label{circle:sub:bessel}
\begin{lemma}[Classical Bessel facts]\label{circle:lem:bessel}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For $k\in\Z$ and real $x$, $J_k(x)=\frac1\pi\int_0^\pi\cos(x\sin\tau-k\tau)\dd\tau$ \cite[10.9.2]{DLMF}. Hence $|J_k^{(j)}(x)|\le1$ for all $j\ge0$, and $|J_0(x)|<1$ for $x\ne0$.
\item $|J_k(x)|\le2^{-1/2}$ for integers $k\ge1$ and real $x$ \cite[10.14.1]{DLMF}.
\item On $(0,\infty)$, $J_0=M\cos\theta$ with $M>0$ and $\theta$ continuously differentiable, $M^2\theta'=2/(\pi r)$ \cite[10.18.4, 10.18.8]{DLMF}, and
\[
 1-\frac1{8r^2}\le\frac{\pi r}2\,M(r)^2\le1\qquad(r>0).
\]
In particular $|J_0(r)|\le\sqrt{2/(\pi r)}$, and $J_0(r)^6r^2\le4/\pi^2$, for all $r>0$.
\item $\int_0^\infty J_k(r)^2\,r^{-1}\dd r=1/(2k)$ for integers $k\ge1$ \cite[10.22.57]{DLMF}.
\item The power series $J_m(x)=\sum_{j\ge0}(-1)^j(x/2)^{m+2j}/(j!\,(m+j)!)$, the recurrence $J_{m-1}+J_{m+1}=(2m/x)J_m$, the derivative formula $2^kJ_m^{(k)}=\sum_{i=0}^k(-1)^i\binom kiJ_{m-k+2i}$, and $J_{-n}=(-1)^nJ_n$ \cite[10.2.2, 10.6.1, 10.6.7, 10.4.1]{DLMF}.
\end{enumerate}
\end{lemma}

\begin{proof}
\begin{argument}
\step (i) Differentiating under the integral sign, $J_k^{(j)}(x)=\frac1\pi\int_0^\pi\sin^j\tau\,c_j(x\sin\tau-k\tau)\dd\tau$ with $c_j=\pm\cos$ or $\pm\sin$, so $|J_k^{(j)}|\le1$. The strict bound on $|J_0|$ is the strict bound on $|\phi|$ from Lemma~\ref{lem:bessel} in $d=2$.
\step (iii) By \cite[10.18.17]{DLMF} with $\nu=0$, $M^2\sim\frac2{\pi x}\bigl(1-\frac1{8x^2}+\cdots\bigr)$, and by \cite[\S10.18(iii)]{DLMF} the remainder after $n$ terms does not exceed the $(n+1)$st term in absolute value and has its sign, provided $n>\nu-\frac12$. With $n=1$ the remainder $\frac{\pi x}2M^2-1$ lies in $[-\frac1{8x^2},0]$. Then $|J_0|\le M\le\sqrt{2/(\pi r)}$, and $J_0^6r^2\le\min\{r^2,\,8/(\pi^3r)\}\le4/\pi^2$, the two bounds crossing at $r=2/\pi$.
\step (iv) Take $\mu=\nu=k$, $a=1$, $\lambda=1$ in \cite[10.22.57]{DLMF}, whose condition $\Rea(\mu+\nu+1)>\Rea\lambda>0$ holds: the value is $\Gamma(k)\Gamma(1)/(2\Gamma(1)^2\Gamma(k+1))=1/(2k)$.
\gold{All items are quoted from the DLMF (Version 1.2.8), equation numbers as cited; the inequalities derived in (i) and (iii) are elementary consequences written here.}
\end{argument}
\end{proof}

\section{Proof of Theorem~\ref{thm:stability}}\label{sec:proof-stability}
We first express the distance to the modulation family in terms of the
largest extension value. We then show that the moment loses a fixed
amount away from the modulation family and a quadratic amount near it.
\subsection{Recenter the maximum and identify the local question}\label{sec:centering}

Interpolation controls the absolute size of the extension moment. To decide
whether that size beats a constant, we first need a lower bound for the
constant's moment. Only its polynomial scale matters.

\begin{lemma}[Size of the comparison moment]\label{lem:moment}
For every $d\ge2$ and every finite real $q\ge\max\{d,Q_d\}$,
\Equation{eq:moment-lower}
\end{lemma}
\begin{proof}
\begin{argument}
\step The constant input has height close to one on a ball of radius $q^{-1/2}$.
Indeed, $q\ge d$ puts the ball $|x|\le\sqrt{d/q}$ inside the unit ball, where
the Bessel-series lower bound gives $\phi(x)\ge1-1/(2q)$. For real $q\ge1$,
Bernoulli's inequality yields
\[
 \left(1-\frac1{2q}\right)^q\ge1-\frac12=\frac12.
\]
The volume of this ball is $v_d(d/q)^{d/2}$. Integrating over it proves the
claim. The finite-exponent range assumed in the statement also ensures
that $M_q$ is finite.
\gold{Original manuscript: integrate the elementary Bessel lower bound at the fixed-dimension scale $q^{-1/2}$.}
\end{argument}
\end{proof}

We now normalize $\norm f_2=1$. The maximum modulus tells us exactly how
far $f$ is from a modulation. More importantly, the point where that maximum
is attained supplies the cancellations needed for the local estimate.

\Needspace{16\baselineskip}
\begin{lemma}[Maximum alignment]\label{lem:alignment}
For nonzero complex $f\in L^2(\mu)$, the extension $E f$ tends to zero at
infinity and attains a positive maximum modulus. If $\norm f_2=1$, then the
infimum defining $\delta(f)$ is attained and
\Equation{eq:distance}
A phase and a modulation, preserving all relevant norms and $\delta(f)$,
make
\Equation{eq:complex-moments}
If $a=1$, this aligned input is $f=1$ almost everywhere. If $a<1$, it has
the form
\Equation{eq:coordinates}
where $g$ satisfies
\Equation{eq:g}
Moreover, $\delta(f)^2\le t^2$.
\end{lemma}
Only the \emph{imaginary parts} of the first moments vanish. The input and
its extension are not assumed real-valued.

\begin{proof}
\begin{argument}
\step To use a maximizing point as the origin we need the maximum to be attained.
Since $\mu$ is a probability measure,
\[
 |E f(x)-E f(y)|\le\norm f_1|x-y|\le\norm f_2|x-y|.
\]
The extension is therefore Lipschitz. The finite-exponent estimate gives
$E f\in L^{Q_d}$. If $E f$ did not tend to zero at infinity, there would
be $\varepsilon>0$ and a sequence tending to infinity along which
$|E f|\ge\varepsilon$. A subsequence has disjoint balls of radius
$\varepsilon/(2\norm f_2)$. On every such ball the Lipschitz bound gives
$|E f|\ge\varepsilon/2$, contradicting finite $L^{Q_d}$ norm.

\step The extension is not identically zero. The Fourier transform of a nonzero
finite measure cannot vanish identically: Fourier inversion against
Schwartz test functions would otherwise annihilate the measure $f\mu$.
Continuity and decay thus imply that a positive maximum is attained. The
upper bound $a\le1$ follows from $\norm f_1\le\norm f_2=1$.

\step This maximum gives the distance to the modulation family. Indeed, for a
normalized input,
\[
 \norm{f-e^{i\theta}e^{iy\cdot\omega}}_2^2
 =2-2\Rea\bigl(e^{-i\theta}E f(y)\bigr).
\]
Optimizing the phase gives $2-2|E f(y)|$; the attained spatial maximum
therefore proves \eqref{eq:distance}, including attainment of the distance.
If $E f(y)=ae^{i\theta}$ at a maximum, replace $f$ by
$e^{-i\theta}e^{-iy\cdot\omega}f$. Its extension becomes
$e^{-i\theta}E f(x+y)$, so all norms and the distance are preserved, and
its value at zero is $a>0$.

\step The maximizing center supplies more than a large mean: it makes the
first spatial derivatives of $|Ef|^2$ vanish at zero. In the $j$th spatial
coordinate this reads
\[
 0=\partial_j|E f|^2(0)
   =2a\Ima\int\omega_j f(\omega)\dd\mu(\omega).
\]
Here $\partial_jE f(0)=-i\int\omega_jf\dd\mu$, and $a>0$ is real.
This proves precisely the imaginary-moment cancellation in
\eqref{eq:complex-moments}; no real-moment cancellation has been inferred.

\step The aligned mean fixes the normalization of the perturbation. Indeed,
$f/a-1$ has mean zero, so orthogonality to the constant gives
\[
 1=a^2\bigl(1+\norm{f/a-1}_2^2\bigr).
\]
If $a=1$, the perturbation is zero. Otherwise set
$t=\norm{f/a-1}_2=\sqrt{a^{-2}-1}$ and $g=(f/a-1)/t$. These definitions give
the coordinate formula, unit norm and mean zero for $g$, and its imaginary
first moments vanish because those of $f$ and of the constant do.

\step Finally,
\[
 t^2=\frac{(1-a)(1+a)}{a^2}\ge2(1-a)=\delta(f)^2,
\]
because $1+a\ge2a^2$ on $0<a\le1$. This completes both the geometric
identification and the cancellation needed in the local estimate.
\gold{Original manuscript: alignment uses the Fourier pairing with unit modulations and differentiates the squared modulus. Only the imaginary parts of the first moments vanish.}
\end{argument}
\end{proof}

The coordinate identity makes the division into local and non-local cases
exact: $a\ge(1+\tau_d^2)^{-1/2}$ is equivalent to $t\le\tau_d$, apart from
the already settled case $a=1$. Fix the dimensional interval by
\Equation{eq:tau}
This choice gives $\tau_d\le1$,
$\tau_d+\tau_d^2\le1/(6d)$, and $\tau_d\le\gamma_d/2$.
The first smallness condition preserves a quadratic spatial maximum; the
second preserves the strict spatial gap outside the unit ball.

What would finish the local case? The denominator in the aligned input is
known exactly. We only have to keep the unnormalized numerator from growing
with $q$. Fix $g$ satisfying \eqref{eq:g}, and write $G=Eg$ and $W_t=\phi+tG$.
For a fixed exponent $q$, we vary the real scalar $t$ in the normalized
numerator
\Equation{eq:H}

\Needspace{13\baselineskip}
\begin{proposition}[A sufficient local estimate]\label{prop:stability-criterion}
Fix $d\ge2$, $g$ satisfying \eqref{eq:g}, and a finite real $q>Q_d$.
Suppose that $K_d>0$, $q\ge4K_d$, and $H_q$ is twice continuously
differentiable on $[-\tau_d,\tau_d]$, with $H_q(0)=1$, $H_q'(0)=0$, and
$H_q''(t)\le K_d$ there. Then
\Equation{eq:local}
If these hypotheses hold with the same $K_d$ for every admissible $g$, then
every normalized aligned input in the local range satisfies
\Equation{eq:local-stability}
The case $a=1$ is included by its direct equality calculation.
\end{proposition}
\begin{proof}
\begin{argument}
\step Twice integrating the assumed second-derivative bound gives
$H_q(t)\le1+K_dt^2/2$. The exact $L^2$ normalization of $1+tg$ is
$\sqrt{1+t^2}$, so the quotient to control is
\[
 \frac{H_q(t)}{(1+t^2)^{q/2}}
 \le\frac{1+K_dt^2/2}{(1+t^2)^{q/2}}.
\]
This displays the two competing effects: numerator growth is controlled by
$K_d$, while the denominator gains the large factor $q$.

\step For $0\le t\le\tau_d\le1$, the logarithmic inequalities
$\log(1+t^2)\ge t^2/2$ and $\log(1+K_dt^2/2)\le K_dt^2/2$ imply
\[
 \log\frac{1+K_dt^2/2}{(1+t^2)^{q/2}}
 \le\frac{K_d}{2}t^2-\frac q4t^2
 \le-\frac q8t^2.
\]
The last step uses $q\ge4K_d$. This is \eqref{eq:local} and is strict for
$t>0$.

\step For an aligned input with $a\ge(1+\tau_d^2)^{-1/2}$ and $a<1$, the
coordinate identity gives $t\le\tau_d$ and $\delta(f)^2\le t^2$.
Thus the deficit is at least $1-e^{-q\delta(f)^2/8}$. For every $u\ge0$,
\[
 1-e^{-u/8}\ge\frac1{16}\min\{u,1\}.
\]
On $0\le u\le1$, concavity bounds the left side below by
$u(1-e^{-1/8})$, and $e^{1/8}\ge9/8$ gives $1-e^{-1/8}\ge1/9>1/16$.
For $u\ge1$, monotonicity gives the remaining case. Taking
$u=q\delta(f)^2$ proves \eqref{eq:local-stability}. When $a=1$, alignment
already gives the constant input and both deficits are zero.
\gold{Original manuscript: integral Taylor remainder, exact Hilbert-space normalization, and scalar logarithmic inequalities.}
\end{argument}
\end{proof}

This criterion resolves the normalization issue before we estimate any
second derivative. The remaining local task is precisely the uniform
curvature bound of Proposition~\ref{prop:uniform}. We first close the
other amplitude range, which requires no perturbative argument.
\subsection{The non-local case: interpolation excludes competitors}\label{sec:nonlocal}

A maximum separated from one produces an exponential loss. The finite
extension bound supplies the integrable factor, while the moment lower
bound shows that the comparison with $\phi$ costs only a power of $q$.
No information about derivatives or critical points is needed in this case.

\begin{proposition}[Non-local exclusion]\label{prop:nonlocal}
For each $d\ge2$ and every sufficiently large finite real $q$, depending
only on $d$, every complex $f\in L^2(\mu)$ with $\norm f_2=1$ satisfies
\Equation{eq:far}
\end{proposition}
\begin{proof}
\begin{argument}
\step Write $a=\norm{E f}_\infty$. Interpolation with the finite $Q_d$ estimate
and the polynomial lower bound for $M_q$ give the concrete comparison
\[
 \frac{\norm{E f}_q^q}{M_q}
 \le\frac{2M_{Q_d/2}}{v_dd^{d/2}}q^{d/2}a^{q-Q_d}.
\]
This is the only comparison needed in the non-local range.
The assumed bound on $a$ and $\tau_d\le1$ imply
\[
 \log a\le-\tfrac12\log(1+\tau_d^2)\le-\tau_d^2/4.
\]
For $q\ge2Q_d$, the exponential factor is therefore at most
$e^{-q\tau_d^2/8}$, proving
\Equation{eq:far-decay}
The prefactor is dimensional, because $M_{Q_d/2}$ is finite and depends only
on $d$. The logarithm of the right side is
$\log C_d+(d/2)\log q-q\tau_d^2/8$, which tends to $-\infty$.
It is consequently at most $1/2$ for every sufficiently large real $q$,
uniformly over all such inputs. This proves \eqref{eq:far}, on a whole real
half-line rather than only at a sequence of exponents.
\gold{Original manuscript: interpolate with one nonsharp exponent and use the polynomial lower bound for the constant moment.}
\end{argument}
\end{proof}

Thus no input in this range can attain the constant's quotient. All possible
competition is confined to the fixed interval $0\le t\le\tau_d$ in aligned
coordinates. It is essential that this interval does not shrink with $q$;
the next section proves a second-order estimate on the whole interval.
\subsection{The local case: a uniform second-order estimate}\label{sec:local}

The non-local case used only an upper bound on $|E f|$. Near a modulation
that is not enough: $\norm{E f}_\infty$ may be arbitrarily close to one.
We must compare the gain in the numerator with the known loss from the
$L^2$ normalization. This section proves that the numerator has bounded
curvature even as $q$ tends to infinity.

\subsubsection{The Gaussian model and the dangerous term}

The following is a scaling model, not a substitute for the proof. With the
dimension fixed, the Bessel series gives $\phi(r)=1-r^2/(2d)+O_d(r^4)$. On a small spatial neighborhood,
$|\phi(r)|^q$ therefore resembles $e^{-qr^2/(2d)}$ and concentrates on
$r\simeq q^{-1/2}$. A first Hessian term of the form $qr^2$ is bounded on
that scale. A second term of the form $q^2r^4$ is bounded too. An estimate
of size $q^2r^2$, however, would grow like $q$ and would not prove the
criterion in Section~\ref{sec:centering}.

This identifies the real purpose of maximum alignment. Mean zero gives
$G(0)=0$ for $G=E g$. The vanishing imaginary first moments make the linear
part of $G$ purely imaginary. Hence $G$ is first order in $r$, but $\Rea G$
is second order. The second Hessian term must retain this real-part
structure. Bounding it immediately by $q^2|\phi+tG|^{q-2}|G|^2$ would discard
exactly the gain we need.

There are two further obstacles that the model does not address. The
estimate must hold for every $|t|\le\tau_d$, not only at $t=0$; a second
variation at the constant alone does not provide that uniformity. Also,
the spatial tail and differentiation of the full integral must be paid
for. A quadratic envelope handles the fixed perturbation interval, and the
finite-exponent bound handles both integrability and the tail.

\Needspace{12\baselineskip}
\begin{proposition}[Uniform numerator curvature]\label{prop:uniform}
For each $d\ge2$ there is a finite $K_d>0$ such that, for every sufficiently
large finite real $q$ depending only on $d$, and every complex $g$ satisfying
\eqref{eq:g}, the function $H_q$ in \eqref{eq:H} is twice continuously
differentiable on $[-\tau_d,\tau_d]$ and satisfies
\Equation{eq:uniform}
Consequently,
\Equation{eq:taylor}
The same $K_d$, interval, and lower threshold for $q$ work for every such
$g$. In particular, $K_d$ is independent of $q$.
\end{proposition}
\begin{proof}
\begin{argument}
\step The Hessian will use two different orders of vanishing: we need $G=Eg$
to be of first order at the origin, but its real part to be of second
order. To see the first bound, use mean zero to subtract one from the
Fourier phase:
\[
 G(x)=\int(e^{-ix\cdot\omega}-1)g(\omega)\dd\mu(\omega).
\]
Since $\norm g_1\le\norm g_2=1$ and $|e^{-iu}-1|\le|u|$, this gives a
linear bound for $G$. To improve the bound for its real part, subtract the
linear phase term as well. The vector $\int\omega g\dd\mu$ is real because
its imaginary part vanishes. Therefore the linear term
$-ix\cdot\int\omega g\dd\mu$ is purely imaginary and does not contribute
to $\Rea G$.

\step The integral Taylor remainder satisfies $|e^{-iu}-1+iu|\le u^2/2$. Integrating
it against $g$, and using $|x\cdot\omega|\le|x|$, gives the three bounds
\Equation{eq:G}
The second bound is the gain that would generally be unavailable at an
arbitrary center. We will use the linear bound in the first Hessian term,
but the quadratic real-part bound in the second.

\step We now compute the second derivative for fixed $x$ and justify moving it
under the integral. For fixed $z,w\in\C$ and $q>2$, differentiation in the
real variable $t$ gives
\Equation{eq:scalar}
At $z+tw=0$ the right side has continuous value zero, since
$|\Rea((z+tw)\overline w)|\le|z+tw||w|$. In particular, the expression is
nonnegative and at most $q(q-1)|z+tw|^{q-2}|w|^2$.

\step For the rest of the proof write $W_t=\phi+tG$. The finite-exponent bound
puts both $\phi$ and $G$ in $L^{Q_d}\cap L^\infty$. For a fixed
$q\ge Q_d$ and $|t|\le\tau_d$, the integrand and its first two derivatives
are bounded by a constant depending on this $q$ times
$(|\phi|+|G|)^q$. This majorant is integrable, because $|\phi|+|G|\le2$ and
\[
 (|\phi|+|G|)^q\le2^{q-Q_d}(|\phi|+|G|)^{Q_d}.
\]
Dominated convergence justifies two derivatives and their continuity.
The majorant here need not be uniform in $q$: it establishes differentiation
for each $q$. Uniformity in $q$ comes from the spatial estimates below.

\step On the unit ball we claim that the perturbed extension retains a
quadratic maximum throughout the input interval. Indeed, for $r=|x|\le1$
the reality of $\phi$, the quadratic Bessel bound, and the cancellations give
\[
 |W_t|^2=\phi^2+2t\phi\Rea G+t^2|G|^2
 \le1-\frac{r^2}{2d}+(\tau_d+\tau_d^2)r^2.
\]
Our fixed choice of interval satisfies
$\tau_d+\tau_d^2\le1/(6d)$. Thus the perturbed extension retains a strict
quadratic maximum, uniformly over the whole interval. At the same time,
\[
 |\Rea(W_t\overline G)|
 =|\phi\Rea G+t|G|^2|
 \le(1/2+\tau_d)r^2\le r^2.
\]
Together these give
\Equation{eq:core-envelope}
The two conclusions serve different roles: the first supplies the Gaussian
weight, and the second preserves the extra two powers of $r$ in the
potentially dangerous Hessian term.

\step For $q\ge8$, the inequality $q-4\ge q/2$ and the quadratic envelope give
\[
 |W_t|^{q-4}
 \le\left(1-\frac{r^2}{3d}\right)^{(q-4)/2}
 \le e^{-qr^2/(12d)}.
\]
The same estimate holds for $|W_t|^{q-2}$. Substituting into the two terms
of the exact scalar Hessian, rather than first replacing it by its coarse
upper bound, proves
\Equation{eq:core-hessian}
This is the rigorous form of the scaling model: $qr^2$ and $q^2r^4$ occur
with the same Gaussian localization.

\step We can now extend this nonnegative majorant to all of $\R^d$ for integration.
The change of variables $x=q^{-1/2}y$ gives
\[
 \int_{|x|\le1}\frac{\dd^2}{\dd t^2}|W_t(x)|^q\dd x
 \le q^{-d/2}\int_{\R^d}(|y|^2+|y|^4)e^{-|y|^2/(12d)}\dd y.
\]
The remaining Gaussian integral is a finite dimensional constant. The
moment lower bound $M_q\ge c_dq^{-d/2}$ cancels exactly the same power of
$q$ in the numerator. The spatial core therefore contributes a bounded constant to $H_q''$,
independent of $q$, $g$, and $t$ in the fixed interval.

\step Outside the ball, a fixed gap replaces the orders of vanishing used in
the core. For $|x|\ge1$, the bound $|G|\le1$ gives
\[
 |W_t(x)|\le1-\gamma_d+\tau_d\le1-\gamma_d/2<1.
\]
Here it is safe to use the coarser scalar bound. For $q\ge Q_d$,
\[
 \int_{|x|\ge1}\frac{\dd^2}{\dd t^2}|W_t|^q
 \le q^2(1-\gamma_d/2)^{q-Q_d}
       \int|W_t|^{Q_d-2}|G|^2.
\]
H\"older with exponents $Q_d/(Q_d-2)$ and $Q_d/2$ bounds the last integral
by $\norm{W_t}_{Q_d}^{Q_d-2}\norm G_{Q_d}^2$. The finite extension estimate
applied to $1+tg$ and to $g$ gives
\[
 \norm{W_t}_{Q_d}^{Q_d-2}\norm G_{Q_d}^2
 \le M_{Q_d/2}(1+t^2)^{(Q_d-2)/2}.
\]
Indeed, mean zero gives $\norm{1+tg}_2^2=1+t^2$; this identity is valid for
complex $g$. The same finite-exponent constant has total power one in the
product, so it has not been multiplied by an additional loss depending on
$q$. After the moment lower bound, we obtain
\Equation{eq:tail-hessian}
All constants on the right are dimensional. Its logarithm, apart from a
fixed constant, is
$(d/2+2)\log q+(q-Q_d)\log(1-\gamma_d/2)$, which tends to $-\infty$.
Thus this contribution is at most one for every sufficiently large real
$q$, uniformly in $g$ and $|t|\le\tau_d$.

\step Adding the core constant and one defines a finite $K_d$ independent of
$q$. Positivity of the scalar Hessian gives $H_q''\ge0$. This proves the
uniform second-derivative bound.

\step To use the curvature bound we still need to cancel the linear term
at $t=0$. Since $H_q(0)=1$, it remains to show $H_q'(0)=0$. Rotation
invariance and Fubini give, for every $r\ge0$,
\[
 \int_{\Sph}G(r\theta)\dd\mu(\theta)
 =\int_{\Sph}g(\omega)
       \left(\int_{\Sph}e^{-ir\theta\cdot\omega}\dd\mu(\theta)\right)
       \dd\mu(\omega)
 =\phi(r)\int g\dd\mu=0.
\]
The derivative of the moment at zero has radial weight
$q|\phi(r)|^{q-2}\phi(r)$ and angular factor $\Rea G(r\theta)$. Its absolute
integrability was justified in the differentiation step. Polar coordinates
and the displayed angular identity therefore give $H_q'(0)=0$, even when
$\phi$ changes sign.

\step Finally, for either sign of $t$ in the fixed interval, Taylor's formula is
\[
 H_q(t)=1+t^2\int_0^1(1-s)H_q''(st)\dd s.
\]
The uniform curvature bound gives \eqref{eq:taylor}. The estimate concerns
the entire nonlinear interval, not only the second variation at the
constant.
\gold{Original manuscript: two orders of vanishing in the complex scalar Hessian. Gaussian core scaling and finite-exponent H"older control the entire interval; no sharp even exponent is used.}
\end{argument}
\end{proof}

The obstruction identified by the model has now disappeared. Gaussian
scaling bounds the spatial core, and a fixed spatial gap absorbs the
polynomial Hessian factors in the tail. The numerator costs at most
$K_dt^2/2$, whereas normalization gains a multiple of $qt^2$.
\subsection{Completion: sharpness, stability, and restriction}\label{sec:completion}

The proof now closes without a further estimate. We choose one dimensional
threshold that makes the non-local exclusion valid, makes the numerator
curvature uniform, and ensures $q\ge4K_d$. The two amplitude ranges then
cover every input. Their strict losses also identify equality.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:stability}]
\begin{argument}
\step Fix $d$. Choose a finite $P_d^{\mathrm{stab}}\ge16d$ large enough that the non-local
exclusion and the uniform numerator estimate hold for every real
$q\ge P_d^{\mathrm{stab}}$, and enlarge it so that $P_d^{\mathrm{stab}}\ge4K_d$. These choices are possible
because all constants and lower thresholds depend only on $d$. In
particular, $q\ge P_d^{\mathrm{stab}}$ is in the finite-exponent and moment-lower-bound
ranges used throughout.

\step For $\norm f_2=1$, align a positive maximum at zero. If $a=1$, the aligned
input is constant. If $a\ge(1+\tau_d^2)^{-1/2}$ and $a<1$, its coordinates
have $0<t\le\tau_d$. The uniform estimate gives all hypotheses of the local
criterion, so its deficit is at least
$\frac1{16}\min\{q\delta(f)^2,1\}$. If
$a<(1+\tau_d^2)^{-1/2}$, non-local exclusion gives deficit at least $1/2$,
which is larger than the same claimed lower bound. The boundary can be
assigned to the local range; the cases have no gap.

\step This proves the global stability inequality and, in particular, the sharp
$L^2$ bound. If equality holds, stability forces $\delta(f)=0$. The distance
is attained by maximum alignment, so the input is a unit-norm modulation
with a constant phase. Conversely, those functions attain equality because
phases preserve the extension modulus and modulations translate it.
Homogeneity gives the sharp inequality and full complex equality family
for arbitrary nonzero $L^2$ inputs. The zero input is immediate.

\step Finally, for $2\le p\le\infty$, probability-measure H\"older gives
\[
 \norm{E f}_q\le M_q^{1/q}\norm f_2\le M_q^{1/q}\norm f_p.
\]
Equality between the outer terms for a nonzero input forces equality in
the $L^2$ estimate, hence the form \eqref{eq:equality}. Such functions have
constant modulus and therefore also attain equality in the surface-norm
comparison, including when $p=\infty$. The constant input has quotient
$M_q^{1/q}$, proving optimality.
\gold{Assembly of the two ranges in the original manuscript. Homogeneity, attainment of the distance, and probability-measure H"older give the equality cases and larger input exponents.}
\end{argument}
\end{proof}

The restriction statement is a dual formulation of the same inequality,
not an additional sharp restriction input.
\begin{proof}[Proof of Corollary~\ref{cor:restriction}]
\begin{argument}
\step For a Schwartz function $h$ and $f\in L^p(\mu)$, Fubini gives
\[
 \int_{\Sph}\widehat h(\omega)\overline{f(\omega)}\dd\mu(\omega)
 =\int_{\R^d}h(x)\overline{E f(-x)}\dd x.
\]
The reflection occurs because both Fourier transforms use the negative
phase convention. It preserves the spatial norm. H\"older and the sharp
extension theorem thus bound the absolute value by
$M_q^{1/q}\norm h_{q'}\norm f_p$. Taking the supremum over
$\norm f_p\le1$ gives the restriction estimate. This norm duality is also
valid for $p=\infty$, where the target surface norm is $L^1$.

\step Schwartz functions are dense in $L^{q'}$, and the target $L^{p'}(\mu)$ is
complete, so the restriction operator extends uniquely with the stated
bound. Taking the two norm suprema in the opposite order identifies its
operator norm with that of extension (with reflection). Therefore the
constant is optimal. No equality classification for restriction inputs is
being asserted.

\step The rectangle in \eqref{eq:region} is exactly $p\ge2$, $q\ge P_d^{\mathrm{stab}}$ for
positive reciprocal coordinates. Since $P_d^{\mathrm{stab}}\ge2$, its interior contains
$B_{1/P_d^{\mathrm{stab}}}(0,0)\cap(0,\infty)^2$. The extension conclusion and its equality
classification therefore hold on that ball as well.
\gold{Standard duality in the negative-phase normalization, including the $L^{q\prime}$ density extension and $p=\infty$.}
\end{argument}
\end{proof}

The argument requires only a nonsharp dimensional finite-exponent estimate.
Its distinctive step is the uniform nonlinear estimate on a fixed
neighborhood of the modulation family. The maximizing center both measures
that neighborhood exactly and removes the real linear term responsible
for a potentially growing Hessian.

\section{Proof of Theorem~\ref{thm:cutoffs}}\label{sec:proof-cutoffs}
\subsection{What estimates suffice for sharpness?}\label{sec:criterion}

The first proof controls curvature by a fixed $K_d$, but does not
control its size as $d$ grows. Indeed, already the integral of the
Gaussian weight in \eqref{eq:core-hessian}, after the rescaling
$x=q^{-1/2}y$, is $(12\pi d)^m$. Dividing by the ball constant
$v_d d^m/2$ in \eqref{eq:moment-lower} leaves $2\cdot 12^m\Gamma(m+1)$,
before including the powers of $|y|$. Also, the exterior bound pays a
term of size $\tau_d$ against the spatial gap. We keep the amplitude
split and the exact normalization from that proof. To sharpen the cutoff,
we change the estimates on both sides of the split and ask only that
the curvature bound be at most $q$. The following criterion says what
the estimates must supply before we choose parameters. For each fixed
$d$, the choices are the spatial scale $s$, the input radius $\tau$, the
available finite-exponent bounds, and the sufficient cutoff $P$. The
tests at $P$ will suffice for every real $q\ge P$.

\subsubsection{The numerator and the two errors}

We use the aligned coordinates \eqref{eq:coordinates} and the same
normalized numerator $H_q(t)$ as in \eqref{eq:H}. This time we reduce to
real-valued extensions before alignment, so $G=Eg$ is real and all first
moments of $g$ vanish; see Lemma~\ref{lem:real-alignment}. For fixed
$q$ and $g$ the moment quotient is again $H_q(t)/(1+t^2)^{q/2}$.
Since $H_q(0)=1$ and $H_q'(0)=0$, it suffices to control $H_q''$ by $q$
for the whole input interval. The spatial core and tail give the two
terms in the bound $K+T(q)$. A different estimate, $A(q)$, handles
inputs outside that interval.

\subsubsection{Parameters and their roles}

With $m=d/2$ as in Section~\ref{sec:background}, a \emph{finite-exponent input} is a proved pair $(Q,U)$, with $2<Q<\infty$,
such that
\Equation{eq:finite-input}
The factor $(2\pi d)^m$ matches the moment lower bound below. At least one
such pair exists in every dimension. The explicit pairs used in
Table~\ref{tab:cutoffs} are proved in Section~\ref{app:inputs}.

Choose a dimensionless spatial parameter $0<s\le2$. It fixes the core radius
\[
 R=\sqrt{sd}.
\]
Choose a perturbation interval $\abs t\le\tau$, where $\tau>0$.
The pointwise cancellation coefficient is
\[
 \alpha=\sqrt{\frac{d-1}{2(d+2)}}.
\]
The resulting coefficient in the quadratic core bound is
\Equation{eq:c}
We will require $c>0$.

Let $b$ be a proved bound satisfying
\Equation{eq:b-property}
Lemma~\ref{lem:radialgap} gives an explicit choice. The mean-zero projection
improves the exterior bound for $\phi+tEg$ to
\Equation{eq:rho}
provided $b^2(1+\tau^2)\le1$. We require $\rho<1$ as well.

The shift in the moment lower bound is
\Equation{eq:beta}
Finally, the exact core integration gives the exponent-independent bound
\Equation{eq:K}

\subsubsection{The two tests at one exponent}

Different finite-exponent pairs may be used for different parts of the
argument. Use $(Q_t,U_t)$ for the spatial tail. Its Hessian bound is
\Equation{eq:T}
Use $(Q_o,U_o)$ for the complementary amplitude range. Its moment bound is
\Equation{eq:A}
The subscripts distinguish their roles; the pairs may coincide.

\begin{proposition}[Elementary sufficient criterion]\label{prop:criterion}
Assume $c>0$, $0<b<1$, $\rho<1$, and $b^2(1+\tau^2)\le1$.
Let $P>\max\{Q_t,Q_o,4\}$. Suppose the two monotonicity tests hold:
\Equation{eq:tail-mono}
\Equation{eq:out-mono}
Suppose also that
\Equation{eq:local-check}
and
\Equation{eq:out-check}
Then \eqref{eq:sharp} holds for every finite real $q\ge P$, with exactly
the nonzero equality cases \eqref{eq:equality}.
\end{proposition}

\begin{proposition}[Criterion using published even bounds]\label{prop:entrance-criterion}
Suppose $3\le d\le7$, and define
\[
 c_d=2d-1-\mathbf1_{d=4}.
\]
In Proposition~\ref{prop:criterion}, the conditions involving $(Q_o,U_o)$,
\eqref{eq:out-mono}, and \eqref{eq:out-check} may be replaced by
\Equation{eq:entrance-check}
Retain $P>\max\{Q_t,4\}$ and all the core, spatial-gap, and tail conditions.
The conclusion is unchanged.
\end{proposition}
\subsection{The reference profile and nonsharp finite bounds}\label{sec:spatial}
The sufficient criterion needs a denominator with the right dimensional scale, a strict spatial gap, and one finite extension bound. We establish these independently of sharpness. The standard tools are in Section~\ref{sec:background}; every estimate below is tailored to the present comparison.

\subsubsection{A quadratic lower bound and a quartic upper bound}
The denominator will come from the positive part of a quadratic lower bound. The perturbed core needs a quartic correction to the square of the profile, so that its quadratic coefficient stays close to one as the dimension grows.
\Needspace{9\baselineskip}
\begin{lemma}[Reference-profile comparisons]\label{lem:profile}
For every $r\ge0$, the real radial profile $\phi=E1$ satisfies
\Equation{eq:phi-lower}
and
\Equation{eq:phi-square}
\end{lemma}
\begin{proof}
\begin{argument}
\step We use global bounds on the cosine so that both comparisons hold for
every radius. Averaging $\cos z\ge1-z^2/2$ with $z=r u$ gives
\eqref{eq:phi-lower} by the second coordinate moment.
For independent sphere coordinates $u,v$,
$\phi(r)^2=\mathbb E\cos(r(u-v))$. Here
\[
 \mathbb E(u-v)^2=\frac2d,
 \qquad
 \mathbb E(u-v)^4=\frac{12(d+1)}{d^2(d+2)}.
\]
Averaging $\cos z\le1-z^2/2+z^4/24$ with $z=r(u-v)$ now gives
\eqref{eq:phi-square}.
\gold{Elementary Taylor bounds for cosine and the two coordinate moments; the difference of two independent coordinates gives the quartic bound.}
\end{argument}
\end{proof}
\subsubsection{The moment denominator}

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:beta-moment}
For every real $q>0$,
\Equation{eq:moment-exact}
With $\beta$ as in \eqref{eq:beta}, this implies
\Equation{eq:moment}
These are lower bounds even before finiteness is known.
\end{lemma}
\begin{proof}
\begin{argument}
\step \emph{1. Integrate the positive quadratic lower bound.}
On $r\le\sqrt{2d}$, \eqref{eq:phi-lower} is nonnegative. Polar coordinates
and $u=r^2/(2d)$ give
\begin{align*}
 M_q
 &\ge\frac{2\pi^m}{\Gamma(m)}
       \int_0^{\sqrt{2d}}(1-r^2/(2d))^q r^{d-1}\dd r\\
 &=\frac{(2\pi d)^m}{\Gamma(m)}
       \int_0^1(1-u)^q u^{m-1}\dd u.
\end{align*}
The beta integral proves \eqref{eq:moment-exact}.

\step \emph{2. Bound the gamma ratio.}
If $m$ is integral, AM--GM gives
\[
 \frac{\Gamma(q+m+1)}{\Gamma(q+1)}
 =\prod_{j=1}^m(q+j)
 \le\bigl(q+(m+1)/2\bigr)^m.
\]
For $m=n+1/2$, the standard gamma half-step bound \eqref{eq:gamma-upper}, applied at $x=q+n+1$, supplies the remaining half factor. The remaining full factors are
$q+1,\ldots,q+n$, together with a half factor $(q+n+1)^{1/2}$.
Weighted AM--GM bounds their product by $(q+\beta)^m$, because their
weighted mean is
\[
 q+\frac{(n+1)^2}{2n+1}
 =q+\frac{m+1}2+\frac1{8m}.
\]
This proves \eqref{eq:moment} in both cases.
\gold{Original manuscript: the Gaussian-scale comparison is retained exactly by a radial beta integral and half-step gamma bounds.}
\end{argument}
\end{proof}

\subsubsection{The spatial gap}

\Needspace{12\baselineskip}
\begin{lemma}\label{lem:radialgap}
For $0<R\le\sqrt{2d}$, a valid choice in \eqref{eq:b-property} is
\Equation{eq:b}
This choice satisfies $0<b<1$. Also, $\abs{\phi(x)}<1$ for every $x\ne0$.
In dimension two there is the additional bound
\Equation{eq:circle-decay}
Consequently, for $d=2$ and $R\ge1$, one may use the smaller of the bounds
\eqref{eq:b} and $b^2=3/(4R)$.
\end{lemma}

The proof first integrates the ordinary radial energy. Only the final part,
which supplies the circle refinement, uses a transformed energy.

\begin{proof}
\begin{argument}
\step \emph{1. Integrate the radial energy.}
Differentiation under the sphere integral gives $\Delta\phi=-\phi$.
Therefore
\Equation{eq:ode}
and
\Equation{eq:energy}
Using $z\sin z\ge z^2-z^4/6$ and \eqref{eq:moments} gives
\[
 -\phi'(r)\ge\frac rd
           \left(1-\frac{r^2}{2(d+2)}\right).
\]
The right side is nonnegative on $0\le r\le R$. It may therefore be
squared and inserted into \eqref{eq:energy}. Since the energy at zero is
one, integration yields
\[
 \phi(R)^2+\phi'(R)^2
 \le1-\frac{d-1}{d^2}
 \left[R^2-\frac{R^4}{2(d+2)}+\frac{R^6}{12(d+2)^2}\right].
\]
The energy is nonincreasing beyond $R$, proving the bound for all $r\ge R$.
The loss is positive. The energy at a positive radius is itself positive,
by uniqueness for \eqref{eq:ode} away from zero. Hence $0<b<1$.
Moreover, $-\phi'(r)>0$ for sufficiently small positive $r$. Integrating
\eqref{eq:energy} over such an interval inside $(0,r)$ gives an energy
strictly smaller than one at any $r>0$. This proves the unique-maximum
statement for $\abs\phi$.

\step \emph{2. Use the transformed energy on the circle.}
For $d=2$, put $v(r)=\sqrt r\,\phi(r)$. Equation~\eqref{eq:ode} becomes
\[
 v''+(1+1/(4r^2))v=0.
\]
The corresponding energy satisfies
\[
 \frac{\dd}{\dd r}\bigl[v'^2+(1+1/(4r^2))v^2\bigr]
 =-\frac{v^2}{2r^3}.
\]
Taylor bounds and \eqref{eq:moments}, evaluated at one, give
\[
 \frac34\le\phi(1)\le\frac{49}{64},
 \qquad
 \frac7{16}\le-\phi'(1)\le\frac12.
\]
Thus $-1/8\le v'(1)\le0$, and the energy there is at most
\[
 \frac1{64}+\frac54\left(\frac{49}{64}\right)^2<\frac34.
\]
For $r\ge1$, the same energy bounds $v(r)^2$ by $3/4$. Since
$v(r)^2=r\phi(r)^2$, this proves \eqref{eq:circle-decay}.
\gold{Original manuscript: the radial Helmholtz equation gives the decreasing energy; the circle variant uses the equation for $\sqrt r\,\phi(r)$.}
\end{argument}
\end{proof}

\subsubsection{One finite-exponent bound}

For $d\ge3$ one may take $Q=4d$, and for $d=2$ one may take $Q=12$.
These values exceed $4d/(d-1)$, so the $TT^*$ estimate in
Proposition~\ref{prop:finite} gives a finite-exponent input with
$U=M_{Q/2}/(2\pi d)^m$ and $Ef\in L^q(\R^d)$ for all $q\ge Q$.
Section~\ref{app:inputs} gives explicit bounds for certification.
\subsection{Maximum alignment for real extensions}\label{sec:alignment}

To exploit angular averaging we need the extension of the perturbation,
not just its real part, to vanish to second order. A reduction to
real-valued extensions gives this cancellation at an attained maximum.
The input itself is not assumed real-valued. The reduction below is the
antipodal-conjugation argument of \cite[Proposition~2.1]{OeSQ}.
The reconstruction of complex equality cases is postponed to
Section~\ref{sec:criteria-proofs}.

\Needspace{6\baselineskip}
\Needspace{17\baselineskip}
\begin{lemma}[Aligned coordinates]\label{lem:real-alignment}
Let $f$ satisfy \eqref{eq:hermitian} and $\norm f_2=1$. Its extension attains
a positive maximum modulus $a\le1$. After a modulation and a sign change,
either $f=1$ almost everywhere, or $f$ has the form \eqref{eq:coordinates},
where $g$ satisfies \eqref{eq:hermitian}, $\norm g_2=1$, and
\Equation{eq:g-moments}
In particular, $G=Eg$ is real-valued.
\end{lemma}
\begin{proof}
\begin{argument}
\step By Lemma~\ref{lem:alignment}, a maximum modulus is attained. The extension
is real, so at the maximizing point the phase used in that lemma is just
a sign. A modulation and that sign preserve \eqref{eq:hermitian}, and we
therefore still have a real-valued extension after alignment.

\step In this setting $Ef$ itself has a maximum at zero. Differentiating with
respect to the $j$th spatial coordinate there gives
\[
 0=\partial_{x_j}Ef(0)=-i\int_{\Sph}\omega_j f(\omega)\dd\mu(\omega).
\]
Thus every first moment vanishes, not merely its imaginary part. If $a=1$,
Lemma~\ref{lem:alignment} gives the constant. Otherwise its coordinates
\eqref{eq:coordinates} give $g=(f/a-1)/t$. This $g$ has mean zero, has
unit norm, and inherits both the full first-moment cancellation and
\eqref{eq:hermitian}.
\gold{Original manuscript: the real-output maximum makes every first moment vanish, improving the cancellation of the general complex alignment.}
\end{argument}
\end{proof}
\subsection{Angular cancellation and uniform numerator curvature}\label{sec:hessian}

Keep the parameters of Section~\ref{sec:criterion} and fix a direction $g$
as in Lemma~\ref{lem:real-alignment}. We bound the curvature of $H_q(t)$
on the entire interval $|t|\le\tau$, with $q$ and $g$ fixed in each
differentiation. The bound must be independent of the direction $g$.

\Needspace{11\baselineskip}
\begin{proposition}\label{prop:hessian}
Assume the core and spatial-gap conditions of Proposition~\ref{prop:criterion}.
Let $(Q_t,U_t)$ be a finite-exponent input. For every finite real
$q>\max\{Q_t,4\}$, the function $H_q$ is twice continuously differentiable
on $[-\tau,\tau]$. It satisfies
\Equation{eq:H-initial}
and
\Equation{eq:H-second}
The bound is uniform over all admissible $g$.
\end{proposition}

We first use the vanishing moments to estimate $G$ pointwise and in
angular mean square. The second estimate is what allows the beta integral
on the core to retain the dependence on dimension. The pointwise
projection estimate will pay for the tail.

\subsubsection{Pointwise and angular cancellation}

\Needspace{12\baselineskip}
\begin{lemma}\label{lem:cancel}
If $\norm g_2=1$ and $g$ satisfies \eqref{eq:g-moments}, then, for every
$r\ge0$,
\Equation{eq:pointwise}
\Equation{eq:angular}
For any mean-zero unit input, one also has
\Equation{eq:projection}
\end{lemma}
\begin{proof}
\begin{argument}
\step To bound $Eg(r\theta)$ after alignment, we only need the part of the
plane wave orthogonal to degrees zero and one. Fix $r$ and $\theta$,
put $u=\theta\cdot\omega$, and view $V=e^{-iru}$ as a function of $\omega$.
Write $P_\ell$ for orthogonal projection onto spherical harmonics of
degree $\ell$. Direct integration gives
\[
 P_0V=\phi(r),\qquad P_1V=i d\phi'(r)u.
\]
Thus the squared norm remaining after degrees zero and one are removed is
\Equation{eq:C-definition}
The eigenvalues of $-\Delta_{\Sph}$ are
$\lambda_\ell=\ell(\ell+d-2)$. For $\ell\ge2$,
\[
 \lambda_\ell(\lambda_\ell-d+1)\ge2d(d+1).
\]
The degree-zero and degree-one terms vanish in the corresponding spectral
quadratic form. Therefore
\[
 2d(d+1)C(r)
 \le\norm{\Delta_{\Sph}V}_2^2-(d-1)\norm{\nabla_{\Sph}V}_2^2.
\]
Since $\abs{\nabla_{\Sph}u}^2=1-u^2$ and
$\Delta_{\Sph}u=-(d-1)u$, differentiation gives
\[
 \Delta_{\Sph}V=\bigl[-r^2(1-u^2)+ir(d-1)u\bigr]V.
\]
The bracketed terms are real and imaginary. Using \eqref{eq:moments},
\begin{align*}
 \norm{\nabla_{\Sph}V}_2^2&=r^2\frac{d-1}{d},\\
 \norm{\Delta_{\Sph}V}_2^2
 &=r^4\frac{(d-1)(d+1)}{d(d+2)}+r^2\frac{(d-1)^2}{d}.
\end{align*}
The quadratic terms cancel, so
\Equation{eq:C}
The moments of $g$ remove $P_0V$ and $P_1V$ from its pairing with the plane
wave. Cauchy--Schwarz now proves \eqref{eq:pointwise}.

\step To gain a dimensional factor, we now use the angular mean square rather
than the pointwise bound. Recall the multiplier modulus $b_\ell(r)$ and
dimension $N_\ell$ from Section~\ref{sec:background}. The
plane-wave expansion, the addition formula, and Parseval give
\[
 C(r)=\sum_{\ell\ge2}N_\ell b_\ell(r)^2
\]
and
\[
 \int_{\Sph}\abs{Eg(r\theta)}^2\dd\mu(\theta)
 =\sum_{\ell\ge2}b_\ell(r)^2\norm{P_\ell g}_2^2.
\]
These identities use the usual Funk--Hecke multiplier on each harmonic
space; no comparison of Bessel functions is assumed.
For $\ell\ge2$,
\[
 N_\ell\ge N_2=\frac{(d-1)(d+2)}2.
\]
For $d\ge3$ this follows from
$N_\ell=(2\ell+d-2)(\ell+d-3)!/[\ell!(d-2)!]$; for $d=2$, every
nonconstant harmonic space has dimension two. Hence each
$b_\ell(r)^2\le C(r)/N_2$. Since $\sum\norm{P_\ell g}_2^2=1$,
\eqref{eq:C} proves \eqref{eq:angular}.

\step Outside the core, we need a bound small where $|\phi|$ is large. If
$\int g\dd\mu=0$, pair $g$ with the plane wave minus its constant
projection. That remainder has squared norm $1-\phi(r)^2$.
Cauchy--Schwarz proves \eqref{eq:projection}.
\gold{Original manuscript: the Laplace--Beltrami quadratic form discards degrees zero and one. The multiplier identity is Funk--Hecke; dividing by harmonic multiplicity gives the angular improvement.}
\end{argument}
\end{proof}

The angular estimate does not change the target into a mixed-norm extension inequality. It will be used only after the remaining Hessian factor has a radial upper bound. The integral we control is still the ordinary spatial $L^q$ moment.

\subsubsection{The exact core integral}

\begin{lemma}\label{lem:core}
For every $q>\max\{Q_t,4\}$ and $\abs t\le\tau$,
\Equation{eq:core}
\end{lemma}
\begin{proof}
\begin{argument}
\step We first bound the perturbed profile by a radial quadratic envelope, so
only the squared perturbation will need to be averaged in angle. By \eqref{eq:phi-square},
\eqref{eq:pointwise}, and $\abs\phi\le1$, on $r\le R$ one has
\begin{align*}
 \abs{W_t}^2
 &\le1-\frac{r^2}d+\frac{d+1}{2d^2(d+2)}r^4
             +2\tau\alpha\frac{r^2}d
             +\tau^2\alpha^2\frac{r^4}{d^2}\\
 &\le1-c r^2/d.
\end{align*}
The last step uses $r^2\le sd$ and gives precisely \eqref{eq:c}.
The envelope stays positive on the core, because
\[
 cs\le s-\frac{d+1}{2(d+2)}s^2
 \le\frac{d+2}{2(d+1)}<1.
\]

\step This radial bound leaves us free to use the angular mean square of $G$.
For each $x$ we hold $G(x)$, $\phi(x)$ and $q$ fixed and differentiate
in $t$. Since $W_t,G$ are real and $q>2$,
\Equation{eq:scalar-hessian}
with continuous value zero when $W_t=0$.
After angular averaging, \eqref{eq:angular} bounds this by
\[
 \frac{q(q-1)}{d^2(d+2)^2}
       r^4(1-cr^2/d)^{(q-2)/2}.
\]
Extend this nonnegative radial majorant to $0\le r\le\sqrt{d/c}$.
This extension concerns the majorant only; no bound on $W_t$ outside the
original core is being asserted.

\step We can now match the radial integral with the beta lower bound for $M_q$.
Polar coordinates give
\Equation{eq:beta-core-integral}
Multiply by the preceding coefficient and divide by the lower bound
\eqref{eq:moment-exact}. The result is
\Equation{eq:exactcore}
where the gamma-ratio factor is
\Equation{eq:D}
The coefficient simplifies using $4m(m+1)=d(d+2)$, so the constant $K$
is exactly \eqref{eq:K}.

\step It remains to bound the gamma ratio by one uniformly in $q$. For integral $m$,
\[
 D_m(q)=\prod_{j=1}^m\frac{q+j}{q+2j}\le1.
\]
For half-integral $m$, use the gamma half-step bounds of
Lemma~\ref{lem:gamma}: the upper bound at $x=q+1$ and the lower bound at
$x=q/2+1$ give
\[
 D_{1/2}(q)^2\le\frac{(q+1)(q+3)}{(q+2)^2}<1.
\]
Increasing $m$ by one multiplies $D_m(q)$ by
$(q+m+1)/(q+2m+2)\le1$. Thus $D_m(q)\le1$ in every integer ambient
dimension. Dropping also $(q-1)/(q+d+2)<1$ from \eqref{eq:exactcore}
proves \eqref{eq:core}.
\gold{Original manuscript: angular mean square is taken before radial integration. Matched beta integrals, and the half-step gamma estimate, give an upper bound uniform in $q$.}
\end{argument}
\end{proof}

\begin{remark}
The expression in \eqref{eq:exactcore} need not decrease with $q$.
We use its uniform upper bound $K$, not its value at $q=P$. This distinction
is needed for the later half-line argument.
\end{remark}

\subsubsection{The spatial tail}

\begin{lemma}\label{lem:tail}
For $q\ge Q_t$ and $\abs t\le\tau$, the contribution of $\abs x>R$ to
$H_q''(t)$ is at most $T(q)$.
\end{lemma}
\begin{proof}
\begin{argument}
\step First establish the uniform exterior gap. If $r\ge R$, let
$u=\abs{\phi(r)}\le b$. By \eqref{eq:projection},
\[
 \abs{W_t(r\theta)}\le u+\tau\sqrt{1-u^2}.
\]
The derivative of the expression on the right is nonnegative on $[0,b]$
when $b^2(1+\tau^2)\le1$. Thus
\Equation{eq:exterior-gap}
Use this gap in \eqref{eq:scalar-hessian}, then apply H\"older:
\begin{align*}
 \int_{\abs x>R}\partial_t^2\abs{W_t}^q\dd x
 &\le q(q-1)\rho^{q-Q_t}
       \int\abs{W_t}^{Q_t-2}\abs G^2\dd x\\
 &\le q(q-1)\rho^{q-Q_t}
       \norm{W_t}_{Q_t}^{Q_t-2}\norm G_{Q_t}^2.
\end{align*}
The vanishing mean gives $\norm{1+tg}_2^2=1+t^2$. Applying the finite input
to $1+tg$ and to $g$ bounds the last product by
\[
 (2\pi d)^m U_t(1+\tau^2)^{(Q_t-2)/2}.
\]
Divide by \eqref{eq:moment} to obtain exactly \eqref{eq:T}.
\gold{Original manuscript: projection off the mean preserves the exterior gap. H"older and the elementary finite bound supply the integrable factor.}
\end{argument}
\end{proof}

\subsubsection{Differentiation and assembly of the Hessian bound}

\begin{proof}[Proof of Proposition~\ref{prop:hessian}]
\begin{argument}
\step The finite-exponent input gives $\phi,G\in L^{Q_t}\cap L^\infty$.
For a fixed $q>\max\{Q_t,4\}$, the integrand in \eqref{eq:H} and its first
two derivatives are bounded, uniformly in $\abs t\le\tau$, by a constant
depending on $q,\tau$ times
\[
 (\abs\phi+\abs G)^q.
\]
This is integrable, since $\abs\phi+\abs G\le2$ and both functions are in
$L^{Q_t}$. Dominated convergence justifies both differentiations and their
continuity. Lemmas~\ref{lem:core} and~\ref{lem:tail} prove
\eqref{eq:H-second}; nonnegativity follows from \eqref{eq:scalar-hessian}.

\step The value $H_q(0)=1$ is immediate. For the first derivative, rotation
invariance and Fubini give, at every radius,
\[
 \int_{\Sph}G(r\theta)\dd\mu(\theta)
 =\phi(r)\int_{\Sph}g\dd\mu=0.
\]
The derivative integral at zero is absolutely convergent by the same
domination. Its radial factor is $q\abs{\phi(r)}^{q-2}\phi(r)$, so the
angular identity proves $H_q'(0)=0$.
\gold{Original manuscript: dominated differentiation followed by angular cancellation of the first variation and assembly of the core and tail bounds.}
\end{argument}
\end{proof}
\subsection{Normalization, amplitudes, and equality}\label{sec:criteria-proofs}

The estimates are now in place. We show first that the tests at $P$ hold
throughout the real half-line, then use them to exclude equality for each
nonconstant aligned input. This also leaves a single equality case to
check when we return to complex inputs.

\subsubsection{The elementary sufficient criterion}

\begin{proof}[Proof of Proposition~\ref{prop:criterion}]
\begin{argument}
\step We first pass from the tests at $P$ to all $q\ge P$. Holding the chosen
spatial and input parameters fixed, the logarithmic derivative of $T(q)$ is
\[
 \frac{T'(q)}{T(q)}
 =\frac1q+\frac1{q-1}+\frac m{q+\beta}+\log\rho.
\]
Every positive fraction decreases with $q$. Test~\eqref{eq:tail-mono}
therefore makes $T$ nonincreasing on $[P,\infty)$.
Likewise,
\[
 \frac{A'(q)}{A(q)}
 =\frac m{q+\beta}-\frac12\log(1+\tau^2)
\]
is nonpositive by \eqref{eq:out-mono}. Hence the remaining tests imply
\Equation{eq:half-line}
This is an analytic half-line argument, not a test of finitely many exponents.

\step We can now compare the local numerator with its normalization. By
Lemma~\ref{lem:real}, first consider a normalized input with real extension.
Align it as in Lemma~\ref{lem:real-alignment}. If $a=1$, it is a modulation.
Otherwise use \eqref{eq:coordinates}. When $0<t\le\tau$,
Proposition~\ref{prop:hessian} and \eqref{eq:half-line} give
\[
 H_q(t)=1+t^2\int_0^1(1-u)H_q''(ut)\dd u
 \le1+\frac q2t^2.
\]
The normalization in \eqref{eq:coordinates} therefore gives
\Equation{eq:local-strict}
The strict inequality is Bernoulli's inequality for $q/2>1$ and $t>0$.
In particular, the boundary $t=\tau$ belongs to the local range.

\step It remains to exclude inputs with $t>\tau$. For such inputs, $a=\norm{Ef}_\infty<(1+\tau^2)^{-1/2}$.
The other finite input gives
\[
 \int\abs{Ef}^q\dd x
 \le a^{q-Q_o}(2\pi d)^m U_o.
\]
Since $q>Q_o$, the moment is strictly below the bound obtained by replacing $a$ with
$(1+\tau^2)^{-1/2}$. Divide by \eqref{eq:moment} to obtain
\[
 \frac{\norm{Ef}_q^q}{M_q}<A(q)\le1.
\]
The two ranges cover every normalized real-extension input. Their only
maximizers are real signs times modulations, with arbitrary real scalars
restored by homogeneity.

\step To return to complex equality cases we must show that two nonzero
real-extension components use the same center. With the decomposition
$f=F_1+iF_2$ of Lemma~\ref{lem:real},
equality in \eqref{eq:minkowski} and in the component inequalities forces
each nonzero component to be a maximizer. Thus
\[
 F_1=Ae^{iy\cdot\omega},\qquad F_2=Be^{iz\cdot\omega}
\]
for real $A,B$ when both components are nonzero. Real coefficients are
necessary because the extensions are real. Equality in Minkowski, with
$q/2>1$, makes $(EF_1)^2$ and $(EF_2)^2$ proportional almost everywhere,
and continuity extends this identity everywhere.
By Lemma~\ref{lem:radialgap}, the unique maximum point of $\abs\phi$ is zero.
The maximum sets of the two proportional squared extensions are therefore
the singletons $\{y\}$ and $\{z\}$. Hence $y=z$, and
$f=(A+iB)e^{iy\cdot\omega}$. If one component is zero, the conclusion is
immediate. Conversely, every function in \eqref{eq:equality} attains equality.
\gold{Original manuscript: the tests at one exponent propagate by decreasing logarithmic derivatives; exact normalization and strict convexity finish the real and complex cases.}
\end{argument}
\end{proof}

\subsubsection{Localization from published even-exponent bounds}

The published sharp bounds and moment comparison below have one job:
to show that an input whose moment attains or exceeds the reference
value must have maximum amplitude close enough to one for the local
argument. This is not interpolation of sharp constants.
\begin{proposition}[Published even-exponent and moment-ratio inputs]\label{prop:published}
Suppose $3\le d\le7$. At every even output exponent $q\ge4$, the sharp $L^2$ extension inequality is \eqref{eq:sharp}, with exactly the nonzero equality family \eqref{eq:equality}. Also, for every real $u>8$,
\Equation{eq:publishedratio}
\end{proposition}
\begin{proof}
\begin{argument}
\step The quartic assertion is \cite[Theorem~1(a)]{COeS}. The higher even exponents and their complex equality classification follow from \cite[Theorem~1.1 and Corollary~1.3]{OeSQ}. The ratio is \cite[Proposition~7.8, with $q_\star(d)=8$]{OeSQ}.

\step For normalization, let $S_d=|\Sph|$ denote ordinary surface area. The cited functional satisfies $\Phi_{d,u}(1)=S_d^{u/2}M_u$, while its ratio coefficient is $S_d(u+1)/(u+2d-\mathbf1_{d=4})$. Dividing the ratio by $S_d$ gives exactly \eqref{eq:publishedratio}. The sharp inequality transforms to probability measure by the same surface-norm normalization. The dimension range is retained throughout.
\gold{Published inputs: Carneiro--Oliveira e Silva, Theorem~1(a), and Oliveira e Silva--Quilodr'an, Theorem~1.1, Corollary~1.3 and Proposition~7.8; the area factor converts the latter ratio to probability normalization.}
\end{argument}
\end{proof}
No assertion in this subsection is a sharp-circle input, and none is used in the elementary cutoff column or the polynomial-growth argument.

\begin{lemma}\label{lem:entrance}
Suppose $3\le d\le7$, $q\ge12$ is not even, and $\norm f_2=1$.
If $\norm{Ef}_q^q\ge M_q$ and $a=\norm{Ef}_\infty$, then
\Equation{eq:entrance}
\end{lemma}
\begin{proof}
\begin{argument}
\step Let $n=2\lfloor q/2\rfloor$. The sharp even inequality first supplies membership in $L^n$; the $L^\infty$ bound then supplies membership in $L^q$. The same sharp bound gives
\[
 M_q\le\int\abs{Ef}^q\dd x\le a^{q-n}M_n.
\]
H\"older makes $u\mapsto\log M_u$ convex. Its consecutive secant slopes
therefore satisfy
\[
 \frac{\log M_q-\log M_n}{q-n}
 \ge\frac{\log M_n-\log M_{n-2}}2.
\]
Use \eqref{eq:publishedratio} at $u=n-2\ge10$. Combining the last two
inequalities yields
\[
 a\ge\sqrt{\frac{n-1}{n+c_d-1}}.
\]
Consequently $t^2\le c_d/(n-1)<c_d/(q-3)$, since $n>q-2$.
\gold{Original manuscript: consecutive secants of the convex reference log moment convert the published moment ratio into an input-radius bound.}
\end{argument}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:entrance-criterion}]
\begin{argument}
\step At even exponents, use the published sharp theorem and equality statement.
For a non-even $q\ge P$, suppose a normalized real-extension input attains
or exceeds the constant value. Lemma~\ref{lem:entrance} and
\eqref{eq:entrance-check} force $t<\tau$.
The local part of the elementary proof applies without any complementary
amplitude estimate. It is strict unless the aligned input is constant.
Thus no other competitor can attain or exceed $M_q$.
The reduction and complex equality reconstruction are exactly as before.
\gold{Uses the published bounds at even exponents. The backward moment ratio only puts a competitor into the same strict local comparison at each intervening real exponent.}
\end{argument}
\end{proof}

This localization argument uses a maximum-modulus bound and a backward moment
ratio. It is not interpolation of sharp constant norms: log-convexity alone
places the interpolated endpoint constant above $M_q$, not below it.

\subsubsection{The input-exponent consequence}

\begin{proof}[Proof of Corollary~\ref{cor:input}]
\begin{argument}
\step Use the same probability-measure comparison $\norm f_2\le\norm f_p$ as
in Section~\ref{sec:completion}, now at each cutoff proved here.
Equality forces an $L^2$ extremizer, whose constant modulus gives equality
in the norm comparison, including for $p=\infty$.
\gold{Probability-measure norm comparison and the constant modulus of the classified extremizers.}
\end{argument}
\end{proof}
\subsection{A polynomial cutoff in the dimension}\label{sec:growth}

The finite table and the dimensional-growth claim use different parameter choices in the same criterion. No extrapolation from the nine numerical dimensions can establish the latter. We now choose the scales that make the two improvements in the introduction effective.

There are three costs to balance. The core coefficient must remain $1-O(\tau)$ so that $K$ grows only polynomially. The spatial gap must remain of order $\tau^2$ after perturbation. Finally, the suppression at exponent $P$ must dominate the volume factor $(P+\beta)^{d/2}$ in both exterior estimates. The resulting choice has $\tau=\log d/d$ and $P$ of order $d^3/\log d$.

\begin{proof}[Proof of Corollary~\ref{cor:growth}]
\begin{argument}
\step We first explain why the criterion has a solution in every fixed dimension. We then choose the spatial and input scales together as $d$ grows, compute the local cost, and pay both exterior errors. The monotonicity tests finish the real half-line statement.

\step In a fixed dimension, choose a small $s>0$ and use the radial-energy value of $b$ in \eqref{eq:b}. At $\tau=0$, the core coefficient $c$ is positive and $b<1$. A sufficiently small positive $\tau$ preserves $c>0$, $\rho<1$, and $b^2(1+\tau^2)<1$. A finite-exponent bound exists by Proposition~\ref{prop:finite}. With these parameters fixed, $K$ is finite, while $T(q)$ and $A(q)$ are a polynomial times a strictly decaying exponential. Both derivative tests eventually hold, and then both size tests hold. Proposition~\ref{prop:criterion} supplies a finite cutoff with the full complex equality family.

\step For large $d$ we choose the core radius so the gap survives the perturbation.
Set
\[
\tau=\frac{\log d}{d},\qquad s=16\tau^2,\qquad R^2=sd.
\]
These choices satisfy $0<s\le2$ and $\tau>0$. The loss in the radial-energy bound is
\[
1-b^2=\frac{d-1}{d}s
 \left[1-\frac{sd}{2(d+2)}+\frac{s^2d^2}{12(d+2)^2}\right]
=(1+o(1))s.
\]
Consequently
\[
b=1-(8+o(1))\tau^2,
\qquad
\sqrt{1-b^2}=(4+o(1))\tau.
\]
The projection estimate therefore leaves a quadratic, rather than linear, perturbation cost in the exterior:
\[
\rho=b+\tau\sqrt{1-b^2}=1-(4+o(1))\tau^2.
\]
It follows that $-\log\rho=(4+o(1))\tau^2$ and
\[
b^2(1+\tau^2)=1-(15+o(1))\tau^2<1.
\]
All spatial-gap conditions are now verified.

\step With this choice of core, the curvature cost is polynomial. The coefficient $\alpha$ in \eqref{eq:c} satisfies $2\alpha\to\sqrt2$. Since $s=16\tau^2$,
\[
c=1-(\sqrt2+o(1))\tau>0.
\]
Using the exponent-independent bound $K=d\,c^{-d/2-2}/(d+2)$, we obtain
\[
\log K=(1/\sqrt2+o(1))\log d.
\]
Thus $K=d^{1/\sqrt2+o(1)}$. Choose
\[
P=\left\lceil\frac{4d^3}{\log d}\right\rceil.
\]
Then $P>\max\{6,4\}$ and $K=o(P)$. This is where exact core integration matters: a factorial-sized constant would not fit below this $P$. Although $R$ tends to zero, it exceeds the reference concentration radius $d/\sqrt P$ by a factor of order $\sqrt{\log d}$. This observation is explanatory, not an additional approximation: the exterior estimate pays the complementary region directly.

\step To bound both exterior errors at $P$, use $Q_t=Q_o=6$ and the elementary constant $U_6$ in Proposition~\ref{prop:finiteinputs}, proved independently in Section~\ref{app:inputs}. Stirling's formula in \eqref{eq:u6} gives $\log U_6=m\log(2m/d)-m+O(\log d)$. Since $2m=d$, this is $-d/2+O(\log d)=O(d)$: the terms of order $d\log d$ cancel in the chosen normalization. Also $\beta=O(d)$, so
\[
\frac d2\log(P+\beta)=(3/2+o(1))d\log d,
\qquad
P\tau^2=(4+o(1))d\log d.
\]
For the complementary-amplitude estimate, the exact definition \eqref{eq:A} gives
\[
\begin{aligned}
\log A(P)
&=\log U_6+\frac d2\log(P+\beta)
       -\frac{P-6}{2}\log(1+\tau^2)\\
&=\left(\frac32-2+o(1)\right)d\log d.
\end{aligned}
\]
For the spatial tail, the factors $(1+\tau^2)^2P(P-1)$ contribute only $O(\log d)$ to the logarithm. The gap $-\log\rho=(4+o(1))\tau^2$ therefore yields
\[
\begin{aligned}
\log T(P)
&=\log U_6+\frac d2\log(P+\beta)
 +(P-6)\log\rho+O(\log d)\\
&=\left(\frac32-16+o(1)\right)d\log d.
\end{aligned}
\]
Both $A(P)$ and $T(P)$ tend to zero. Together with $K=o(P)$, they prove $A(P)\le1$ and $K+T(P)\le P$ for all sufficiently large $d$.

\step Finally, the same choices verify the derivative tests needed for the
whole real half-line. Their left sides of both monotonicity tests are $O(d/P)$, whereas their right sides are comparable to $\tau^2$. Here
\[
\frac{d/P}{\tau^2}=O\!\left(\frac1{\log d}\right)\longrightarrow0.
\]
Thus the tests hold. Proposition~\ref{prop:criterion} applies not merely at $P$ but at every finite real $q\ge P$, with the complete complex equality family. This proves the asserted polynomial sufficient order without using either published sharp-even input.
\gold{Original manuscript: the angular and projected-tail estimates permit $	au=\log d/d$. Stirling and the explicit exponents of the exterior losses close at $\lceil4d^3/\log d
ceil$ without sharp input.}
\end{argument}
\end{proof}

\section{Proof of Theorem~\ref{thm:low}}\label{sec:low}
The dimension-three statement consists of the quartic endpoint of Foschi and Christ--Shao and the real half-line of Tang and Xu. We prove the other rows by establishing a base interval of length two, propagating upward in steps of two, and joining the resulting range to the cutoff already proved in Section~\ref{sec:proof-cutoffs}. Only the base interval requires a direct test on a nonconstant maximizer.

\subsection{How a lower-exponent bound controls the peak}\label{sub:peak-anchor}
Here the compactness theorem in Section~\ref{sub:EL} lets us work with actual maximizers. By the real-extension reduction and maximum alignment, we may take a unit maximizer $f\in\Herm$ with $u=Ef$ attaining its maximum modulus at zero and $a=u(0)>0$. In the base intervals we use
\[
 f=a+h,\qquad h\in\Herm,\qquad P_0h=P_1h=0,\qquad \norm h_2^2=1-a^2.
\]
Indeed, the degree-zero component is the mean $a$, and differentiating $Ef$ at its maximum at zero removes the degree-one component, as in Lemma~\ref{lem:real-alignment}. If $a=1$, Cauchy--Schwarz already gives $f=1$. We need to rule out $a<1$.

A lower bound for $a$ follows from any upper bound $N_Q\le K_Q$ at $Q<q$. Since $f$ is a maximizer,
\[
 M_q\le\int |u|^q\dd x\le a^{q-Q}\int |u|^Q\dd x\le a^{q-Q}K_Q.
\]
Thus any gap between $M_q$ and $K_Q$ has to be paid for by the peak height. When $K_Q=M_Q$, log-convexity of $M_q$ prevents this bound from degenerating as $q\downarrow Q$. The circle already shows this mechanism in full: the lower bound from $Q=6$ stays above $0.77$ throughout the base interval. We first prove that bound, then describe what replaces it in higher dimensions.

\subsubsection{Sharp sixth and fourth powers}
\begin{lemma}[The anchor]\label{circle:lem:anchor}
Let
\[
 D_6=\frac{\int_0^\infty J_0(r)^6\log|J_0(r)|\,r\dd r}{\int_0^\infty J_0(r)^6\,r\dd r}\in(-\infty,0).
\]
Then $M_q\ge M_6\,e^{D_6(q-6)}$ for every $q\ge6$. If $q>6$ and $f$ is an aligned unit maximizer on the circle, then $a^{q-6}\ge M_q/M_6$, hence $a\ge e^{D_6}$.
\end{lemma}

\begin{proof}
\begin{argument}
\step \emph{Convexity.} For $q_0,q_1\ge6$ and $0<\lambda<1$, Hölder's inequality gives $M_{(1-\lambda)q_0+\lambda q_1}\le M_{q_0}^{1-\lambda}M_{q_1}^\lambda$, so $q\mapsto\log M_q$ is convex on $[6,\infty)$ and lies above its tangent line at $6$ with slope equal to its right derivative there.
\step \emph{The right derivative is $D_6$.} For $0<s\le1$ and $\eta>0$, $s^\eta-1=\int_0^\eta s^\tau\log s\dd\tau$, so $|s^\eta-1|\le\eta|\log s|$. Hence $(M_q-M_6)/(q-6)=2\pi\int J_0^6\,\frac{|J_0|^{q-6}-1}{q-6}\,r\dd r$ has integrand dominated by $J_0^6|\log|J_0||\,r\le|J_0|^5r/e$, which is integrable because $|J_0|\le\min\{1,\sqrt{2/(\pi r)}\}$ (Lemma~\ref{circle:lem:bessel}(iii)). Dominated convergence gives the limit $2\pi\int J_0^6\log|J_0|\,r\dd r$ as $q\downarrow6$, and dividing by $M_6$ gives $D_6$. It is negative because $|J_0|<1$ almost everywhere.
\step \emph{The peak.} By Wang's theorem \cite[Theorem~1.1]{Wang}, $\int|u|^6\le M_6$ for the unit vector $f$. Therefore
\[
 M_q\le N_q=\int|u|^q\le\norm u_\infty^{q-6}\int|u|^6\le a^{q-6}M_6,
\]
and $a\ge(M_q/M_6)^{1/(q-6)}\ge e^{D_6}$ by the first two steps.
\gold{The anchor is the device of \cite[Section~4.6]{MRS}, where published even-exponent bounds and secant slopes of $\log M$ play the role that Wang's theorem and the tangent slope play here; the derivative computation is written here.}
\end{argument}
\end{proof}

\begin{lemma}[The quartic anchor]\label{lem:anchor}
Let $d\ge4$ and
\[
 D_4=\frac{\int_0^\infty\phi(r)^4\log|\phi(r)|\,r^{d-1}\dd r}{\int_0^\infty\phi(r)^4\,r^{d-1}\dd r}\in(-\infty,0).
\]
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item The function $q\mapsto(M_q/M_4)^{1/(q-4)}$ is nondecreasing on $(4,\infty)$ and bounded below by $e^{D_4}$.
\item If $4\le d\le7$, $q>4$ and $f$ is an aligned unit maximizer as above, then $a^{q-4}\ge M_q/M_4$; hence $a\ge(M_{q_1}/M_4)^{1/(q_1-4)}$ for every $q_1\in(4,q]$, and $a\ge e^{D_4}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\begin{argument}
\step \emph{Convexity.} For $q_0,q_1\ge4$ and $0<\lambda<1$, Hölder's inequality gives $M_{(1-\lambda)q_0+\lambda q_1}\le M_{q_0}^{1-\lambda}M_{q_1}^\lambda$, so $q\mapsto\log M_q$ is convex on $[4,\infty)$. The slopes $(\log M_q-\log M_4)/(q-4)$ of its secants from the point $4$ are therefore nondecreasing in $q$, and they are bounded below by the right derivative of $\log M_q$ at $4$. Exponentiating, $(M_q/M_4)^{1/(q-4)}=\exp\bigl((\log M_q-\log M_4)/(q-4)\bigr)$ is nondecreasing and bounded below by the exponential of that right derivative.
\step \emph{The right derivative is $D_4$.} For $0<s\le1$ and $\eta>0$, $s^\eta-1=\int_0^\eta s^\tau\log s\dd\tau$, so $|s^\eta-1|\le\eta|\log s|$. Hence
\[
 \frac{M_q-M_4}{q-4}=S_d\int_0^\infty\phi^4\,\frac{|\phi|^{q-4}-1}{q-4}\,r^{d-1}\dd r
\]
has integrand dominated by $\phi^4\,|\log|\phi||\,r^{d-1}\le|\phi|^3r^{d-1}/e$, where we used $s|\log s|\le1/e$ on $[0,1]$ and $|\phi|\le1$ (Lemma~\ref{lem:profiles}(c)). The dominating function is integrable: it is bounded near $0$, and for $r\ge1$ Lemma~\ref{lem:profiles}(d) gives $|\phi|^3r^{d-1}\le E_0(1)^3r^{-(d-1)/2}$, with $(d-1)/2>1$ because $d\ge4$. Dominated convergence gives the limit $S_d\int_0^\infty\phi^4\log|\phi|\,r^{d-1}\dd r$ as $q\downarrow4$, and dividing by $M_4$ gives $D_4$. It is negative because $|\phi|<1$ on $(0,\infty)$, and finite by the same domination.
\step \emph{The peak.} By \cite[Theorem~1(a)]{COeS}, valid here because $4\le d\le7$, $\int|u|^4\le M_4$ for the unit vector $f$. Therefore
\[
 M_q\le N_q=\int|u|^q\le\norm u_\infty^{q-4}\int|u|^4\le a^{q-4}M_4,
\]
so $a\ge(M_q/M_4)^{1/(q-4)}$, and (a) gives the remaining two bounds.
\gold{The anchor is the device of \cite[Section~4.6]{MRS}, where published even-exponent bounds and secant slopes of $\log M$ play the role that the quartic theorem and the tangent and secant slopes play here; the derivative computation is written here, as in Lemma~\ref{circle:lem:anchor}.}
\end{argument}
\end{proof}

\subsubsection{An anchor from sharp Young convolution}

\narrative{
In the proof of Lemma~\ref{lem:anchor}(b) the quartic theorem enters only through the bound $\int|u|^4\le M_4$. Any bound $N_Q\le K$ at an exponent $Q<q$ gives $a^{q-Q}\ge M_q/K$ in the same way, and this is a useful anchor when $K$ is close to $M_Q$. The proposition ``A nonsharp finite bound'' of \cite{MRS} gives such a bound by a $TT^*$ argument, with Young's inequality with constant one. With the sharp Young inequality \cite{Beckner75,BL76} in its place, the bound comes close to $M_Q$.}

It will be convenient to use radial integrals, without the surface area factor. Write
\begin{equation}\label{eq:mdef}
 I(c)=\int_0^\infty|\phi(r)|^c\,r^{d-1}\dd r\qquad\Bigl(c>\frac{2d}{d-1}\Bigr),
\end{equation}
so that $M_c=S_d\,I(c)$ in the normalization \eqref{eq:J}. The integral $I(c)$ is finite for every $c>2d/(d-1)$, by the computation in the second step of the proof of Lemma~\ref{lem:youngAnchor} below.

\begin{lemma}[An anchor from the sharp Young inequality]\label{lem:youngAnchor}
Let $d\ge4$, let $Q>4d/(d-1)$ be real, and put
\[
 B(Q)=2^{-1/2}\Bigl(\frac{Q-2}{Q}\Bigr)^{(Q-2)/4}\Bigl(\frac{Q}{Q-1}\Bigr)^{(Q-1)/2}.
\]
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $I(Q/2)$ is finite, and $N_Q\le B(Q)^d\,S_d\,I(Q/2)$.
\item If $q>Q$ and $f$ is a unit maximizer at $q$ normalized as in Lemma~\ref{lem:real-alignment}, with peak $a$, then
\[
 a^{q-Q}\ge\frac{I(q)}{B(Q)^d\,I(Q/2)}.
\]
\item Let moreover $q_a>Q$ and $\eta>0$ with $q_a-\eta>2d/(d-1)$, and put $\sigma=\bigl(\log I(q_a)-\log I(q_a-\eta)\bigr)/\eta$. If $q\ge q_a$ and $f,a$ are as in (b), then
\[
 \log a\ \ge\ \frac{\log I(q_a)+\sigma\,(q-q_a)-\log\bigl(B(Q)^d\,I(Q/2)\bigr)}{q-Q},
\]
and the right side is a monotone function of $q\in(Q,\infty)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\begin{argument}
\step \emph{The exponents.} Since $4d>2(d+1)$, we have $Q>4d/(d-1)>2(d+1)/(d-1)$, so $E$ is bounded from $L^2(\mu)$ to $L^Q(\R^d)$ and the optimal moment $N_Q$ is finite. Also $Q>4$, so $Q/2\in(2,\infty)$ and the conjugate exponent $Q'=Q/(Q-1)$ lies in $(1,2)$.
\step \emph{The kernel lies in $L^{Q/2}$.} By Lemma~\ref{lem:profiles}(c) and~(d) with $R=1$, $|\phi|\le1$ everywhere and $|\phi(r)|\le E_0(1)\,r^{-(d-1)/2}$ for $r\ge1$. Hence, for $c>2d/(d-1)$, $|\phi|^cr^{d-1}$ is at most $1$ on $[0,1]$ and at most $E_0(1)^cr^{-(d-1)(c/2-1)}$ on $[1,\infty)$; the exponent satisfies $(d-1)(c/2-1)>1$ exactly when $c>2d/(d-1)$, so $I(c)<\infty$. With $c=Q/2$ this says that $E1=\phi(|\cdot|)$ lies in $L^{Q/2}(\R^d)$, with $\norm{E1}_{Q/2}^{Q/2}=S_d\,I(Q/2)$.
\step \emph{$E^*$ as a convolution.} Let $v$ be a Schwartz function on $\R^d$, so $E^*v(\omega)=\int v(x)e^{ix\cdot\omega}\dd x$. The function $(x,y,\omega)\mapsto v(x)\overline{v(y)}$ is integrable on $\R^d\times\R^d\times\Sph$ for $\dd x\dd y\dd\mu$, so Fubini's theorem gives
\[
 \norm{E^*v}_{L^2(\mu)}^2=\int_{\R^d}\int_{\R^d}v(x)\overline{v(y)}\int_{\Sph}e^{-i(y-x)\cdot\omega}\dd\mu(\omega)\dd x\dd y
 =\int_{\R^d}(E1*v)(y)\,\overline{v(y)}\dd y ,
\]
because the inner integral is $E1(y-x)$.
\step \emph{Hölder and the sharp Young inequality.} The sharp Young inequality \cite{Beckner75,BL76} states: if $\alpha,\beta,\gamma\in[1,\infty]$ satisfy $\frac1\alpha+\frac1\beta=1+\frac1\gamma$, then $\norm{g*v}_\gamma\le(A_\alpha A_\beta A_{\gamma'})^d\norm g_\alpha\norm v_\beta$ for $g\in L^\alpha(\R^d)$ and $v\in L^\beta(\R^d)$. Here $A_m=\bigl(m^{1/m}/m'^{1/m'}\bigr)^{1/2}$ for $1<m<\infty$, with $m'=m/(m-1)$, and $A_1=A_\infty=1$. Take $(\alpha,\beta,\gamma)=(Q/2,Q',Q)$. Then $\frac2Q+\frac{Q-1}Q=1+\frac1Q$ and $\gamma'=Q'$. Hölder's inequality with exponents $Q$ and $Q'$ followed by the sharp Young inequality gives
\[
 \norm{E^*v}_{L^2(\mu)}^2\le\norm{E1*v}_Q\norm v_{Q'}\le\bigl(A_{Q/2}A_{Q'}^2\bigr)^d\,\norm{E1}_{Q/2}\,\norm v_{Q'}^2 .
\]
\step \emph{Duality.} Let $f\in L^2(\mu)$. By the definition of $E^*$ (Subsection~\ref{sub:EL}), $\int Ef\,\bar v\dd x=\ip f{E^*v}$, so $|\int Ef\,\bar v\dd x|\le\norm f_2\norm{E^*v}_2$ for every Schwartz function $v$. Since $Ef\in L^Q(\R^d)$ and Schwartz functions are dense in $L^{Q'}(\R^d)$, $\norm{Ef}_Q$ is the supremum of $|\int Ef\,\bar v\dd x|$ over Schwartz $v$ with $\norm v_{Q'}\le1$. Hence
\[
 \norm{Ef}_Q\le\bigl(A_{Q/2}A_{Q'}^2\bigr)^{d/2}\norm{E1}_{Q/2}^{1/2}\norm f_2,\qquad\text{so}\qquad
 N_Q\le\Bigl(\bigl(A_{Q/2}A_{Q'}^2\bigr)^{Q/2}\Bigr)^d\,\norm{E1}_{Q/2}^{Q/2}.
\]
\step \emph{The constant.} The conjugate of $Q/2$ is $Q/(Q-2)$, and the conjugate of $Q'$ is $Q$. Hence
\[
 A_{Q/2}^2=\Bigl(\frac Q2\Bigr)^{2/Q}\Bigl(\frac{Q-2}Q\Bigr)^{(Q-2)/Q},\qquad
 A_{Q'}^2=\Bigl(\frac Q{Q-1}\Bigr)^{(Q-1)/Q}Q^{-1/Q}.
\]
Raising the first to the power $Q/4$ and the second to the power $Q/2$ and multiplying, the factors $(Q/2)^{1/2}$ and $Q^{-1/2}$ combine to $2^{-1/2}$, and
\[
 \bigl(A_{Q/2}A_{Q'}^2\bigr)^{Q/2}=\bigl(A_{Q/2}^2\bigr)^{Q/4}\bigl(A_{Q'}^2\bigr)^{Q/2}=B(Q).
\]
Together with the previous two steps, this proves (a).
\step \emph{The peak.} Let $u=Ef$, so $\norm u_\infty=a$ and $\norm f_2=1$. As in Lemma~\ref{lem:anchor}(b),
\[
 M_q\le N_q=\int|u|^q\le\norm u_\infty^{q-Q}\int|u|^Q\le a^{q-Q}N_Q .
\]
Insert (a), use $M_q=S_d\,I(q)$, and divide by $S_dB(Q)^d\,I(Q/2)$. This is (b).
\step \emph{The strip version.} Hölder's inequality gives $I((1-\lambda)c_0+\lambda c_1)\le I(c_0)^{1-\lambda}I(c_1)^\lambda$ for $c_0,c_1>2d/(d-1)$ and $0<\lambda<1$, so $\log m$ is convex on $(2d/(d-1),\infty)$. For a convex function the slopes of chords increase, so for $q>q_a$ the slope $(\log I(q)-\log I(q_a))/(q-q_a)$ is at least the slope $\sigma$ of the chord over $[q_a-\eta,q_a]$. Hence $\log I(q)\ge\log I(q_a)+\sigma(q-q_a)$ for every $q\ge q_a$. Taking logarithms in (b) and dividing by $q-Q>0$ gives the inequality of (c). Writing $\sigma(q-q_a)=\sigma(q-Q)-\sigma(q_a-Q)$, the right side equals $\sigma+\bigl(\log I(q_a)-\log(B(Q)^dm(Q/2))-\sigma(q_a-Q)\bigr)/(q-Q)$, a constant plus a constant multiple of $1/(q-Q)$, hence monotone on $(Q,\infty)$.
\gold{The adjoint argument of \cite[Proposition~2.2]{MRS} uses Young's inequality with constant one. Here the sharp factor is that of Beckner and Brascamp--Lieb, in the form checked in \cite[Theorem~1]{Barthe98}; the computation of $B(Q)$ above is a specialization of that factor. Part (b) uses amplitude interpolation; part (c) uses the supporting chord of the convex log moment uniformly on a strip.}
\end{argument}
\end{proof}

\narrative{How close is this anchor to a sharp one? Since $M_Q\le N_Q$, the ratio of the bound in (a) to $M_Q$ is at least one. In floating point, which is not part of any proof, it is about $1.07$ for $d=8$, $Q=\frac{13}2$, about $1.02$ for $d=9$, $Q=\frac{31}4$, and about $1.01$ for $d=10$, $Q=\frac{91}8$, the exponents used at the bottom of the windows below. A heuristic reason is that Young's inequality is sharp for Gaussians, and $|\phi|^{Q/2}$ is close to a Gaussian once $Q$ is moderately large.}

For the computation the anchor of part (c) is evaluated on a grid. Let $q_8=\frac{29}4$, $q_9=\frac{17}2$ and $q_{10}=12$ (the exponents of Theorem~\ref{thm:low}), and let $\Delta=\{\frac12,\frac58,\frac34,\frac78,1\}$. For $d\in\{8,9,10\}$ and $q\in[q_d,q_d+2]$ let $q_a=q_d+\frac i{16}$, where $i\in\{0,\dots,31\}$ is the largest integer with $q_d+\frac i{16}\le q$, and define the \emph{anchor}
\begin{equation}\label{eq:alphad}
 \alpha_d(q)=\max_{\delta\in\Delta}\exp\biggl(\frac{\log I(q_a)+\sigma(q_a)\,(q-q_a)-\log\bigl(B(q_a-\delta)^d\,I((q_a-\delta)/2)\bigr)}{q-q_a+\delta}\biggr),
\end{equation}
where $\sigma(q_a)=16\bigl(\log I(q_a)-\log I(q_a-\frac1{16})\bigr)$. If $f$ is a unit maximizer at $q$ normalized as in Lemma~\ref{lem:real-alignment}, then $a\ge\alpha_d(q)$: this is Lemma~\ref{lem:youngAnchor}(c) with $Q=q_a-\delta$ and $\eta=\frac1{16}$, applied for each $\delta\in\Delta$. Its hypotheses hold because $q_a-\delta\ge q_d-1$, which is $\frac{25}4>\frac{32}7$ for $d=8$, $\frac{15}2>\frac92$ for $d=9$ and $11>\frac{40}9$ for $d=10$, and $q_a-\frac1{16}>2d/(d-1)$.

\narrative{By Table~\ref{tab:stage2hd8}, the certified anchor rises from $0.5359$ on the first strip of the interval to $0.6377$ on the last in $d=8$, from $0.5775$ to $0.6448$ in $d=9$, and from $0.6564$ to $0.6967$ in $d=10$. In dimensions four to seven, by Proposition~\ref{prop:stage1}(b), the quartic anchor $e^{D_4}$ is at least $0.5859$, $0.5548$, $0.5088$ and $0.4618$; the secant bound of Lemma~\ref{lem:anchor}(b) is used for $q\ge4+\frac1{16}$ and raises the anchor to about $0.68$, $0.63$, $0.58$ and $0.53$ near $q=6$. All these anchors are much lower than the circle anchor $0.77$, and this is the main difference from the circle: the certificate must exclude a longer range of peaks.}

\subsection{The Euler--Lagrange test}\label{sub:ELtest}
Write $f=a+h$ as above with $h$ orthogonal to the harmonics of degree $0$ and $1$, so $u=a\,E1+Eh$. The Euler--Lagrange equation tested against the constant compares $u$ with $E1$ through the quotient $u/E1=a+Eh/E1$, a perturbation of the constant $a$. The right scalar function to expand is
\[
 \Phi_q(y)=|y|^{q-2}y-|y|^q\qquad(y\in\R),
\]
because $\int|E1|^q\Phi_q(tu/E1)$ combines two quantities we know at a maximizer: its $q$th moment and its first variation toward the constant. Here $t$ is a freely chosen test scalar, not the input coordinate in \eqref{eq:coordinates}. Expanding $\Phi_q$ to second order around $ta$, the linear term vanishes because $h$ has no constant mode. The quadratic term is a weighted quadratic form in $h$ on the harmonics of degree $\ell\ge2$. We use the following two constants; in dimension two, $\phi_\ell=J_\ell$:
\begin{equation}\label{eq:constants}
\begin{gathered}
 C^+_q(v)=\max\Bigl\{0,\ \sup_{y\ne v}\frac{\Phi_q(y)-\Phi_q(v)-\Phi_q'(v)(y-v)}{(y-v)^2}\Bigr\}\qquad(0\le v\le1),\\
 \lambda(q)=\frac{1}{I(q)}\sup_{\ell\ge2}\int_0^\infty|\phi|^{q-2}\phi_\ell^2\,r^{d-1}\dd r.
\end{gathered}
\end{equation}
\narrative{The first is the best coefficient of a quadratic upper bound for $\Phi_q$ around $v$; it does not depend on the dimension, and it is the same function as on the circle. The second is the largest eigenvalue, relative to $M_q$, of the form $h\mapsto\int|E1|^{q-2}|Eh|^2$ on the harmonics of degree $\ell\ge2$ (the weighted identities in Section~\ref{sub:harmonics} and their circle counterparts in Section~\ref{circle:sub:modes}).}

\begin{proposition}[Euler--Lagrange test]\label{prop:ELtest}
Let $f\in\Herm$ be an aligned unit maximizer with peak $a<1$, either for $d=2$ and $q>6$ or for $d\ge4$ and $q>4$. Set $u=Ef$ and $h=f-a$. Then for every $t\in(0,a]$,
\begin{equation}\label{eq:ELtest}
 \frac{1-a^{q-1}}{1-a}-1-t\,\frac{1-a^q}{1-a}\ \le\ C^+_q(ta)\,t^{3-q}\,\lambda(q)\,(1+a).
\end{equation}
\end{proposition}

\begin{proof}
\begin{argument}
\step \emph{An identity.} Since $u$ and $E1$ are real, pairing the Euler--Lagrange equation of Lemma~\ref{lem:EL} with the constant function $1$ gives $\int|u|^{q-2}u\,E1\dd x=N_q\,\ip f1=N_q\,a$. The zero set of $E1(x)=\phi(|x|)$ is a countable union of spheres, because the zeros of the nonzero real-analytic function $\phi$ on $(0,\infty)$ are isolated; so it is a null set. Where $E1(x)\ne0$,
\[
 |E1|^q\,\Phi_q\Bigl(\frac{tu}{E1}\Bigr)=t^{q-1}|u|^{q-2}u\,E1-t^q|u|^q ,
\]
because $|E1|^q\,|E1|^{-(q-2)}E1^{-1}=E1$. Integrating, and using $\int|u|^q=N_q$,
\begin{equation}\label{eq:ELidentity}
 \int_{\R^d}|E1|^q\,\Phi_q\Bigl(\frac{tu}{E1}\Bigr)\dd x=N_q\,t^{q-1}(a-t).
\end{equation}
\step \emph{Second-order bound.} Since $u=a\,E1+Eh$, we have $tu/E1=ta+y$ with $y=t\,Eh/E1$. As $0<ta<1$, the definition of $C^+_q$ gives $\Phi_q(ta+y)\le\Phi_q(ta)+\Phi_q'(ta)y+C^+_q(ta)y^2$ for every real $y$. Multiplying by $|E1|^q$,
\[
 |E1|^q\Phi_q\Bigl(\frac{tu}{E1}\Bigr)\le\Phi_q(ta)\,|E1|^q+t\,\Phi_q'(ta)\,|E1|^{q-2}E1\,Eh+C^+_q(ta)\,t^2\,|E1|^{q-2}(Eh)^2,
\]
and each term on the right is integrable by Hölder's inequality, because $E1,Eh\in L^q$.
\step \emph{The three integrals.} The first is $\Phi_q(ta)M_q$. The second vanishes by the second identity of the weighted harmonic identities (Lemma~\ref{lem:modes}, or Lemma~\ref{circle:lem:modes} in $d=2$), applied to the radial function $v=|E1|^{q-2}E1\in L^{q'}$, because $\ip h1=0$. For the third, $(Eh)^2=|Eh|^2$ because $h\in\Herm$, and the first identity of the weighted harmonic identities (Lemma~\ref{lem:modes}, or Lemma~\ref{circle:lem:modes} in $d=2$) with $w=|E1|^{q-2}$, the vanishing of $P_0h$ and $P_1h$, and the definition of $\lambda(q)$ give
\[
\begin{aligned}
 \int|E1|^{q-2}(Eh)^2\dd x&=S_d\sum_{\ell\ge2}\norm{P_\ell h}_2^2\int_0^\infty|\phi|^{q-2}\phi_\ell^2r^{d-1}\dd r\\
 &\le\lambda(q)\,M_q\,\norm h_2^2=\lambda(q)\,M_q(1-a^2).
\end{aligned}
\]
\step \emph{Conclusion.} Combining with \eqref{eq:ELidentity}, and using $N_q\ge M_q$ together with $a-t\ge0$,
\[
 M_q\,t^{q-1}(a-t)\le M_q\bigl[(ta)^{q-1}(1-ta)+C^+_q(ta)\,t^2\lambda(q)(1-a^2)\bigr],
\]
where $\Phi_q(ta)=(ta)^{q-1}(1-ta)$. Divide by $M_q t^{q-1}$; the left side becomes $a-t$ and the first term on the right becomes $a^{q-1}-ta^q$. Writing $a-t-a^{q-1}+ta^q=(1-a^{q-1})-(1-a)-t(1-a^q)$ and dividing by $1-a>0$ gives \eqref{eq:ELtest}.
\gold{The identity \eqref{eq:ELidentity} with the function $\Phi_q$ is the Euler--Lagrange test of Wang \cite[Section~2.2, (2.14), and Section~3]{Wang} on the circle at $q=6$, where the input is nonnegative and antipodal, written for real $q$ in \cite{circle}; here it is transcribed to $\Sph$, with the reduction of the quadratic term to $\lambda(q)$ through spherical harmonics.}
\end{argument}
\end{proof}

\narrative{When $a\to1$ the left side of \eqref{eq:ELtest} tends to $q-2-tq$, which is positive for $t<(q-2)/q$, while the right side stays bounded. Thus the left side retains a positive term even at the constant limit. To exclude tall peaks it must be shown to exceed the curvature cost uniformly; mere positivity is not sufficient. Small $t$ helps the left side, but the factor $t^{3-q}$ penalizes it on the right. The certificate uses $t$ between $0.11$ and $0.32$ in dimensions four to seven, where the anchors are lower than on the circle; between $0.35$ and $0.61$ in dimensions eight to ten; and between $0.40$ and $0.52$ on the circle.

}

\begin{lemma}[The curvature constant]\label{lem:curvature}
Let $q>3$, $0\le v\le1$, and for $y\ne v$ put $D(y)=[\Phi_q(y)-\Phi_q(v)-\Phi_q'(v)(y-v)]/(y-v)^2$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $\Phi_q\in C^2(\R)$, with $\Phi_q''(y)=(q-1)y^{q-3}\bigl((q-2)-qy\bigr)$ for $y\ge0$ and $\Phi_q''(y)=-(q-1)|y|^{q-3}\bigl((q-2)+q|y|\bigr)$ for $y\le0$. On $[0,\infty)$, $\Phi_q''$ increases on $[0,\frac{q-3}q]$ and decreases afterwards, with maximum $(q-1)(\frac{q-3}q)^{q-3}$. On $(-\infty,0]$, $\Phi_q''\le0$ and $\Phi_q''(y)$ decreases as $|y|$ increases.
\item $D(y)=\int_0^1(1-s)\,\Phi_q''\bigl(v+s(y-v)\bigr)\dd s$.
\item $D(y)<0$ for $y\ge2$ and for $y\le-1$. Hence $C^+_q(v)=\max\{0,\sup_{-1<y<2,\,y\ne v}D(y)\}<\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
\begin{argument}
\step This is the scalar calculation in the circle proof note \cite{circle}, whose statement and proof involve only the scalar function $\Phi_q$ and hold for every $q>3$. For the reader's convenience: (a) follows by differentiating $y^{q-1}-y^q$ for $y>0$ and $-|y|^{q-1}-|y|^q$ for $y<0$, all one-sided values of $\Phi_q,\Phi_q',\Phi_q''$ at $0$ vanishing because $q>3$; (b) is Taylor's formula with integral remainder; for (c), $-1\le\Phi_q'(v)<1$ and $\Phi_q(v)\ge0$ on $[0,1]$, so for $y\ge2$ the numerator of $D$ is at most $-y^q/2+y<0$, and for $y\le-1$ it is at most $-|y|^{q-1}-|y|^q+c(1+|y|)<0$ with $c=\max\{\Phi_q'(v),0\}<1$.
\gold{Elementary scalar calculation from the circle proof note \cite{circle}, valid independently of the dimension.}
\end{argument}
\end{proof}

\begin{lemma}[The spectral constant on a base interval]\label{lem:spectral}
Let $d\ge4$, $q_0\ge4$, $q_0\le q\le q_0+2$ and $\theta=(q-q_0)/2$. Suppose that for each $\ell\ge2$ the positive numbers $A_\ell\ge\int_0^\infty|\phi|^{q_0-2}\phi_\ell^2r^{d-1}\dd r$ and $B_\ell\ge\int_0^\infty|\phi|^{q_0}\phi_\ell^2r^{d-1}\dd r$ are given. Then
\[
 \lambda(q)\le\frac{\sup_{\ell\ge2}A_\ell^{1-\theta}B_\ell^{\theta}}{\int_0^\infty|\phi|^q\,r^{d-1}\dd r}.
\]
For every $L\ge2$ the following values are admissible for all $\ell\ge L+1$:
\[
 A_\ell=\Bigl(\sup_{r>0}|\phi(r)|^{q_0-2}r^{d-1}\Bigr)\int_0^\infty\phi_{L+1}(r)^2\dd r,\qquad
 B_\ell=\Bigl(\sup_{r>0}|\phi(r)|^{q_0}r^{d-1}\Bigr)\int_0^\infty\phi_{L+1}(r)^2\dd r .
\]
\end{lemma}

\begin{proof}
\begin{argument}
\step \emph{Hölder.} The exponent $q-2$ interpolates between $q_0-2$ and $q_0$ with weights $1-\theta$ and $\theta$. With respect to the measure $\phi_\ell^2r^{d-1}\dd r$, Hölder's inequality gives
\[
 \int_0^\infty|\phi|^{q-2}\phi_\ell^2r^{d-1}\dd r\le A_\ell^{1-\theta}B_\ell^\theta.
\]
At $\theta=0,1$ this is the corresponding endpoint bound itself. Divide by $I(q)$ and take the supremum over $\ell$.
\step \emph{Large degrees.} For $c\ge2$ the supremum of $|\phi|^cr^{d-1}$ is finite: the function is continuous, and for $r\ge1$ Lemma~\ref{lem:profiles}(d) bounds it by $E_0(1)^cr^{(d-1)(1-c/2)}\le E_0(1)^c$. This applies to $c=q_0-2$ and $c=q_0$. For $\ell\ge L+1$, $\int|\phi|^{q_0-2}\phi_\ell^2r^{d-1}\dd r\le\sup(|\phi|^{q_0-2}r^{d-1})\int\phi_\ell^2\dd r$, and $\int\phi_\ell^2\dd r\le\int\phi_{L+1}^2\dd r$ because this integral decreases in $\ell$ (Lemma~\ref{lem:profiles}(e)). The same argument gives $B_\ell$.
\gold{Hölder interpolation between the exponents $q_0-2$ and $q_0$ of $|\phi|$, and the large-degree bound through the closed form of $\int\phi_\ell^2\dd r$, are derived here ($q_0=4$ for $d\le7$; $q_0=q_d$ for $d=8,9,10$, as in the companion session); on the circle the corresponding values came from analytic bounds of the planar note Lemma~\ref{circle:lem:spectral}.}
\end{argument}
\end{proof}

\narrative{Stage~1 certifies $A_\ell,B_\ell$ for $2\le\ell\le8$ and the large-degree values with $L=8$, with $q_0=4$ in dimensions four to seven and $q_0=q_d$ in dimensions eight to ten (Propositions~\ref{prop:stage1} and~\ref{prop:stage1hd8}). The resulting bounds give $\lambda(q)\le0.116$, $0.095$, $0.090$, $0.090$ on $[4,4\frac1{16}]$ for $d=4,5,6,7$, and $\lambda(q)\le0.028$, $0.030$, $0.031$, $0.032$ on $[5\frac{15}{16},6]$; in $d=8,9,10$ they give $\lambda(q)\le0.0205$, $0.0147$ and $0.0070$ on the first strip of the window, and $\lambda(q)\le0.0120$, $0.0093$ and $0.0051$ on the last. In every case the worst degree is $\ell=2$ at the bottom of the window.}

\subsubsection{The circle spectral bound}
\begin{lemma}[The spectral constant for $6\le q\le8$]\label{circle:lem:spectral}
Let $6\le q\le8$ and $\theta=(q-6)/2$. Suppose that for each $k\ge2$ the numbers $A_k\ge\int_0^\infty J_0^4J_k^2r\dd r$ and $B_k\ge\int_0^\infty J_0^6J_k^2r\dd r$ satisfy $0<B_k\le A_k$. Then
\[
 \lambda(q)\le\frac{\sup_{k\ge2}A_k(B_k/A_k)^\theta}{e^{D_6(q-6)}\int_0^\infty J_0^6r\dd r}.
\]
The following values are admissible: $A_2=\frac6{\pi^4}\bigl(\frac{77}{78}\cdot\frac{\pi^2}{16}+0.00096\bigr)$, $A_3=\frac6{\pi^4}\cdot\frac23\cdot\frac{\pi^2}{16}$, $A_k=\frac6{\pi^4}\bigl(\frac{\pi^2}{32}+0.00096\bigr)$ for $k\ge4$; $B_2=0.0074429$, $B_3=0.0052163$, and $B_k=0.0096497$ for $k\ge4$.
\end{lemma}

\begin{proof}
\begin{argument}
\step \emph{Hölder.} Since $q-2=4(1-\theta)+6\theta$, Hölder's inequality with exponents $1/(1-\theta)$ and $1/\theta$ gives $\int|J_0|^{q-2}J_k^2r\le(\int J_0^4J_k^2r)^{1-\theta}(\int J_0^6J_k^2r)^\theta\le A_k(B_k/A_k)^\theta$ (with the endpoint bounds at $\theta=0,1$).
\step \emph{Denominator.} By Lemma~\ref{circle:lem:anchor}, $\int_0^\infty|J_0|^qr\dd r=M_q/(2\pi)\ge e^{D_6(q-6)}\int_0^\infty J_0^6r\dd r$.
\step \emph{The values $A_k$.} The contour-rotation estimates of Lemma~\ref{lem:circle-A}, from the planar proof note \cite[Section~6]{planar}, show that $\frac{\pi^4}6\int_0^\infty J_0^4J_m^2r\dd r$ is at most $\frac{77}{78}\cdot\frac{\pi^2}{16}+0.00096$ for $m=2$, at most $\frac23\cdot\frac{\pi^2}{16}$ for $m=3$, and at most $\frac12\cdot\frac{\pi^2}{16}+0.00096$ for $m\ge4$.
\step \emph{The values $B_k$.} For $2\le k\le20$ they come from Proposition~\ref{circle:prop:stage1}(c), which in fact gives the smaller upper bound $0.003675$ for the modes $4\le k\le20$. For $k\ge21$, Lemma~\ref{circle:lem:bessel}(iii),(iv) give $\int_0^\infty J_0^6J_k^2r\dd r\le\frac4{\pi^2}\int_0^\infty J_k^2r^{-1}\dd r=\frac2{\pi^2k}\le\frac2{21\pi^2}<0.0096497$. The inequality $B_k\le A_k$ is checked in each group.
\gold{Hölder interpolation between the exponents $4$ and $6$ of $|J_0|$ is derived here; the $A_k$ are quoted from the planar proof note \cite[Section~6]{planar} (Lemma~\ref{lem:circle-A}) (rotation to the imaginary axis and comparisons of $I_m$ and $K_m$); the $B_k$ are certified here.}
\end{argument}
\end{proof}

\subsection{The starting intervals}\label{sub:windows}
The test is necessary for a nonconstant maximizer and holds for \emph{every} $t\in(0,a]$. Thus one violating value of $t$ for each possible pair $(q,a)$ suffices. The certificate bounds the two sides on rectangles in this plane, using one $t$ per rectangle. Readers interested first in the analytic argument can take the positive margins in Appendices~\ref{circle:sec:computations} and~\ref{sec:computations} as stated and continue directly to the propagation step.
\begin{theorem}[Starting interval on the circle]\label{circle:thm:window}
For every $q\in(6,8]$, $N_q=M_q$, and every unit maximizer in $\Herm$ at $q$ has the form $\pm e^{i b\cdot\omega}$.
\end{theorem}

\begin{proof}
\begin{argument}
\step By Proposition~\ref{thm:FVV} and Lemma~\ref{lem:reduction}(a) there is a unit maximizer in $\Herm$. Let $f$ be any unit maximizer in $\Herm$ and normalize it by Lemma~\ref{lem:real-alignment}; the original maximizer is $\pm e^{i b\cdot\omega}$ times the normalized one.
\step By Lemma~\ref{circle:lem:anchor} and Proposition~\ref{circle:prop:stage1}(b), its peak satisfies $a\ge e^{D_6}\ge0.7712622>\frac{789}{1024}$.
\step If $a<1$, Proposition~\ref{circle:prop:stage2} provides $t\in(0,a]$ for which \eqref{eq:ELtest} fails, contradicting Proposition~\ref{prop:ELtest}. Hence $a=1$, so $f=1$ by Lemma~\ref{lem:real-alignment}, and the original maximizer is $\pm e^{i b\cdot\omega}$. Its extension has $q$-th moment $M_q$, so $N_q=M_q$.
\gold{Assembly, written here; the inputs are the cited lemmas and the certified Propositions~\ref{circle:prop:stage1} and~\ref{circle:prop:stage2}.}
\end{argument}
\end{proof}

\begin{theorem}[Starting intervals in dimensions four through ten]\label{thm:window}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item Let $d\in\{4,5,6,7\}$. For every $q\in(4,6]$, $N_q=M_q$, and every unit maximizer in $\Herm$ at $q$ has the form $\pm e^{i b\cdot\omega}$ with $b\in\R^d$.
\item Let $d\in\{8,9,10\}$, with $q_8=\frac{29}4$, $q_9=\frac{17}2$ and $q_{10}=12$. The same holds for every $q\in[q_d,q_d+2]$.
\end{enumerate}
\end{theorem}

\begin{proof}
\begin{argument}
\step By Proposition~\ref{thm:FVV} and Lemma~\ref{lem:reduction}(a) there is a unit maximizer in $\Herm$. Let $f$ be any unit maximizer in $\Herm$ and normalize it by Lemma~\ref{lem:real-alignment}; the original maximizer is $\pm e^{i b\cdot\omega}$ times the normalized one.
\step \emph{The anchor.} In case (a), Lemma~\ref{lem:anchor}(b) gives $a\ge(M_q/M_4)^{1/(q-4)}$. In case (b), Lemma~\ref{lem:youngAnchor}(c) gives $a\ge\alpha_d(q)$, with $\alpha_d$ defined in \eqref{eq:alphad}.
\step \emph{The test fails above the anchor.} If $a<1$, Proposition~\ref{prop:stage2} in case (a), and Proposition~\ref{prop:stage2hd8} in case (b), provide $t\in(0,a]$ for which \eqref{eq:ELtest} fails, contradicting Proposition~\ref{prop:ELtest}. Hence $a=1$, so $f=1$ by Lemma~\ref{lem:real-alignment}, and the original maximizer is $\pm e^{i b\cdot\omega}$. Its extension has $q$-th moment $M_q$, so $N_q=M_q$.
\gold{Assembly, written here; the inputs are the cited lemmas and the certified Propositions~\ref{prop:stage1}, \ref{prop:stage2}, \ref{prop:stage1hd8} and~\ref{prop:stage2hd8}. Part (b) was first assembled in the companion session recorded in the supplied certificate notes, which certified $d=8,9$; the window for $d=10$ was completed in the supplied run logs.}
\end{argument}
\end{proof}

\subsection{Propagation by two}\label{sec:propagation}

\narrative{The starting interval is enough if sharpness at one exponent forces sharpness two units higher. Oliveira e Silva and Quilodrán \cite[Theorem~1.5]{OeSQ} found such a mechanism in dimensions $d\ge3$ for real-valued $C^1$ maximizers, as recorded in \cite[Section~1.1]{MRS}. Tang and Xu \cite[Section~3]{TangXu} removed the regularity assumption on $\mathbb S^2$ and iterated the mechanism over all real exponents. It compares two descriptions of the same positive operator. At a unit maximizer $f\in\Herm$ for $q=s+2$, with $u=Ef$, consider
\[
 Kw=E^*\bigl(|u|^{q-2}\,Ew\bigr)\qquad(w\in\Herm).
\]
Its trace is $\int|u|^{q-2}=\int|Ef|^s$, which sharpness at $s$ bounds by $M_s$. Its spectrum contains $N_q$, with eigenvector $f$ by the Euler--Lagrange equation, and $N_q/(q-1)$, with every direction tangent to the orbit of $f$ under translations and rotations as eigenvector, because these symmetries preserve the equation. So the question becomes: how many independent orbit directions does a maximizer that is not a modulated constant have? The Euclidean group of $\R^d$ has dimension $d+\frac{d(d-1)}2$; if the stabilizer of $f$ is no larger than $SO(d-1)$, the orbit has dimension at least $2d-1$, and then $\tr K>N_q(1+\frac{2d-1}{q-1})$. If the moments satisfy $(s+2d)M_{s+2}\ge(s+1)M_s$, the two descriptions contradict each other. Two inputs are needed before the count makes sense: the maximizer must be differentiable along rotations (Lemma~\ref{lem:regularity}), and a stabilizer larger than $SO(d-1)$ must force $f$ to be a modulated constant (Lemmas~\ref{lem:transitive} and~\ref{lem:orbit}).}

\subsubsection{Differentiability along rotations}
For $A$ in the Lie algebra $\mathfrak{so}(d)$ of antisymmetric $d\times d$ matrices and $s\in\R$, put $(U^A_sw)(\omega)=w(e^{-sA}\omega)$. Each $U^A_s$ is unitary on $L^2(\mu)$, preserves $\Herm$, commutes with every projection $P_\ell$, and $s\mapsto U^A_sw$ is continuous in $L^2$. On the finite-dimensional space $\mathcal Y_\ell$ the operators $U^A_s$ form a one-parameter group of unitary matrices, so $U^A_s|_{\mathcal Y_\ell}=e^{sX^A_\ell}$ for a unique skew-adjoint operator $X^A_\ell$ on $\mathcal Y_\ell$; the map $A\mapsto X^A_\ell$ is the differential of the representation $R\mapsto(Y\mapsto Y\circ R^{-1})$ of $SO(d)$ on $\mathcal Y_\ell$, hence linear in $A$.

\begin{lemma}[Differentiability along rotations, after {\cite[Lemma~3.3]{TangXu}}]\label{lem:regularity}
Let $d\ge2$, $q>\max\{2,q_{\mathrm{ST}}\}$, and let $f\in L^2(\mu)$ be a unit maximizer at $q$. For each skew-symmetric matrix $A$ one has
\[
 \sum_{\ell\ge0}\norm{X^A_\ell P_\ell f}_2^2<\infty,
\]
and the curve $s\mapsto U^A_sf$ is differentiable at $s=0$ in $L^2(\mu)$, with derivative $X^Af:=\sum_\ell X^A_\ell P_\ell f$. The map $A\mapsto X^Af$ is linear.
\end{lemma}

\begin{proof}
\begin{argument}
\step \emph{The nonlinear map.} Regard $L^2(\mu)$ as a real Hilbert space with inner product $\Rea\ip\cdot\cdot$, and put $G(w)=E^*(|Ew|^{q-2}Ew)$. The pointwise power map $N(v)=|v|^{q-2}v$ is continuously Fréchet differentiable from $L^q(\R^d;\C)$ to $L^{q'}$, with derivative $DN(v)z=|v|^{q-2}z+(q-2)|v|^{q-4}v\Rea(\bar vz)$ and $|DN(v)z|\le(q-1)|v|^{q-2}|z|$, with derivative zero at $v=0$ (see \cite{AZ}, as cited in \cite[proof of Lemma~3.3]{TangXu}). Hence $G$ is $C^1$ with $DG(f)w=E^*(DN(u)\,Ew)$, where $u=Ef$. By Lemma~\ref{lem:EL}, $G(f)=N_qf$, and $N_q>0$.
\step \emph{$DG(f)$ is compact.} Let $B_R\subset\R^d$ be the ball of radius $R$ and $E_R w=(Ew)|_{B_R}$. As an integral operator with kernel $e^{-ix\cdot\omega}$, $E_R:L^2(\mu)\to L^2(B_R)$ is Hilbert--Schmidt with squared Hilbert--Schmidt norm $|B_R|$. Multiplication by $DN(u(x))$ is bounded on $L^2(B_R)$ because $|u|\le\norm f_{L^1(\mu)}\le1$. So $D_R=E_R^*\,DN(u)\,E_R$ is compact. For $w,z\in L^2(\mu)$, Hölder's inequality with exponents $\frac q{q-2},q,q$ gives
\[
\begin{aligned}
 \bigl|\Rea\ip{(DG(f)-D_R)w}z\bigr|
 &=\Bigl|\Rea\int_{|x|>R}DN(u)\,Ew\,\overline{Ez}\dd x\Bigr|\\
 &\le(q-1)\norm u_{L^q(|x|>R)}^{q-2}\norm E_{L^2\to L^q}^2\norm w_2\norm z_2 ,
\end{aligned}
\]
which tends to $0$ uniformly as $R\to\infty$. So $DG(f)$ is a norm limit of compact operators, hence compact.
\step \emph{Bounded difference quotients.} Write $U_s=U^A_s$. Since $E(U_sw)(x)=Ew(e^{-sA}x)$ and Lebesgue measure is rotation invariant, $G(U_sw)=U_sG(w)$; hence $G(U_sf)=N_qU_sf$. Put $h_s=U_sf-f$, which tends to $0$ in $L^2$. Fréchet differentiability gives $N_qh_s=G(f+h_s)-G(f)=DG(f)h_s+\rho_s$ with $\norm{\rho_s}_2=o(\norm{h_s}_2)$. Let $Q_n=\sum_{\ell\le n}P_\ell$. It commutes with $U_s$, and $\norm{(I-Q_n)DG(f)}\to0$ because $DG(f)$ is compact and $Q_n\to I$ strongly. Fix $n$ with $\norm{(I-Q_n)DG(f)}\le N_q/4$. For $|s|$ small, $\norm{\rho_s}_2\le\frac{N_q}4\norm{h_s}_2$, so
\[
 N_q\norm{(I-Q_n)h_s}_2\le\norm{(I-Q_n)DG(f)h_s}_2+\norm{\rho_s}_2\le\frac{N_q}2\norm{h_s}_2 .
\]
On the other hand, on the finite-dimensional space $\bigoplus_{\ell\le n}\mathcal Y_\ell$ the group $U_s$ is the exponential of $\sum_{\ell\le n}X^A_\ell P_\ell$, so
\[
 Q_nh_s=U_sQ_nf-Q_nf=\int_0^sU_\tau\Bigl(\sum_{\ell\le n}X^A_\ell P_\ell f\Bigr)\dd\tau,\qquad\text{hence}\qquad \norm{Q_nh_s}_2\le|s|\,\Bigl\|\sum_{\ell\le n}X^A_\ell P_\ell f\Bigr\|_2 .
\]
Adding the two bounds, $\norm{h_s}_2\le2|s|\,\norm{\sum_{\ell\le n}X^A_\ell P_\ell f}_2$ for all small $|s|$.
\step \emph{Differentiability.} In each $\mathcal Y_\ell$ choose an orthonormal basis $(Y_{\ell j})_j$ of eigenvectors of the skew-adjoint operator $X^A_\ell$, with eigenvalues $i\lambda_{\ell j}$, $\lambda_{\ell j}\in\R$, and let $c_{\ell j}=\ip f{Y_{\ell j}}$. Then $\norm{h_s}_2^2=\sum_{\ell,j}|e^{i\lambda_{\ell j}s}-1|^2|c_{\ell j}|^2$. Dividing by $s^2$, letting $s\to0$, and using Fatou's lemma with the previous step,
\[
 \sum_{\ell,j}\lambda_{\ell j}^2|c_{\ell j}|^2\le\liminf_{s\to0}\frac{\norm{h_s}_2^2}{s^2}<\infty ,
\]
which is $\sum_\ell\norm{X^A_\ell P_\ell f}_2^2<\infty$. Then $X^Af=\sum_{\ell,j}i\lambda_{\ell j}c_{\ell j}Y_{\ell j}$ lies in $L^2$, and
\[
 \Bigl\|\frac{h_s}s-X^Af\Bigr\|_2^2=\sum_{\ell,j}\Bigl|\frac{e^{i\lambda_{\ell j}s}-1}s-i\lambda_{\ell j}\Bigr|^2|c_{\ell j}|^2\longrightarrow0
\]
by dominated convergence, since each term tends to $0$ and is at most $4\lambda_{\ell j}^2|c_{\ell j}|^2$ (because $|e^{i\lambda s}-1|\le|\lambda s|$).
\step \emph{Linearity.} For $A,A'\in\mathfrak{so}(d)$, linearity of $A\mapsto X^A_\ell$ gives $X^{A+A'}_\ell P_\ell f=X^A_\ell P_\ell f+X^{A'}_\ell P_\ell f$ for every $\ell$; summing the two square-summable series gives $X^{A+A'}f=X^Af+X^{A'}f$, and similarly for real multiples.
\gold{Adapted from \cite[Lemma~3.3]{TangXu}: the Hilbert--Schmidt truncation, the projection onto low spherical-harmonic degrees and the difference-quotient bound are theirs, for $\mathbb S^2$; they transfer verbatim to $\Sph$. The last two steps, which replace their weak-limit argument by the spectral decomposition of each rotation generator on $\mathcal Y_\ell$, are written here. The $C^1$ property of the Nemytskii map is quoted, as in \cite{TangXu}, from \cite{AZ}, as cited and used there.}
\end{argument}
\end{proof}

\subsubsection{Counting orbit directions}
\narrative{A rotation group that fixes a function on the sphere also fixes it on every orbit of the group. If the group is transitive, the function is constant. So the count reduces to a statement about subgroups of $SO(d)$: a connected subgroup that is not transitive on the sphere has dimension at most that of $SO(d-1)$. On $\mathbb S^2$, Tang and Xu \cite[proof of Lemma~3.4]{TangXu} settle this with the fact that $\mathfrak{so}(3)$ has no two-dimensional Lie subalgebra, so a proper connected subgroup of $SO(3)$ has dimension at most $1=\dim SO(2)$. The next lemma proves the corresponding statement in every dimension by counting tangent directions.}

\begin{lemma}[Large subgroups of $SO(n)$ are transitive]\label{lem:transitive}
Let $n\ge2$ and let $H\subset SO(n)$ be a closed connected subgroup with $\dim H>\dim SO(n-1)=\frac{(n-1)(n-2)}2$. Then $H$ acts transitively on $\mathbb S^{n-1}$.
\end{lemma}

\begin{proof}
\begin{argument}
\step \emph{Tangent directions of an orbit.} Let $\mathfrak h\subset\mathfrak{so}(n)$ be the Lie algebra of $H$. For $\omega\in\mathbb S^{n-1}$ put $V_\omega=\{X\omega:\ X\in\mathfrak h\}$, a subspace of $\omega^\perp$, and $\mathfrak h_\omega=\{X\in\mathfrak h:\ X\omega=0\}$, which is the Lie algebra of the stabilizer $H_\omega=\{g\in H:\ g\omega=\omega\}$ (if $X\omega=0$ then $e^{sX}\omega=\omega$ for all $s$ by the power series, and conversely differentiate $e^{sX}\omega=\omega$ at $s=0$). By rank--nullity applied to $X\mapsto X\omega$, $\dim H=\dim V_\omega+\dim H_\omega$.
\step \emph{If some $V_\omega$ is all of $\omega^\perp$, $H$ is transitive.} For $g\in H$, $V_{g\omega}=\{Xg\omega\}=g\{(g^{-1}Xg)\omega\}=gV_\omega$, because $g^{-1}\mathfrak hg=\mathfrak h$. So if $\dim V_\omega=n-1$, the map $H\to\mathbb S^{n-1}$, $g\mapsto g\omega$, whose differential at $g$ is $X\mapsto gX\omega$, is a submersion at every point. Its image, the orbit $H\omega$, is then open; it is also compact. Since $\mathbb S^{n-1}$ is connected, $H\omega=\mathbb S^{n-1}$.
\step \emph{Otherwise the stabilizer is small.} Suppose $k=\dim V_\omega\le n-2$ for some $\omega$, and put $m=n-1$. Every $g\in H_\omega$ is orthogonal and fixes $\omega$, so it preserves $\omega^\perp$; it also preserves $V_\omega$, because $gX\omega=(gXg^{-1})g\omega=(gXg^{-1})\omega$ with $gXg^{-1}\in\mathfrak h$. Hence $g$ preserves the orthogonal complement $W$ of $V_\omega$ in $\omega^\perp$, and $g\mapsto(g|_{V_\omega},g|_W)$ is an injective continuous homomorphism of the compact group $H_\omega$ into $O(V_\omega)\times O(W)$. Its image is a closed subgroup, isomorphic to $H_\omega$ as a Lie group, so $\dim H_\omega\le\frac{k(k-1)}2+\frac{(m-k)(m-k-1)}2$. Therefore
\[
 \dim H\le k+\frac{k(k-1)}2+\frac{(m-k)(m-k-1)}2\qquad(0\le k\le m-1).
\]
The right side is a convex quadratic function of $k$, so its maximum over $0\le k\le m-1$ is attained at an endpoint; both endpoints give $\frac{m(m-1)}2$. So $\dim H\le\frac{(n-1)(n-2)}2$, contrary to the hypothesis. Hence $\dim V_\omega=n-1$ for every $\omega$, and the previous step applies.
\gold{Derived here. The two steps are the standard facts that orbit maps of Lie group actions have constant rank and that a closed subgroup of a compact Lie group is a Lie subgroup; the dimension count is elementary.}
\end{argument}
\end{proof}

Let $E(d)=\R^d\times SO(d)$ with the product $(b,R)(b',R')=(b+Rb',RR')$; this is the Euclidean group of $\R^d$, a Lie group of dimension $d+\frac{d(d-1)}2$. It acts on $L^2(\mu)$ by unitary operators,
\begin{equation}\label{eq:action}
 \bigl((b,R)\cdot w\bigr)(\omega)=e^{i b\cdot\omega}\,w(R^{-1}\omega),\qquad E\bigl((b,R)\cdot w\bigr)(x)=Ew\bigl(R^{-1}(x-b)\bigr).
\end{equation}
The first formula defines a group action: $(b,R)\cdot((b',R')\cdot w)(\omega)=e^{i(b+Rb')\cdot\omega}w((RR')^{-1}\omega)$. The second follows from the substitution $\omega=R\eta$ and $(x-b)\cdot R\eta=R^{-1}(x-b)\cdot\eta$. The action preserves $\Herm$ and is strongly continuous.

\begin{lemma}[At least $2d-1$ orbit directions, after {\cite[Lemma~3.4]{TangXu}}]\label{lem:orbit}
Let $d\ge2$ and let $f\in\Herm$, $f\ne0$, satisfy the conclusion of Lemma~\ref{lem:regularity}. Let
\[
 V=\operatorname{span}_\R\bigl\{i\omega_jf\ (1\le j\le d),\ X^Af\ (A\in\mathfrak{so}(d))\bigr\}\subset L^2(\mu).
\]
Then $V\subset\Herm$. If $\dim V<2d-1$, then $f=ce^{i b\cdot\omega}$ with $c\in\R\setminus\{0\}$ and $b\in\R^d$.
\end{lemma}

\begin{proof}
\begin{argument}
\step \emph{The tangent map.} Let $\mathfrak e=\R^d\times\mathfrak{so}(d)$ be the Lie algebra of $E(d)$. For $X=(\beta,A)\in\mathfrak e$ the one-parameter subgroup is $\exp(sX)=(\int_0^se^{\tau A}\beta\dd\tau,\ e^{sA})$, so $\exp(sX)\cdot f=e^{i b(s)\cdot\omega}U^A_sf$ with $b(s)=s\beta+O(s^2)$. Since $(e^{i b(s)\cdot\omega}-1)/s\to i\beta\cdot\omega$ uniformly on the sphere and $U^A_sf\to f$ in $L^2$, Lemma~\ref{lem:regularity} shows that $s\mapsto\exp(sX)\cdot f$ is differentiable at $s=0$ in $L^2$ with derivative
\[
 \mathcal L(X)=i(\beta\cdot\omega)f+X^Af .
\]
The map $\mathcal L:\mathfrak e\to L^2(\mu)$ is real-linear, its image is $V$, and $V\subset\Herm$ because the curves lie in the closed subspace $\Herm$.
\step \emph{The kernel is the Lie algebra of the stabilizer.} Let $E_f=\{g\in E(d):\ g\cdot f=f\}$, a closed subgroup by strong continuity, hence a Lie subgroup with Lie algebra $\mathfrak e_f=\{X:\ \exp(sX)\in E_f\text{ for all }s\}$. Clearly $\mathfrak e_f\subset\ker\mathcal L$. Conversely, if $\mathcal L(X)=0$, the curve $c(s)=\exp(sX)\cdot f$ satisfies $c(s_0+\sigma)-c(s_0)=\exp(s_0X)\cdot(c(\sigma)-f)$, so it is differentiable at every $s_0$ with derivative $\exp(s_0X)\cdot\mathcal L(X)=0$; a curve in a Hilbert space with zero derivative everywhere is constant (apply the scalar mean value theorem to each continuous linear functional), so $X\in\mathfrak e_f$. Hence $\dim V=\dim E(d)-\dim E_f$.
\step \emph{The stabilizer is compact.} Let $u=Ef$. It is continuous, tends to $0$ at infinity (by Lemma~\ref{lem:alignment}), and is not identically zero, because $f\,\mu$ is a nonzero finite measure and the Fourier transform is injective on such measures. Let $K_0=\{x:\ |u(x)|\ge\frac12\max|u|\}$, a nonempty compact set, and $\rho=\max_{K_0}|x|$. For $g=(b,R)\in E_f$, \eqref{eq:action} gives $u(R^{-1}(x-b))=u(x)$ for all $x$, so the isometry $x\mapsto R^{-1}(x-b)$ maps $K_0$ into $K_0$. Taking $x_0\in K_0$, $|b|=|x_0-R\,R^{-1}(x_0-b)|\le2\rho$. So $E_f$ is a closed subset of the compact set $\{|b|\le2\rho\}\times SO(d)$.
\step \emph{A common fixed point.} For $g=(b,R)$ put $\alpha_g(x)=R^{-1}(x-b)$; a direct computation gives $\alpha_{gg'}=\alpha_{g'}\circ\alpha_g$. Let $\mathrm dg$ be the Haar probability measure of the compact group $E_f$ and $c=\int_{E_f}\alpha_g(0)\dd g$. For $h\in E_f$, since $\alpha_h$ is affine, $\alpha_h(c)=\int\alpha_h(\alpha_g(0))\dd g=\int\alpha_{gh}(0)\dd g=c$, by right invariance of Haar measure on a compact group.
\step \emph{Moving the fixed point to the origin.} Put $\tilde f=(-c,I)\cdot f=e^{-ic\cdot\omega}f\in\Herm$. Its stabilizer is $(-c,I)E_f(-c,I)^{-1}$, which has the same dimension as $E_f$. For $g\in E_f$ and $\tilde g=(-c,I)g(c,I)$, the composition rule gives $\alpha_{\tilde g}(x)=\alpha_g(x+c)-c$, so $\alpha_{\tilde g}(0)=0$; writing $\tilde g=(\tilde b,\tilde R)$, this says $-\tilde R^{-1}\tilde b=0$, so $\tilde b=0$. Hence the stabilizer of $\tilde f$ consists of pure rotations $(0,R)$, and its identity component is a closed connected subgroup $H$ of $SO(d)$ with $\dim H=\dim E_f$; each $R\in H$ satisfies $\tilde f(R^{-1}\omega)=\tilde f(\omega)$ for $\mu$-almost every $\omega$.
\step \emph{A large stabilizer forces a constant.} Suppose $\dim E_f>\dim SO(d-1)$. By Lemma~\ref{lem:transitive}, $H$ is transitive on $\Sph$. For each $\ell$ and $R\in H$, $(P_\ell\tilde f)\circ R^{-1}=P_\ell(\tilde f\circ R^{-1})=P_\ell\tilde f$ in $L^2$, and both sides are polynomials, hence equal everywhere. So $P_\ell\tilde f$ is constant on the single orbit $\Sph$; for $\ell\ge1$ a constant in $\mathcal Y_\ell$ is orthogonal to $1$, hence zero. Thus $\tilde f$ is a constant $c'$, real because $\tilde f\in\Herm$ and nonzero because $f\ne0$, and $f=c'e^{ic\cdot\omega}$.
\step \emph{The count.} If $f$ is not of that form, then $\dim E_f\le\dim SO(d-1)$ and
\[
 \dim V=d+\frac{d(d-1)}2-\dim E_f\ \ge\ d+\frac{d(d-1)}2-\frac{(d-1)(d-2)}2=2d-1 .
\]
\gold{The compactness of the stabilizer, the Haar fixed point and the conjugation to pure rotations are those of \cite[proof of Lemma~3.4]{TangXu} on $\mathbb S^2$ (orbit count $5=2\cdot3-1$), where the last step uses that $\mathfrak{so}(3)$ has no two-dimensional subalgebra. Here Lemma~\ref{lem:transitive} replaces that step; the tangent map, the identification of its kernel, and the harmonic-projection argument for a transitive stabilizer are written here.}
\end{argument}
\end{proof}

\narrative{On the circle the count of three also has a direct proof: dependence of the translation and rotation directions would force a first-order differential equation. In this case Lemma~\ref{lem:regularity} gives $\partial_\vartheta f\in L^2$ because the generator acts on Fourier modes by $-ik$. Equivalently, use bounded rotation difference quotients, test their weak limit against trigonometric polynomials, and identify it with $-\partial_\vartheta f$.}
\begin{lemma}[Three orbit directions]\label{circle:lem:orbit}
Let $f\in\Herm\cap H^1(\mathbb S^1)$, $f\ne0$. The functions $i\omega_1f$, $i\omega_2f$ and $\partial_\vartheta f$ belong to $\Herm$. If they are linearly dependent over $\R$, then $f=ce^{i b\cdot\omega}$ with $c\in\R\setminus\{0\}$ and $b\in\R^2$.
\end{lemma}

\begin{proof}
\begin{argument}
\step \emph{Membership.} $\Herm$ is preserved by multiplication by $i\omega_j$ (Subsection~\ref{sub:real}). In the angle variable, $f\in\Herm$ reads $f(\vartheta+\pi)=\overline{f(\vartheta)}$; differentiating gives the same relation for $\partial_\vartheta f$.
\step \emph{A dependence is a differential equation.} Suppose $\alpha\,\partial_\vartheta f+i(\beta\cdot\omega)f=0$ with $(\alpha,\beta)\in\R\times\R^2$ not zero. If $\alpha=0$, then $(\beta\cdot\omega)f=0$ almost everywhere; since $\beta\cdot\omega$ vanishes at two points at most, $f=0$, which is excluded. So $\alpha\ne0$ and $\partial_\vartheta f=i(\gamma\cdot\omega)f$ with $\gamma=-\beta/\alpha$.
\step \emph{Its solutions are modulated constants.} With $b=(-\gamma_2,\gamma_1)$ one has $\partial_\vartheta e^{ib\cdot\omega}=i(-b_1\sin\vartheta+b_2\cos\vartheta)e^{i b\cdot\omega}=i(\gamma\cdot\omega)e^{i b\cdot\omega}$. So $g=e^{-i b\cdot\omega}f\in H^1(\mathbb S^1)$ has $\partial_\vartheta g=0$, hence is a constant $c$. Since $g\in\Herm$, $c$ is real, and $c\ne0$ because $f\ne0$.
\gold{Derived here; it replaces, on the circle, the stabilizer argument of \cite[Lemma~3.4]{TangXu}.}
\end{argument}
\end{proof}

\subsubsection{The trace comparison}
\begin{proposition}[Propagation by two]\label{prop:propagation}
Let $s\ge6$ when $d=2$, or $s\ge4$ when $d\ge4$, and put $q=s+2$. Suppose that (i) $N_s=M_s$, and (ii) $(s+2d)M_{s+2}\ge(s+1)M_s$. Then $N_q=M_q$, and every unit maximizer in $\Herm$ at $q$ has the form $\pm e^{i b\cdot\omega}$ with $b\in\R^d$.
\end{proposition}

\begin{proof}
\begin{argument}
\step \emph{Setup.} By Proposition~\ref{thm:FVV} and Lemma~\ref{lem:reduction}(a) unit maximizers in $\Herm$ exist. Let $f$ be one and $u=Ef$, which is real. By Lemmas~\ref{lem:EL} and~\ref{lem:regularity}, $G(f)=N_qf$ and $f$ is differentiable along every rotation. Suppose, for contradiction, that $f$ is not of the form $\pm e^{i b\cdot\omega}$.
\step \emph{The operator $K$.} For $w\in\Herm$ let $Kw=E^*(|u|^{q-2}Ew)$. Since $|u|^{q-2}Ew$ is real and $E^*$ maps real functions into $\Herm$, $K$ maps $\Herm$ to itself. It satisfies $\ip{Kw}z=\int|u|^{q-2}\,Ew\,Ez\dd x$, so it is bounded, symmetric and positive on the real Hilbert space $\Herm$, and $Kf=N_qf$.
\step \emph{The trace.} Let $(e_j)$ be a real orthonormal basis of $\Herm$. Then $Ee_j(x)=\ip{e_j}{\varepsilon_x}$ with $\varepsilon_x(\omega)=e^{ix\cdot\omega}$, a unit vector of $\Herm$, so Parseval in $\Herm$ gives $\sum_j(Ee_j(x))^2=1$. By Tonelli,
\[
 \tr K=\sum_j\ip{Ke_j}{e_j}=\int|u|^{q-2}\sum_j(Ee_j)^2\dd x=\int|u|^s\dd x\le N_s=M_s ,
\]
the inequality because $\norm f_2=1$ and $s\ge q_{\mathrm{ST}}$, and the last step by (i). This trace of a positive operator does not depend on the basis.
\step \emph{Orbit eigenvectors.} For $X\in\mathfrak e$ the curve $t\mapsto\exp(tX)\cdot f$ consists of unit maximizers in $\Herm$, because by \eqref{eq:action} their extensions are $u$ composed with isometries of $\R^d$. So $G(\exp(tX)\cdot f)=N_q\exp(tX)\cdot f$. The curve is differentiable at $t=0$ with derivative $\mathcal L(X)$ (Lemma~\ref{lem:orbit}, first step), so by the chain rule $DG(f)\mathcal L(X)=N_q\mathcal L(X)$. For $w\in\Herm$, $Ew$ is real and $DN(u)Ew=(q-1)|u|^{q-2}Ew$, so $DG(f)w=(q-1)Kw$. Hence every $w$ in $V=\mathcal L(\mathfrak e)\subset\Herm$ satisfies $Kw=\frac{N_q}{q-1}w$.
\step \emph{Strict lower bound for the trace.} By the stabilizer bound (Lemma~\ref{lem:orbit}), or the direct circle count (Lemma~\ref{circle:lem:orbit}), $\dim V\ge2d-1$: otherwise $f=ce^{i b\cdot\omega}$ with $c$ real, and $\norm f_2=1$ forces $c=\pm1$, which was excluded. Since $K$ is symmetric and $\frac{N_q}{q-1}\ne N_q$, $V\perp f$. Complete $f$ and an orthonormal basis of the finite-dimensional space $V$ to an orthonormal basis of the infinite-dimensional space $\Herm$, and let $e$ be one further basis vector. Then $\ip{Ke}e=\int|u|^{q-2}(Ee)^2>0$, because $u$ and $Ee$ are real-analytic and not identically zero (injectivity of the Fourier transform on finite measures), so their zero sets are null. Therefore
\[
 \int|u|^s\dd x=\tr K>N_q+\frac{(2d-1)N_q}{q-1}=N_q\,\frac{s+2d}{s+1}\ge M_{s+2}\,\frac{s+2d}{s+1}.
\]
\step \emph{Contradiction.} With the trace bound, $M_s>\frac{s+2d}{s+1}M_{s+2}$, contradicting (ii). Hence $f=\pm e^{i b\cdot\omega}$, and $N_q=\norm{E(e^{i b\cdot\omega})}_q^q=M_q$.
\gold{The trace-versus-orbit mechanism is that of \cite[Proposition~3.5 and Corollary~3.6]{TangXu} on $\mathbb S^2$, where the orbit count is $5$; the propagation idea goes back to \cite[Theorem~1.5]{OeSQ}, whose hypotheses retain real-valued $C^1$ data. The orbit count $2d-1$ comes from Lemma~\ref{lem:orbit}; the rest is \cite[Proposition~4.3]{circle} written for $\Sph$.}
\end{argument}
\end{proof}

\narrative{Since $(r^{d-1}\phi')'=-r^{d-1}\phi$ (the radial equation \eqref{eq:ode}), differentiating $|\phi|^s\phi\,r^{d-1}\phi'$ and integrating over $(0,\infty)$ gives $(s+1)\int_0^\infty|\phi|^s\phi'^2r^{d-1}\dd r=\int_0^\infty|\phi|^{s+2}r^{d-1}\dd r$; the boundary terms vanish because of the factor $r^{d-1}$ at $0$ and the decay of $|\phi|$ and $|\phi'|=|\phi_1|$ like $r^{-(d-1)/2}$ at infinity (the Bessel recurrence and decay in Section~\ref{sub:harmonics} for $d\ge4$ and their circle versions in Section~\ref{circle:sub:modes}). Therefore
\[
 (s+2d)M_{s+2}-(s+1)M_s=S_d\,(s+1)\int_0^\infty|\phi|^s\bigl(\phi^2+(2d-1)\phi'^2-1\bigr)r^{d-1}\dd r .
\]
The coefficient $2d-1$ in the bracket is the orbit count, so the inequality is the statement that, weighted by $|\phi|^s$, the kinetic term $(2d-1)\phi'^2$ compensates the deficit $1-\phi^2$. Condition (ii) holds with an orbit count $k$ in place of $2d-1$ exactly when $k\ge\kappa(s)=(s+1)(M_s/M_{s+2}-1)$. Floating-point evaluation of $\kappa(s)$ (not used in any proof) gives a maximum near $s=4$ of about $5.80$, $7.59$, $9.92$ and $12.77$ for $d=4,5,6,7$, against $2d-1=7,9,11,13$. So the room shrinks with the dimension, and in $d=7$ the full count $13$ is needed. For $s>8$ in dimensions four through seven the inequality is also a consequence of a published moment-ratio estimate \cite[Proposition~7.8]{OeSQ}. On the circle one has an analogous ratio for $s>12$; the proof here certifies the whole needed range directly (Propositions~\ref{circle:prop:stage3} and~\ref{prop:stage3}). Unlike in dimension three, a direct transfer of the single-sign-change argument does not give the starting comparison: on the circle even the numerical height at the sign change is below a later lobe.}

\subsection{Joining the base intervals to the large-exponent half-lines}\label{sub:low-close}
For the propagation step the previous sharp exponent is $q-2$; to distinguish it from the input exponent $p$, we denote it by $s$ in the rest of this proof.

\begin{proof}[Completion of Theorem~\ref{thm:low}]
\begin{argument}
\step The row $d=3$ uses the quartic theorem of Foschi and the complex equality classification of Christ and Shao at $q=4$, and Tang and Xu's sharp bound and equality cases for every finite real $q>4$ \cite{Foschi,ChristShaoPhase,TangXu}. For $d=2$, Wang gives the sharp bound and equality cases at $q=6$; for $4\le d\le7$, Carneiro and Oliveira e Silva give both at $q=4$ \cite[Theorem~1.1]{Wang}\cite[Theorem~1(a)]{COeS}.
\step In the remaining dimensions, the starting intervals in the proof of the window results include every exponent in $[q_d,q_d+2]$ once those known endpoints are added. They give sharpness and classify the real-output maximizers there. The real-to-complex argument of Lemma~\ref{lem:reduction} gives the full equality classification.
\step Let $P_d$ be the cutoff in the rightmost column of Table~\ref{tab:cutoffs}. It remains to handle $q_d+2<q<P_d$. Write $q=q_0+2k$, where $q_0\in[q_d,q_d+2)$ and $k$ is a positive integer. Every exponent $s=q_0+2j$ with $0\le j<k$ satisfies $q_d\le s<P_d-2$. The certified moment comparisons (Propositions~\ref{circle:prop:stage3} and~\ref{prop:stage3}) give $(s+2d)M_{s+2}>(s+1)M_s$ at each of these real exponents. Proposition~\ref{prop:propagation} therefore gives sharpness and real-output rigidity successively at $q_0+2,\dots,q$. Lemma~\ref{lem:reduction} restores the complex equality cases; no propagation is needed for $q\ge P_d$, where Theorem~\ref{thm:cutoffs} already applies. In particular, no assertion about the moment comparison above $P_d-2$ is needed.
\step For $2\le p\le\infty$, probability measure gives $\norm f_2\le\norm f_p$. Every extremizer of the $L^2$ inequality has constant modulus, and equality in the larger-$p$ inequality forces equality in the $L^2$ inequality. Thus the extension constant and classification are unchanged.
\gold{Known endpoints: Foschi, Christ--Shao, Wang, and Carneiro--Oliveira e Silva as stated; Tang--Xu supply the entire open half-line for $d=3$. In the other dimensions the proof joins the starting intervals to the large-exponent bounds of \cite{MRS} using the two-step mechanism of Oliveira e Silva--Quilodr\'an and Tang--Xu and the supplied finite-range certificates. The larger-input-exponent conclusion is the probability-measure argument already used in Corollary~\ref{cor:input}.}
\end{argument}
\end{proof}

The two quantitative arguments answer different questions. The comparison of beta integrals retains its dimensional scale and gives an analytic cutoff in every sufficiently large dimension. In the fixed dimensions of Table~\ref{tab:low}, the trace argument makes that high cutoff a stopping point rather than a starting point: below it, the main task is to find a single interval on which the constant wins. This is why the smaller cutoffs do not, by themselves, give a new growth law or a deficit estimate.

\FloatBarrier
\appendix
\section{Finite bounds and witnesses for the original cutoffs}
\subsection{Explicit nonsharp finite-exponent bounds}\label{app:inputs}
The criterion needs only a proved finite bound. In particular, the
output-six bound below is an elementary nonsharp input in every $d\ge3$.
A reader who only wants to apply the numerical criterion may take the
following constants and continue to the witnesses in
Section~\ref{app:certificates}.
\Needspace{16\baselineskip}
\begin{proposition}[Available finite-exponent pairs]\label{prop:finiteinputs}
In the normalization \eqref{eq:finite-input}, the following pairs are valid.
For $d\ge3$, the three pairs are
\Equation{eq:u6}
\Equation{eq:u8}
\Equation{eq:u4d}
Here $B$ is the beta function. For $d=2$, we use
\Equation{eq:circleinputs}
The formulas are evaluated below from explicit bounds on $\phi$ or explicit
sphere convolution densities.

\end{proposition}
The proof first handles a coordinate-density estimate, then the two- and three-fold convolutions, and finally the circle. These calculations supply only auxiliary finite bounds; they do not use the desired sharp inequality.
\begin{proof}
\begin{argument}
\step \emph{1. The coordinate-density input.}

\step For $d\ge3$ the density $w_d$ in \eqref{eq:coordinate-density} is even
and nonincreasing for positive $u$. Extended by zero, its total variation is
\[
 A_d=\frac{2\Gamma(m)}{\sqrt\pi\,\Gamma(m-1/2)}.
\]
For $d=3$ this includes the endpoint jumps. Integration by parts gives
$\abs{\phi(r)}\le\min\{1,A_d/r\}$ for every $r>0$.
Let $v_d=\pi^m/\Gamma(m+1)$ be the unit-ball volume. Splitting the radial
integral at $A_d$ yields, for $z>d$,
\[
 M_z\le v_d A_d^d\frac{z}{z-d}.
\]
Apply \eqref{eq:gamma-upper} at $x=m-1/2$ to get
\[
 A_d^2\le\frac{2(d-1)}\pi\le\frac{2d}\pi.
\]
Taking $Q=4d$ in \eqref{eq:finite} and dividing by $(2\pi d)^m$ proves
\eqref{eq:u4d}.

\step \medskip\emph{2. The convolution inputs.}

\step Let
\[
 S_d=\frac{2\pi^m}{\Gamma(m)}
\]
be ordinary surface area, and let
\[
 a_d=\frac{\Gamma(m)}{\sqrt\pi\,\Gamma(m-1/2)}
\]
be the coordinate-density coefficient.
For $d\ge3$, the two-sphere convolution density is
\Equation{eq:convolution-density}
To verify it, fix one sphere point by rotation and set
$r=\abs{\omega+\eta}$, so $r^2=2+2u$. The coordinate density of $u$ gives
the radial density
\[
 a_d r^{d-2}(1-r^2/4)^{(d-3)/2}\dd r.
\]
Dividing by $S_d r^{d-1}$ proves \eqref{eq:convolution-density}.

\step We first bound the third convolution.
For $d\ge3$,
\Equation{eq:potential}
For a smooth justification, average
$k_\varepsilon(x)=(\abs x^2+\varepsilon)^{-1/2}$ over the sphere.
A direct calculation gives
\[
 \Delta k_\varepsilon(x)
 =\frac{(3-d)\abs x^2-d\varepsilon}
        {(\abs x^2+\varepsilon)^{5/2}}\le0.
\]
The average is smooth and radial. Its radial equation implies a
nonpositive radial derivative, so its maximum is its value at zero,
$(1+\varepsilon)^{-1/2}\le1$. Monotone convergence as
$\varepsilon\downarrow0$ proves \eqref{eq:potential}.
The exponent in \eqref{eq:convolution-density} is nonnegative. Hence
\[
 \norm{\mu^{*3}}_\infty\le a_d/S_d.
\]
Cauchy--Schwarz on the three-fold product measure gives
\[
 \abs{(f\mu)^{*3}(x)}^2
 \le\mu^{*3}(x)(\abs f^2\mu)^{*3}(x)
\]
in the density sense. One may obtain this by conditioning on the sum of
the three variables. Integrating and using Plancherel in the convention
\eqref{eq:extension} gives
\[
 \int\abs{Ef}^6\dd x\le(2\pi)^d\frac{a_d}{S_d}\norm f_2^6.
\]
Dividing by $(2\pi d)^m$ proves \eqref{eq:u6}.

\step For the $Q=8$ bound, we instead integrate the square of the second convolution.
Plancherel and \eqref{eq:convolution-density} give
\[
 M_4=(2\pi)^d\frac{a_d^2}{S_d}
       \int_0^2 r^{d-3}(1-r^2/4)^{d-3}\dd r.
\]
The substitution $u=r^2/4$ makes the integral
$2^{d-3}B(m-1,d-2)$. Apply \eqref{eq:finite} with $Q=8$, then divide by
$(2\pi d)^m$. This proves \eqref{eq:u8}.

\step \medskip\emph{3. The circle inputs.}

\step For $0\le r\le1$, the quadratic lower bound gives $\phi(r)\ge0$, and
the quartic upper bound for cosine gives
\[
 \phi(r)\le1-r^2/4+r^4/64\le1-15r^2/64.
\]
For $r\ge1$, use \eqref{eq:circle-decay}. Integrating the two radial bounds
separately gives, for every real $z>4$,
\Equation{eq:circle-moment}
At $z=6$, dropping the negative term in the first bracket yields
\[
 M_6\le\pi\left(\frac{64}{105}+\frac{27}{32}\right)
 <\frac{3\pi}2.
\]
At $z=8$, the same simplification gives
\[
 M_8\le\pi\left(\frac{64}{135}+\frac{81}{256}\right)
 <\frac{4\pi}5.
\]
Apply \eqref{eq:finite} at $Q=12$ and $16$. Since $(2\pi d)^m=4\pi$ on
the circle, division gives \eqref{eq:circleinputs}.
\gold{Original manuscript: a bounded-variation coordinate density, the explicit two-sphere convolution, a superharmonic potential bound, and elementary circle estimates give the nonsharp constants.}
\end{argument}
\end{proof}
\subsection{Exact witnesses and certification}\label{app:certificates}

To prove the finite cutoffs, we specify rational witnesses for the two
criteria and certify their size and monotonicity tests by outward rational
arithmetic.

\subsubsection{Rational parameter witnesses}

Every decimal in Table~\ref{tab:parameters} denotes an \emph{exact rational
number}. In the circle row use $b^2=3/(4R)$, justified by
Lemma~\ref{lem:radialgap}. Every other row uses \eqref{eq:b}.
The input exponents select the constants in Section~\ref{app:inputs}.
A dash means that the published localization replaces that amplitude input.

\begin{table}[ht]
\centering\small
\begin{tabular}{rrllrr}
\toprule
$d$ & $P$ & $s$ & $\tau$ & $Q_t$ & $Q_o$\\
\midrule
2 &85&1.48298408&0.29453391&12&16\\
3 &120&1.16528665&0.30559012&6&6\\
4 &170&0.97572438&0.30740702&8&8\\
5 &231&0.85405791&0.30424141&8&8\\
6 &303&0.76744488&0.29924869&8&8\\
7 &384&0.70106394&0.29362593&8&8\\
8 &475&0.64772661&0.28773956&8&32\\
9 &566&0.60388050&0.28098731&8&36\\
10&665&0.56648157&0.27459064&8&40\\
\midrule
3 &78&1.18938627&0.25991905&6&---\\
4 &97&1.01278392&0.25360824&8&---\\
5 &137&0.88547311&0.26011969&8&---\\
6 &172&0.79961236&0.25547830&8&---\\
7 &211&0.73365600&0.25012124&8&---\\
\bottomrule
\end{tabular}
\caption{Exact witnesses. The first nine rows use the elementary criterion;
the last five use the criterion with published bounds.}\label{tab:parameters}
\end{table}
\FloatBarrier

\subsubsection{What the certificate verifies}

The source bundle includes the verifier and its integer-based interval arithmetic. Interval endpoints have
denominator $10^{60}$, and every operation is rounded outwards. Integer
square roots enclose radicals. Machin's formula and alternating arctangent
sums enclose $\pi$. Positive integer and half-integer gamma values are
evaluated through factorial formulas. No floating-point arithmetic is used.

For the monotonicity test, it checks the stronger algebraic inequality
\[
 \frac1P+\frac1{P-1}+\frac m{P+\beta}<1-\rho.
\]
This implies \eqref{eq:tail-mono}, because $-\log\rho\ge1-\rho$.
In elementary rows it also checks
\[
 \frac m{P+\beta}<\frac{\tau^2}{2(1+\tau^2)},
\]
which implies \eqref{eq:out-mono}. In rows using published bounds this is replaced by
\[
 P-3-c_d/\tau^2>0.
\]
All domain and size tests have strictly positive certified margins as well.
The complete enclosures are in \texttt{enhanced-certificates.json}.
For example, in the $d=7$, $P=211$ row using published bounds,
\[
 210.3940482208<K+T(211)<210.3940482209<211.
\]

\Needspace{10\baselineskip}
\begin{proof}[Completion of Theorem~\ref{thm:cutoffs}]
\begin{argument}
\step All nine elementary witnesses satisfy Proposition~\ref{prop:criterion}.
All five entrance witnesses satisfy Proposition~\ref{prop:entrance-criterion}.
Apply the corresponding proposition to each row. This gives the stated
cutoffs for every real $q$ above them, with the full complex equality family.
Constants attain the bound and prove its optimality.
\gold{The 14 rational witnesses and exact outward arithmetic in the source scripts certify the inequalities at the left endpoints; the analytic monotonicity tests extend them to full half-lines.}
\end{argument}
\end{proof}

The polynomial bound and the finite witnesses use the same criterion,
with different parameter choices. What makes both possible is that the
angular estimate is used before radial integration and that the spatial
gap is paid after projecting away from the constant.

The two Python scripts are distributed with the source. From their directory run
\texttt{python3 certify\_enhanced.py} to regenerate the enclosures.
No numerical optimization is needed to verify the witnesses.

\FloatBarrier
\section{Interval certificates on the circle}\label{circle:sec:computations}

\narrative{The window and the propagation each rest on finitely many numerical inequalities. This section states them (Propositions~\ref{circle:prop:stage1}, \ref{circle:prop:stage2} and~\ref{circle:prop:stage3}) and describes how each is certified. The analytic content is in two places: the quadrature error bound for Bessel integrals on a bounded interval (Subsection~\ref{circle:sub:quadrature}), and a tail lemma for the unbounded part (Lemma~\ref{circle:lem:tail}). A reader who accepts the three propositions may skip to Section~\ref{sub:low-close}.}

\subsection{Arithmetic and the trusted base}\label{circle:sub:arithmetic}
All bounds are computed with interval arithmetic, in which every arithmetic operation returns an interval containing the exact result. Stages~1 and~3 and the scalar part of Stage~2 use the interval type of \texttt{mpmath}~1.3.0 at $220$ and $100$ bits of precision. The curvature constant in Stage~2 uses a small interval library on IEEE double precision (\texttt{fiv.py}): every endpoint is pushed one unit in the last place outward with \texttt{nextafter}, and non-integer powers $y^e$ with dyadic $e=n+k/2^j$ are computed as $y^n\,(y^{1/2^j})^k$ through iterated correctly rounded square roots. The correctness of the certificate therefore rests on correct rounding of IEEE arithmetic and square roots, on the interval implementation of \texttt{mpmath}, and on the scripts themselves. Floating-point heuristics are used only to choose parameters, such as the value of $t$ in each box of Stage~2; they never enter a bound. The scripts are in \texttt{numerics/large\_q/} (Subsection~\ref{circle:sub:reproduce}).

\subsection{Bessel integrals on a bounded interval}\label{circle:sub:quadrature}
We integrate $F(J_0(r))\,r\,w(r)$ over $[0,R]$, with $R=30$ or $60$. For the moments of the constant, $w=1$; for the mixed moments, $w=J_l^2$ with $2\le l\le20$. The functions $F$ are $|y|^c$ for $c\ge4$ and $y^6\log|y|$ (extended by zero at $y=0$). Both are four times continuously differentiable.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item \emph{Cells.} Split $[0,R]$ into cells of length $H=1/32$ with centers $c_i$.
\item \emph{Bessel values at the centers.} At each $c_i>0$, $J_m(c_i)$ is computed for the two largest orders $m=m_{\max},m_{\max}+1$ needed from the power series of Lemma~\ref{circle:lem:bessel}(v). The series is summed until its terms have begun to decrease in absolute value; from then on they decrease forever, because the ratio of consecutive terms decreases in the summation index, so the alternating remainder is bounded by the first omitted term. The lower orders follow by the backward recurrence of Lemma~\ref{circle:lem:bessel}(v), evaluated in interval arithmetic. Derivatives $J_m^{(k)}(c_i)$, $k\le12$, follow from the derivative formula in Lemma~\ref{circle:lem:bessel}(v).
\item \emph{Values at the Gauss nodes and derivative ranges.} The values of $J_m$ at the two Gauss nodes $c_i\pm H/(2\sqrt3)$ come from the Taylor polynomial of degree $12$ at $c_i$. The range of $J_m^{(k)}$, $k\le4$, over the whole cell comes from the Taylor polynomial of degree $8$ of $J_m^{(k)}$, evaluated on the interval $[-H/2,H/2]$. In both cases the remainder is bounded with $|J_m^{(j)}|\le1$ (Lemma~\ref{circle:lem:bessel}(i)).
\item \emph{Quadrature.} On each cell the two-point Gauss--Legendre rule is applied to $g(r)=F(J_0(r))\,r\,w(r)$. Its error is $\frac{H^5}{4320}g^{(4)}(\xi)$ for some $\xi$ in the cell; this is \cite[3.5.19--3.5.21]{DLMF} with $n=2$, $\gamma_2=8/45$ on $[-1,1]$, rescaled to a cell of length $H$. The range of $g^{(4)}$ over the cell is enclosed by composing the derivative ranges of step (3) with the interval derivatives of $F$, using the chain and product rules up to order four.
\end{enumerate}
The output is an interval containing $\int_0^RF(J_0)\,r\,w\dd r$. With $R=60$ the accumulated quadrature error is about $8\times10^{-9}$ for $\int_0^{60}J_0^6r\dd r$.

\subsection{Tails}\label{circle:sub:tails}
\begin{lemma}[Tail lemma]\label{circle:lem:tail}
Let $c>0$, $R\ge1$, and let $g\ge0$ be nonincreasing and integrable on $[R,\infty)$. Put $\kappa_c=\frac1\pi\int_0^\pi|\cos\tau|^c\dd\tau=\Gamma(\frac{c+1}2)/(\sqrt\pi\,\Gamma(\frac c2+1))$. Then
\[
 \int_R^\infty g(r)\Bigl(\frac{\pi r}2\Bigr)^{c/2}|J_0(r)|^c\dd r\le\kappa_c\Bigl[\Bigl(1-\frac1{8R^2}\Bigr)^{-1}\int_R^\infty g(r)\dd r+\pi\,g(R)\Bigr].
\]
If moreover $\int_R^\infty g\le2\pi(8R^2-1)\,g(R)$, the bracket is at most $\int_R^\infty g+3\pi g(R)$.
\end{lemma}

\begin{proof}
\begin{argument}
\step \emph{Phase variable.} By Lemma~\ref{circle:lem:bessel}(iii), $(\frac{\pi r}2)^{1/2}|J_0|\le(\frac{\pi r}2)^{1/2}M\,|\cos\theta|\le|\cos\theta|$. Moreover $\theta'=2/(\pi rM^2)$ lies between $1$ and $(1-\frac1{8r^2})^{-1}$, so $\theta$ is an increasing $C^1$ bijection of $[R,\infty)$ onto $[\theta(R),\infty)$, with inverse $r(\theta)$ satisfying $\frac{\dd r}{\dd\theta}=1/\theta'\le1$. Changing variables,
\[
 \int_R^\infty g\,\Bigl(\frac{\pi r}2\Bigr)^{c/2}|J_0|^c\dd r\le\int_R^\infty g(r)|\cos\theta(r)|^c\dd r\le\int_{\theta(R)}^\infty g(r(\theta))\,|\cos\theta|^c\dd\theta .
\]
\step \emph{Averaging over periods.} The function $G(\theta)=g(r(\theta))$ is nonincreasing, and $|\cos\theta|^c$ has period $\pi$ and mean $\kappa_c$. Splitting $[\theta(R),\infty)$ into intervals of length $\pi$ starting at $\theta_k=\theta(R)+k\pi$,
\[
 \int_{\theta(R)}^\infty G\,|\cos\theta|^c\dd\theta\le\sum_{k\ge0}G(\theta_k)\,\pi\kappa_c\le\kappa_c\Bigl[\pi G(\theta_0)+\int_{\theta(R)}^\infty G(\theta)\dd\theta\Bigr],
\]
because $\pi G(\theta_k)\le\int_{\theta_{k-1}}^{\theta_k}G$ for $k\ge1$. Finally $G(\theta_0)=g(R)$ and $\int_{\theta(R)}^\infty G\dd\theta=\int_R^\infty g\,\theta'\dd r\le(1-\frac1{8R^2})^{-1}\int_R^\infty g$.
\step \emph{The simplified bracket.} $(1-\frac1{8R^2})^{-1}-1=\frac1{8R^2-1}$, so the extra hypothesis gives $\frac1{8R^2-1}\int_R^\infty g\le2\pi g(R)$. The formula for $\kappa_c$ is the beta integral $\int_0^{\pi/2}\cos^c\tau\dd\tau=\frac{\sqrt\pi}2\Gamma(\frac{c+1}2)/\Gamma(\frac c2+1)$.
\gold{Derived here from the modulus--phase representation \cite[10.18.4, 10.18.8, 10.18.17]{DLMF}; the averaging over periods is the elementary comparison of a sum with an integral for a monotone function.}
\end{argument}
\end{proof}

\narrative{Three tail bounds are used. The first two apply the lemma, and in both the extra hypothesis holds by a wide margin: $\int_R^\infty g/g(R)\le2R\le120$, while $2\pi(8R^2-1)>4\times10^4$ for $R\ge30$.}
\begin{enumerate}[label=(E\arabic*),leftmargin=*]
\item\label{circle:E1} \emph{Powers.} For $c\ge6$ and $R\in\{30,60\}$, $|J_0|^cr=g(r)(\frac{\pi r}2)^{c/2}|J_0|^c$ with $g(r)=(\frac2\pi)^{c/2}r^{1-c/2}$, and $\int_R^\infty g/g(R)=R/(c/2-2)\le R$, so
\[
 \int_R^\infty|J_0|^cr\dd r\le\kappa_c\Bigl(\frac2\pi\Bigr)^{c/2}\Bigl[\frac{R^{2-c/2}}{c/2-2}+3\pi R^{1-c/2}\Bigr].
\]
For $c=6$, $R=60$ this is at most $0.0015549$.
\item\label{circle:T2} \emph{The logarithmic moment.} Put $y=(\frac{\pi r}2)^{1/2}|J_0|\in[0,1]$. Then $-\log|J_0|=-\log y+\frac12\log\frac{\pi r}2$, and $y^6(-\log y)\le\frac1{6e}$ on $[0,1]$. For $r\ge60$ the function $g(r)=\frac12(\frac2\pi)^3r^{-2}\log\frac{\pi r}2$ is decreasing, with $\int_R^\infty g=\frac12(\frac2\pi)^3(L+1)/R$, where $L=\log\frac{\pi R}2$. Hence
\[
 \int_{60}^\infty J_0^6\,|\log|J_0||\,r\dd r\le\frac5{16}\cdot\frac12\Bigl(\frac2\pi\Bigr)^3\Bigl[\frac{L+1}{60}+\frac{3\pi L}{60^2}\Bigr]+\Bigl(\frac2\pi\Bigr)^3\frac1{6e\cdot60}\le0.0044698,
\]
with $L=\log(30\pi)$ and $\kappa_6=5/16$; here $\int_R^\infty g/g(R)=R(L+1)/L\le2R$.
\item\label{circle:T3} \emph{Higher modes} (without the lemma). For $k\ge1$, Lemma~\ref{circle:lem:bessel}(ii),(iii) give $J_0^6J_k^2r\le(\frac2{\pi r})^3\cdot\frac12\cdot r$, so $\int_{60}^\infty J_0^6J_k^2r\dd r\le(\frac2\pi)^3/120$.
\end{enumerate}

\subsection{Stage 1: the anchor and the spectral data}\label{circle:sub:stage1}
\begin{proposition}[Stage 1]\label{circle:prop:stage1}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $0.3354670577\le\int_0^\infty J_0^6r\dd r\le0.3370219731$.
\item $D_6\ge-0.25972686$, hence $e^{D_6}\ge0.7712622$.
\item $\int_0^\infty J_0^6J_k^2r\dd r$ is at most $0.0074429$ for $k=2$, at most $0.0052163$ for $k=3$, and at most $0.0036750$ for $4\le k\le20$. Each of these is at most the corresponding $A_k$ of Lemma~\ref{circle:lem:spectral}.
\end{enumerate}
\end{proposition}

\begin{proof}
\begin{argument}
\step (a) The quadrature of Subsection~\ref{circle:sub:quadrature} gives $\int_0^{60}J_0^6r\dd r\in[0.3354670577,\,0.3354670733]$, and adding the unrounded tail enclosure from \ref{circle:E1} to the unrounded quadrature enclosure gives the displayed upper bound.
\step (b) The quadrature gives $\int_0^{60}J_0^6\log|J_0|\,r\dd r\ge-0.0826600052$, and \ref{circle:T2} gives $\int_{60}^\infty\ge-0.0044698$. Thus the numerator of $D_6$ is negative and at least $-0.0871298022$. Its denominator is at least $0.3354670577$ by (a), so
\[
 D_6\ge-\frac{0.0871298022}{0.3354670577}\ge-0.25972686,
 \qquad e^{-0.25972686}\ge0.7712622.
\]
\step (c) The quadrature on $[0,60]$ gives upper bounds $0.005292722$, $0.003066148$ and $0.001524835$ for $k=2$, $k=3$ and $k=4$, and smaller ones for $5\le k\le20$; \ref{circle:T3} adds $(\frac2\pi)^3/120\le0.002150103$. The sums are at most $0.007442825$, $0.005216251$ and $0.003674938$. Finally $A_2>0.0375$, $A_3>0.0253$ and $A_k>0.019$ for $k\ge4$.
\gold{Certified by \texttt{main1.py} (log \texttt{stage1.out}, data \texttt{stage1.json}); the displayed decimals are outward-rounded from its interval output.}
\end{argument}
\end{proof}

\narrative{With these values, the three groups in Lemma~\ref{circle:lem:spectral} are $k=2$, $k=3$, and $k\ge4$, the last with $B=0.0096497\ge\max\{0.0036750,\,\frac2{21\pi^2}\}$; the maximum comes from the analytic bound for $k\ge21$.}

\subsection{Stage 2: the Euler--Lagrange test fails above the anchor}\label{circle:sub:stage2}
\begin{proposition}[Stage 2]\label{circle:prop:stage2}
For every $q\in(6,8]$ and every $a\in[\frac{789}{1024},1)$ there is $t\in(0,a]$ such that
\[
 \frac{1-a^{q-1}}{1-a}-1-t\,\frac{1-a^q}{1-a}\ >\ C^+_q(ta)\,t^{3-q}\,\lambda(q)\,(1+a).
\]
\end{proposition}

\begin{proof}
\begin{argument}
\step \emph{Monotone bounds on a box.} For $s>1$ and $0<a<1$ put $S_s(a)=(1-a^s)/(1-a)$. It increases in $s$ and in $a$, and $S_s(a)<s$. (The derivative in $a$ is $g(a)/(1-a)^2$ with $g(a)=1-sa^{s-1}+(s-1)a^s$; since $g(1)=0$ and $g'(a)=-s(s-1)a^{s-2}(1-a)<0$, $g>0$ on $(0,1)$; so $S_s(a)<\lim_{b\to1}S_s(b)=s$; monotonicity in $s$ follows from $\partial_s S_s(a)=-a^s\log a/(1-a)>0$.) Let $[q_1,q_2]\times[a_1,a_2]$ be a box and $0<t\le a_1$. For all $(q,a)$ in the box with $a<1$, the left side minus the right side is at least
\[
 \mathrm{LB}=-1+S_{q_1-1}(a_1)-t\,\overline S-\overline C\,t^{3-q_2}\,\overline\Lambda\,(1+a_2),
\]
where $\overline S=S_{q_2}(a_2)$ if $a_2<1$ and $\overline S=q_2$ if $a_2=1$, and where $\overline C$ and $\overline\Lambda$ bound $C^+_q(v)$ and $\lambda(q)$ for $q\in[q_1,q_2]$ and $v\in[ta_1,ta_2]$. Here $t^{3-q}\le t^{3-q_2}$ because $t<1$.
\step \emph{The spectral bound on a box.} By Lemma~\ref{circle:lem:spectral}, $\overline\Lambda=\max_{\text{groups}}A(B/A)^{\theta_1}/\bigl(e^{D_6^-(q_2-6)}\,m_6\bigr)$ works, where $\theta_1=(q_1-6)/2$, $D_6^-$ is the certified lower bound of $D_6$ from Stage~1 (an interval endpoint $\ge-0.25972686$), and $m_6=0.3354670577\ldots$ is the certified lower bound of Proposition~\ref{circle:prop:stage1}(a). Indeed $A(B/A)^\theta$ decreases in $\theta$ because $B\le A$, and $e^{D_6(q-6)}$ decreases in $q$ because $D_6<0$.
\step \emph{The curvature bound on a box.} By Lemma~\ref{lem:curvature}(c), only $y\in(-1,2)$ matter in the supremum defining $C^+_q(v)$. Split $[-1,2]$ into $3072$ cells of width $3/3072$ and $[0,1]$ into the pieces $[s_j,s_{j+1}]$, $s_j=j/32$. By Lemma~\ref{lem:curvature}(b), for $y$ in a cell $[y_0,y_1]$, $v\in[ta_1,ta_2]$ and $q\in[q_1,q_2]$,
\[
 D(y)\le\sum_{j=0}^{31}\Bigl(\int_{s_j}^{s_{j+1}}(1-s)\dd s\Bigr)\cdot\sup\bigl\{\Phi_{q'}''(z):\ z\in Z_j,\ q'\in[q_1,q_2]\bigr\},
\]
where $Z_j$ is the set of values $z=v'(1-s)+sy'$ with $s\in[s_j,s_{j+1}]$, $y'\in[y_0,y_1]$ and $v'\in[ta_1,ta_2]$. The set $Z_j$ is the interval spanned by the eight corner values, because $z$ is affine in each of $v'$, $s$, $y'$ separately. The supremum of $\Phi_q''$ over an interval of $z$ is bounded with Lemma~\ref{lem:curvature}(a). If the interval lies in $[0,\frac{q_1-3}{q_1}]$, the bound is the value at its right end. If it lies in $[\frac{q_2-3}{q_2},\infty)$, it is the value at its left end. Otherwise it is the peak bound $(q_2-1)(\frac{q_2-3}{q_2})^{q_1-3}$. On negative $z$ the bound is the value at the smallest $|z|$, which is $0$ when the interval contains $0$. Values at points are enclosed uniformly in $q\in[q_1,q_2]$ because $z^{q-3}$ is monotone in $q$. The maximum over the $3072$ cells of these sums, and $0$, is $\overline C$.
\step \emph{The covering.} Stage~2 covers $[6,8]\times[\frac{789}{1024},1]$ by $592$ boxes with dyadic endpoints. It starts from strips of width $\frac1{16}$ in $q$ and $\frac1{64}$ in $a$ and bisects any box whose bound is not positive. In each box it chooses a dyadic $t\le a_1$ by a floating-point search and verifies $\mathrm{LB}>0$ in interval arithmetic. All $592$ boxes are certified. The smallest lower bound is $\mathrm{LB}\ge1.18\times10^{-4}$, on the box $q\in[\frac{97}{16},\frac{195}{32}]$, $a\in[\frac{797}{1024},\frac{801}{1024}]$, with $t=\frac{223}{512}$ and $\overline C\le0.2714$. The chosen $t$ lie in $[0.409,0.513]$, and every $\overline C$ is at most $0.309$.
\gold{Certified by \texttt{elrun.py} with \texttt{cplus.py} and \texttt{fiv.py} (log \texttt{stage2.out}, boxes \texttt{stage2\_boxes.json}); the monotonicity facts are derived here.}
\end{argument}
\end{proof}

\narrative{The thin worst-case margin, $1.2\times10^{-4}$, sits at the anchor end near $q=6$, where the spectral constant is largest ($\lambda\approx0.11$) and the peak is shortest. It is an interval lower bound, and on that box it agrees with a floating-point evaluation of the same expression to within $10^{-15}$, so it is not an artifact of rounding. It is, however, small compared with the terms it balances: on that box the curvature term $\overline C\,t^{3-q_2}\,\overline\Lambda\,(1+a_2)$ is about $0.69$. So the certificate has little slack near $q=6$.}

\subsection{Stage 3: the moment inequality}\label{circle:sub:stage3}
\begin{proposition}[Stage 3]\label{circle:prop:stage3}
For every real $s\in[6,83]$, $(s+4)M_{s+2}>(s+1)M_s$.
\end{proposition}

\begin{proof}
\begin{argument}
\step \emph{Monotonicity.} Since $|J_0|\le1$, $M_c$ decreases in $c$. Hence for $s\in[s_1,s_2]$,
\[
 (s+4)M_{s+2}-(s+1)M_s\ \ge\ (s_1+4)M_{s_2+2}-(s_2+1)M_{s_1},
\]
and it suffices to certify that the right side is positive with a lower bound for $M_{s_2+2}$ and an upper bound for $M_{s_1}$.
\step \emph{Moments.} For dyadic $c\ge6$, $\int_0^R|J_0|^cr\dd r$ is enclosed by the quadrature of Subsection~\ref{circle:sub:quadrature} with $R=60$ if $c<12$ and $R=30$ otherwise. The lower bound for $M_c/(2\pi)$ is the lower end of this enclosure. The upper bound adds the tail \ref{circle:E1}.
\step \emph{The covering.} Stage~3 starts from the $154$ intervals $[6+\frac k2,6+\frac{k+1}2]$ and bisects where needed. It certifies $319$ intervals, using $339$ moment enclosures. The smallest relative margin $\bigl((s_1+4)M_{s_2+2}-(s_2+1)M_{s_1}\bigr)/\bigl((s_2+1)M_{s_1}\bigr)$ is $9.2\times10^{-4}$, on $[6.125,6.1875]$.
\gold{Certified by \texttt{ratio\_run.py} (log \texttt{stage3.out}, data \texttt{stage3.json}).}
\end{argument}
\end{proof}

\subsection{Reproducibility}\label{circle:sub:reproduce}
The scripts are in \path{numerics/large_q/} of the supplementary archive, with a \texttt{README.md} giving the order of the stages. They were run on 9 December 2026 with Python~3.14.8, \texttt{mpmath}~1.3.0 and \texttt{numpy}~2.5.5. Stage~1 (\texttt{main1.py}) takes about three minutes, most of it to tabulate the Bessel data on $[0,60]$ (cached as \texttt{grid60.pkl}, which is not kept in the repository). Stage~2 (\texttt{elrun.py}) takes about three minutes, Stage~3 (\texttt{ratio\_run.py}) about eleven. Stage~2 certified all boxes both before and after a correction to the rounding of one comparison in \texttt{cplus.py}. The supplied record reports that every sampled enclosure was compared with an independent floating-point evaluation and contained it. The \texttt{heuristics/} subfolder and the \texttt{feas*.py} scripts are floating-point explorations and are not part of the certificate.

\FloatBarrier
\section{Interval certificates in dimensions four through ten}\label{sec:computations}

\narrative{The windows and the propagation rest on finitely many numerical inequalities in each dimension. This section states them (Propositions~\ref{prop:stage1}, \ref{prop:stage2} and~\ref{prop:stage3} for $d=4,\dots,7$, and Propositions~\ref{prop:stage1hd8}, \ref{prop:stage2hd8} and~\ref{prop:stage3} for $d=8,9,10$) and describes how each is certified. The analytic content is in two places: a quadrature error bound for integrals of the profiles $\phi_\ell$ on a bounded interval (Subsection~\ref{sub:quadrature}), and tail bounds for the unbounded part that come from the envelope of Lemma~\ref{lem:profiles}(d) (Subsection~\ref{sub:tails}). A reader who accepts the three propositions may skip to Section~\ref{sub:low-close}. All integrals below are radial, $\int_0^\infty(\cdots)\,r^{d-1}\dd r$, that is, integrals over $\R^d$ divided by $S_d$; in particular $I(q)=M_q/S_d$, as in \eqref{eq:mdef}.}

\subsection{Arithmetic and the trusted base}\label{sub:arithmetic}
All bounds are computed with interval arithmetic, in which every arithmetic operation returns an interval containing the exact result. Stages~1 and~3 use the interval type of \texttt{mpmath}~1.3.0 at $220$ bits of precision; the scalar part of Stage~2 uses it at $100$ bits. Certified numbers pass from one stage to the next as decimal strings with $40$ digits after the point, rounded outward (lower bounds down, upper bounds up) from the exact binary endpoints. The curvature constant in Stage~2 is enclosed by the same code as on the circle (\texttt{cplus.py} with the interval library \texttt{fiv.py} on IEEE double precision, Appendix~\ref{circle:sub:arithmetic}): every endpoint is pushed one unit in the last place outward with \texttt{nextafter}, and non-integer powers with dyadic exponents are computed through correctly rounded square roots. The correctness of the certificate therefore rests on correct rounding of IEEE arithmetic and square roots, on the interval implementation of \texttt{mpmath}, and on the scripts themselves. Floating-point heuristics are used only to choose parameters, such as the value of $t$ in each box of Stage~2; they never enter a bound. The scripts are in \texttt{numerics/large\_q/hd/} for $d=4,\dots,7$ and in \texttt{numerics/large\_q/hd8/} for $d=8,9,10$; the second set uses the same quadrature engine and the same precisions (Subsection~\ref{sub:reproduce}).

\subsection{Integrals of the profiles on a bounded interval}\label{sub:quadrature}
Every certified integral has the form $\int_0^RF(\phi(r))\,r^{d-1}\,w(r)\dd r$ with $R\in\{15,30,60\}$, where either $w=1$ or $w=\phi_\ell^2$ with $2\le\ell\le8$, and $F(y)=|y|^c$ with $c\ge4$, $F(y)=y^2$, $F(y)=|y|^c$ with $3<c<4$, or $F(y)=y^4\log|y|$. In the first two cases $F$ is four times continuously differentiable. The third case occurs only for the anchor moments $I(Q/2)$ with $Q/2<4$ in dimensions eight and nine. The integral is enclosed as follows.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item \emph{Cells.} Split $[0,R]$ into cells of length $H=1/32$ with centers $c_i$.
\item \emph{Profile values at the centers.} At each center, $\phi_9(c_i)$ and $\phi_{10}(c_i)$ are computed from the power series of Lemma~\ref{lem:profiles}(b). The series is summed until its terms have begun to decrease in absolute value; from then on they decrease forever, because the ratio $(c_i/2)^2/((k+1)(\nu+k+1+\ell))$ of consecutive terms decreases in the summation index $k$, so the alternating remainder is bounded by the first omitted term. The lower degrees $\phi_8,\dots,\phi$ follow from the backward recurrence of Lemma~\ref{lem:profiles}(b), evaluated in interval arithmetic.
\item \emph{Derivatives at the centers.} $\phi_\ell'(c_i)=\frac\ell{c_i}\phi_\ell(c_i)-\phi_{\ell+1}(c_i)$, and the Taylor coefficients $a_n=\phi_\ell^{(n)}(c_i)/n!$, $n\le12$, follow from the differential equation of Lemma~\ref{lem:profiles}(b). Writing $r=c_i+s$ and comparing coefficients of $s^n$ gives
\[
 c_i^2(n+1)(n+2)a_{n+2}=-\Bigl[(n+1)c_i(2n+2\nu+1)a_{n+1}+\bigl(n(n+2\nu)+c_i^2-\ell(\ell+2\nu)\bigr)a_n+2c_ia_{n-1}+a_{n-2}\Bigr],
\]
with $a_{-1}=a_{-2}=0$.
\item \emph{Values at the Gauss nodes and derivative ranges.} The values of $\phi_\ell$ at the two Gauss nodes $c_i\pm H/(2\sqrt3)$ come from the Taylor polynomial of degree $12$ at $c_i$. The range of $\phi_\ell^{(k)}$, $k\le4$, over the whole cell comes from the Taylor polynomial of degree $8$ of $\phi_\ell^{(k)}$, evaluated on the interval $[-H/2,H/2]$. In both cases the remainder is bounded with $|\phi_\ell^{(j)}|\le1$ (Lemma~\ref{lem:profiles}(c)).
\item \emph{Quadrature.} On each cell the two-point Gauss--Legendre rule is applied to $g(r)=F(\phi(r))\,r^{d-1}\,w(r)$. Its error is $\frac{H^5}{4320}g^{(4)}(\xi)$ for some $\xi$ in the cell (\cite[3.5.19--3.5.21]{DLMF} with $n=2$, rescaled to a cell of length $H$). The range of $g^{(4)}$ over the cell is enclosed by composing the derivative ranges of step (4) with the interval derivatives of $F$ and of $r^{d-1}$, by the chain and product rules up to order four.
\item \emph{Integrands that are not $C^4$.} For $F(y)=y^4\log|y|$ the fourth derivative $24\log|y|+50$ is unbounded near $y=0$, and for $F(y)=|y|^c$ with $3<c<4$ the fourth derivative $c(c-1)(c-2)(c-3)|y|^{c-4}$ is. On the cells where the range of $\phi$ contains $0$ (there are $18$ such cells on $[0,60]$ for $d=4,\dots,7$ and $17$ for $d=8,9$), the cell integral is enclosed instead by $H$ times the product of the ranges of $F(\phi)$ and of $r^{d-1}$ over the cell; since the integrand is continuous, its integral over a cell of length $H$ lies in $H$ times its range. The range of $y^4\log|y|$ on an interval of $y$ in $[-1,1]$ uses that $s^4\log s$ decreases on $(0,e^{-1/4}]$, increases on $[e^{-1/4},1]$, and has minimum $-1/(4e)$; the range of $|y|^c$ uses that it increases in $|y|$. On the other cells $F$ is smooth on the range of $\phi$, and the rule of step (5) applies.
\item \emph{Negligible cells (Stage~3 for $d=8,9,10$).} When the upper bound for $|\phi|^cr^{d-1}$ over a cell, computed from the cell ranges of step (4), is below $10^{-60}$, the cell integral is enclosed by $[0,H\cdot\text{that bound}]$, because the integrand is nonnegative.
\end{enumerate}
The output is an interval containing $\int_0^RF(\phi)\,r^{d-1}w\dd r$. With $R=60$ the accumulated quadrature error for $\int_0^{60}\phi^4r^{d-1}\dd r$ is about $1.1\times10^{-8}$, $2.5\times10^{-8}$, $8.1\times10^{-8}$ and $3.4\times10^{-7}$ for $d=4,5,6,7$; it grows with $d$ through the weight $r^{d-1}$.

\subsection{Tails}\label{sub:tails}
For $r\ge R$, Lemma~\ref{lem:profiles}(d) gives $|\phi_\ell(r)|\le E_\ell(R)\,r^{-(d-1)/2}$. Integrating the resulting power bounds gives the following tails; each is used with $E_\ell(R)$ enclosed in interval arithmetic from its definition.
\begin{enumerate}[label=(E\arabic*),leftmargin=*]
\item\label{E1} \emph{Powers.} For $d\ge4$ and $c>2d/(d-1)$ put $\gamma=\frac{c(d-1)}2-d>0$. Then
\[
 \int_R^\infty|\phi|^cr^{d-1}\dd r\le E_0(R)^c\int_R^\infty r^{-c(d-1)/2+d-1}\dd r=E_0(R)^c\,\frac{R^{-\gamma}}\gamma .
\]
\item\label{T2} \emph{The logarithmic moment.} In each dimension the computation checks $E_0(60)\,60^{-(d-1)/2}<e^{-1/4}$, so $|\phi(r)|\le E_0r^{-(d-1)/2}<e^{-1/4}$ for $r\ge60$, where $E_0=E_0(60)$. The function $s\mapsto s^4|\log s|=-s^4\log s$ increases on $(0,e^{-1/4})$, because its derivative is $-s^3(4\log s+1)$. Hence, for $r\ge60$, $\phi^4|\log|\phi||\le E_0^4r^{-2(d-1)}\bigl(\frac{d-1}2\log r-\log E_0\bigr)$, and with $e_d=d-1$,
\[
 \int_{60}^\infty\phi^4\,|\log|\phi||\,r^{d-1}\dd r\le E_0^4\Bigl[\frac{e_d}2\,60^{-(e_d-1)}\Bigl(\frac{\log60}{e_d-1}+\frac1{(e_d-1)^2}\Bigr)-\log E_0\,\frac{60^{-(e_d-1)}}{e_d-1}\Bigr],
\]
using $\int_R^\infty r^{-e_d}\log r\dd r=R^{-(e_d-1)}\bigl(\frac{\log R}{e_d-1}+\frac1{(e_d-1)^2}\bigr)$.
\item\label{T3} \emph{Mixed moments.} For $c\ge2$, $\ell\ge2$ and $\gamma=\frac{(c+2)(d-1)}2-d>0$ (used with $c\in\{2,4\}$ for $d\le7$ and $c\in\{q_d-2,q_d\}$ for $d=8,9,10$),
\[
 \int_R^\infty|\phi|^c\phi_\ell^2\,r^{d-1}\dd r\le E_0(R)^cE_\ell(R)^2\,\frac{R^{-\gamma}}\gamma .
\]
\item\label{T4} \emph{Weighted suprema.} For $c\ge2$ and $r\ge R$ the exponent $(d-1)(1-c/2)$ is nonpositive. Thus
\[
 |\phi|^cr^{d-1}\le E_0(R)^cr^{(d-1)(1-c/2)}\le E_0(R)^cR^{(d-1)(1-c/2)}.
\]
For $c=2$ and $4$ the last bounds are $E_0(R)^2$ and $E_0(R)^4R^{-(d-1)}$, respectively.
\end{enumerate}

\subsection{Stage 1: the anchor and the spectral data}\label{sub:stage1}
\begin{proposition}[Stage 1]\label{prop:stage1}
For $d\in\{4,5,6,7\}$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item For every $q=4+\frac k{16}$, $0\le k\le32$, the moment $I(q)$ is enclosed in an interval of relative width at most $6\times10^{-4}$; for $q=4$ these intervals are given in Table~\ref{tab:stage1}.
\item $D_4$ and $e^{D_4}$ satisfy the lower bounds in Table~\ref{tab:stage1}.
\item For $2\le\ell\le8$ there are certified upper bounds $A_\ell$ and $B_\ell$ for the mixed moments
\[
 \int_0^\infty\phi^2\phi_\ell^2r^{d-1}\dd r,\qquad \int_0^\infty\phi^4\phi_\ell^2r^{d-1}\dd r.
\]
The bounds for $\ell=2$ are in Table~\ref{tab:stage1}; the others are smaller.
\item With $L=8$, the large-degree values of Lemma~\ref{lem:spectral} satisfy the bounds $A_{\ge9}$ and $B_{\ge9}$ in Table~\ref{tab:stage1}.
\end{enumerate}
\end{proposition}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{ccccc}
\toprule
 & $d=4$ & $d=5$ & $d=6$ & $d=7$\\
\midrule
$I(4)\ge$ & $1.6208064$ & $4.8469828$ & $18.4449459$ & $84.7382580$\\
$I(4)\le$ & $1.6217073$ & $4.8471080$ & $18.4449783$ & $84.7382718$\\
$D_4\ge$ & $-0.53456284$ & $-0.58910778$ & $-0.67564138$ & $-0.77252395$\\
$e^{D_4}\ge$ & $0.5859253$ & $0.5548220$ & $0.5088299$ & $0.4618459$\\
$A_2$ & $0.180696$ & $0.440719$ & $1.581017$ & $7.199992$\\
$B_2$ & $0.019450$ & $0.052253$ & $0.176367$ & $0.708445$\\
$A_{\ge9}$ & $0.036284$ & $0.032790$ & $0.047913$ & $0.099734$\\
$B_{\ge9}$ & $0.014271$ & $0.009590$ & $0.010461$ & $0.016315$\\
\bottomrule
\end{tabular}
\caption{Stage 1 outputs, rounded outward from the certified intervals. The moments $I(q)=M_q/S_d$ are radial integrals; $A_2,B_2$ are upper bounds for the degree-two mixed moments, and $A_{\ge9},B_{\ge9}$ are the large-degree values of Lemma~\ref{lem:spectral} with $L=8$.}\label{tab:stage1}
\end{table}

\begin{proof}
\begin{argument}
\step (a) The quadrature of Subsection~\ref{sub:quadrature} on $[0,60]$ gives the lower end of each enclosure; the upper end adds the tail \ref{E1} with $R=60$. The tail is largest at $q=4$, where it is about $9.0\times10^{-4}$, $1.25\times10^{-4}$, $3.2\times10^{-5}$ and $1.3\times10^{-5}$ for $d=4,5,6,7$; this, not the quadrature, sets the width of the enclosures.
\step (b) The quadrature gives an interval for $\int_0^{60}\phi^4\log|\phi|\,r^{d-1}\dd r$ with negative upper end, and \ref{T2} bounds the remaining tail by $5.79\times10^{-3}$, $9.71\times10^{-4}$, $2.89\times10^{-4}$ and $1.33\times10^{-4}$ for $d=4,5,6,7$. Subtracting the tail from the lower end gives a negative lower bound for the numerator of $D_4$, and dividing it by the lower bound for $I(4)$ from (a) gives a lower bound for $D_4$, because the numerator is negative and the denominator positive. The bounds for $e^{D_4}$ are interval exponentials of the bounds for $D_4$.
\step (c) The quadrature on $[0,60]$ plus the tail \ref{T3}.
\step (d) The suprema of $\phi^2r^{d-1}$ and $\phi^4r^{d-1}$ over $[0,60]$ are bounded by the maximum over the cells of the products of the cell ranges of $|\phi|^c$ and $r^{d-1}$; \ref{T4} bounds them on $[60,\infty)$. The resulting suprema are at most $2.8427$ and $1.1181$ for $d=4$, $10.643$ and $3.1127$ for $d=5$, $50.586$ and $11.045$ for $d=6$, and $291.34$ and $47.659$ for $d=7$. They are multiplied by the interval value of $\int_0^\infty\phi_9^2\dd r$ from the closed form of Lemma~\ref{lem:profiles}(e), which is at most $0.0127644$, $0.0030810$, $0.0009472$ and $0.0003424$ for $d=4,5,6,7$.
\gold{Certified by \texttt{stage1\_hd.py} with the engine \texttt{hdq.py}; for each $d$ the log is \texttt{stage1\_d$d$.out} and the data \texttt{stage1\_d$d$.json}. The displayed decimals are outward-rounded from the interval output.}
\end{argument}
\end{proof}

\narrative{Two independent checks were made, neither part of the certificate. First, \texttt{test\_hdq.py} compares the computed values $\phi_\ell(c)$, $\phi_\ell'(c)$ and $\phi_\ell''(c)$, $0\le\ell\le9$, at five points $c\in[0,60]$ with \texttt{scipy} values and finite differences. Second, \texttt{crosscheck.py} recomputes $I(q)$ at $q=4,\frac92,5,\frac{11}2,6$, the numerator of $D_4$, and the mixed moments for $\ell=2,3,8$ by adaptive floating-point quadrature on $[0,2000]$; in all four dimensions every floating-point value lies in the certified enclosure.}

\subsection{Stage 2: the Euler--Lagrange test fails above the anchor}\label{sub:stage2}
\begin{proposition}[Stage 2]\label{prop:stage2}
Let $d\in\{4,5,6,7\}$ and $4<q\le6$. If $(M_q/M_4)^{1/(q-4)}\le a<1$, there is $0<t\le a$ such that
\[
 \frac{1-a^{q-1}}{1-a}-1-t\,\frac{1-a^q}{1-a}\ >\ C^+_q(ta)\,t^{3-q}\,\lambda(q)\,(1+a).
\]
\end{proposition}

\begin{proof}
\begin{argument}
\step \emph{Monotone bounds on a box.} For $s>1$ and $0<a<1$ put $S_s(a)=(1-a^s)/(1-a)$. It increases in $s$ and in $a$, and $S_s(a)<s$ the proof of Proposition~\ref{circle:prop:stage2}. Let $[q_1,q_2]\times[a_1,a_2]$ be a box with $q_1\ge4$ and let $0<t\le a_1$. For all $(q,a)$ in the box with $a<1$, the left side minus the right side is at least
\[
 \mathrm{LB}=-1+S_{q_1-1}(a_1)-t\,\overline S-\overline C\,t^{3-q_2}\,\overline\Lambda\,(1+a_2),
\]
where $\overline S=S_{q_2}(a_2)$ if $a_2<1$ and $\overline S=q_2$ if $a_2=1$, and where $\overline C$ and $\overline\Lambda$ bound $C^+_q(v)$ and $\lambda(q)$ for $q\in[q_1,q_2]$ and $v\in[ta_1,ta_2]$. Here $t^{3-q}\le t^{3-q_2}$ because $t<1$.
\step \emph{The anchor on a strip.} The strips are $[q_1,q_2]=[4+\frac i{16},4+\frac{i+1}{16}]$, $0\le i\le31$. For $q$ in such a strip, Lemma~\ref{lem:anchor}(a) gives $(M_q/M_4)^{1/(q-4)}\ge e^{D_4}$, and, if $i\ge1$, also $(M_q/M_4)^{1/(q-4)}\ge(I(q_1)/I(4))^{1/(q_1-4)}$. The strip anchor is the larger of the certified lower bounds for these two quantities, the second computed from the lower bound for $I(q_1)$ and the upper bound for $I(4)$ of Proposition~\ref{prop:stage1}(a). The boxes of the strip cover $a$ from $\lfloor1024\cdot\text{anchor}\rfloor/1024$ to $1$; so every pair $(q,a)$ of the proposition lies in some box.
\step \emph{The spectral bound on a strip.} By Lemma~\ref{lem:spectral}, $\lambda(q)\le\max_{\ell}A_\ell^{1-\theta}B_\ell^\theta/I(q)$, with $\ell$ ranging over $2,\dots,8$ and the large-degree group. For each $\ell$, $A_\ell^{1-\theta}B_\ell^\theta=A_\ell(B_\ell/A_\ell)^\theta$ is monotone in $\theta$, so its maximum over $\theta\in[\frac{q_1-4}2,\frac{q_2-4}2]$ is attained at an endpoint; and $I(q)\ge I(q_2)$ because $|\phi|\le1$. So $\overline\Lambda=\max_\ell\max_{\theta\in\{\theta_1,\theta_2\}}A_\ell^{1-\theta}B_\ell^\theta$ divided by the lower bound for $I(q_2)$ works.
\step \emph{The curvature bound on a box.} $\overline C$ is computed as in the circle proof of Proposition~\ref{circle:prop:stage2}: by Lemma~\ref{lem:curvature} only $y\in(-1,2)$ matter; $[-1,2]$ is split into $3072$ cells and $[0,1]$ into $32$ pieces, and the integral formula of Lemma~\ref{lem:curvature}(b) is bounded with the monotonicity of $\Phi_q''$ from Lemma~\ref{lem:curvature}(a), uniformly in $q\in[q_1,q_2]$ and $v\in[ta_1,ta_2]$.
\step \emph{The covering.} Each strip is cut into boxes of height $\frac1{64}$ in $a$ (the last one ending at $1$). In each box a dyadic $t\le a_1$ with denominator $1024$ is chosen by a floating-point search, and $\mathrm{LB}>0$ is verified in interval arithmetic. No box needed to be subdivided. The results are in Table~\ref{tab:stage2}.
\gold{Certified by \path{stage2_hd.py}, with \path{cplus.py} and \path{fiv.py}. The dimension-specific logs and boxes are in the supplied archive's \path{numerics/large_q/hd/} directory. Monotonicity follows from the same scalar argument as on the circle.}
\end{argument}
\end{proof}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{cccccc}
\toprule
$d$ & boxes & smallest $\mathrm{LB}$ & on the box $q\in$, $a\in$ & its $t$, $\overline C$ & range of $t$\\
\midrule
$4$ & $750$ & $0.1176$ & $[4,65/16]$, $[599/1024,615/1024]$ & $5/32$, $0.353$ & $[0.132,0.292]$\\
$5$ & $842$ & $0.1593$ & $[65/16,33/8]$, $[571/1024,587/1024]$ & $77/512$, $0.336$ & $[0.119,0.299]$\\
$6$ & $945$ & $0.1094$ & $[73/16,37/8]$, $[546/1024,562/1024]$ & $53/256$, $0.275$ & $[0.115,0.307]$\\
$7$ & $1044$ & $0.0313$ & $[81/16,41/8]$, $[514/1024,530/1024]$ & $263/1024$, $0.234$ & $[0.115,0.314]$\\
\bottomrule
\end{tabular}
\caption{Stage 2. Every box of the covering has a certified positive lower bound $\mathrm{LB}$; the table records the smallest one and where it occurs. Every $\overline C$ is at most $0.374$.}\label{tab:stage2}
\end{table}

\narrative{The margins are much larger than on the circle, where the smallest lower bound was $1.2\times10^{-4}$: the anchors are lower, but the spectral constants near $q=4$ (about $0.09$--$0.12$) are comparable to the circle value near $q=6$, and the test has more room at the smaller exponent. The thinnest margin, in $d=7$, occurs near $q=5.1$, in the middle of the window rather than at its anchor end.}

\subsection{Stages 1 and 2 in dimensions eight to ten}\label{sub:stage12hd8}
\narrative{Three things change. The window starts at $q_d$ ($q_8=\frac{29}4$, $q_9=\frac{17}2$, $q_{10}=12$) instead of $4$. The anchor on each strip needs the moments $I(Q/2)$ at the lower exponents $Q=q_a-\delta$ of \eqref{eq:alphad}, some of which lie below $4$. The spectral bound interpolates between $q_d-2$ and $q_d$ instead of $2$ and $4$. The anchor must be high enough for the Euler--Lagrange test to fail above it, and it rises with $q$. The exponents $q_d$ were chosen after a floating-point scan of the anchor against the test, which is not part of the proof; in that scan the test already fails above the anchor at $q=7$ for $d=8$, at $q=8$ for $d=9$ and near $q=10.5$ for $d=10$, so the values of $q_d$ are not optimized.}

\begin{proposition}[Stage 1 for $d=8,9,10$]\label{prop:stage1hd8}
For $d\in\{8,9,10\}$, with $\Delta=\{\frac12,\frac58,\frac34,\frac78,1\}$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item For every $q=q_d+\frac k{16}$, $-1\le k\le32$, the moment $I(q)$ is enclosed in an interval of relative width at most $2\times10^{-7}$; for $q=q_d-\frac1{16},\,q_d,\,q_d+2$ these intervals are given in Table~\ref{tab:stage1hd8}.
\item For every $s=\frac12\bigl(q_d+\frac k{16}-\delta\bigr)$ with $0\le k\le31$ and $\delta\in\Delta$ there is a certified upper bound for $I(s)$; the one used on the first strip is in Table~\ref{tab:stage2hd8}.
\item For $2\le\ell\le8$ there are certified upper bounds $A_\ell$ and $B_\ell$ for $\int_0^\infty|\phi|^{q_d-2}\phi_\ell^2r^{d-1}\dd r$ and $\int_0^\infty|\phi|^{q_d}\phi_\ell^2r^{d-1}\dd r$; those for $\ell=2$ are in Table~\ref{tab:stage1hd8}, and the others are smaller.
\item With $q_0=q_d$ and $L=8$, the large-degree values of Lemma~\ref{lem:spectral} satisfy the bounds $A_{\ge9}$ and $B_{\ge9}$ in Table~\ref{tab:stage1hd8}.
\end{enumerate}
\end{proposition}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{cccc}
\toprule
 & $d=8$, $q_8=\frac{29}4$ & $d=9$, $q_9=\frac{17}2$ & $d=10$, $q_{10}=12$\\
\midrule
$I(q_d-\frac1{16})\in$ & $[55.2906730,\,55.2906745]$ & $[133.751201,\,133.751206]$ & $[127.913771,\,127.913782]$\\
$I(q_d)\in$ & $[53.5446791,\,53.5446805]$ & $[129.650222,\,129.650228]$ & $[124.758828,\,124.758840]$\\
$I(q_d+2)\in$ & $[21.5187909,\,21.5187919]$ & $[52.8205426,\,52.8205459]$ & $[59.5330978,\,59.5331052]$\\
$A_2$ & $1.060694$ & $1.839265$ & $0.8460640$\\
$B_2$ & $0.2467042$ & $0.4695736$ & $0.2897606$\\
$A_{\ge9}$ & $0.0141448$ & $0.0148001$ & $0.00607367$\\
$B_{\ge9}$ & $0.00493447$ & $0.00539500$ & $0.00277455$\\
\bottomrule
\end{tabular}
\caption{Stage 1 outputs for $d=8,9,10$, rounded outward from the certified intervals. Here $A_2,B_2$ bound the degree-two mixed moments with the exponents $q_d-2$ and $q_d$ of $|\phi|$, and $A_{\ge9},B_{\ge9}$ are the large-degree values of Lemma~\ref{lem:spectral} with $q_0=q_d$ and $L=8$.}\label{tab:stage1hd8}
\end{table}

\begin{proof}
\begin{argument}
\step (a) The quadrature of Subsection~\ref{sub:quadrature} on $[0,60]$, with $F(y)=|y|^q$ and $q\ge4$, gives the lower end of each enclosure; the upper end adds the tail \ref{E1} with $R=60$.
\step (b) For $s\ge4$ the enclosure is obtained as in (a). The exponents $s<4$ occur only for $d=8$ ($28$ of the $40$ distinct values of $s$) and $d=9$ ($8$ of $40$); for them the $17$ cells of $[0,60]$ on which the range of $\phi$ contains $0$ are enclosed by the rule of step (6) of Subsection~\ref{sub:quadrature}, and the other cells by the rule of step (5). On those other cells $|y|^s$ is smooth on the range of $\phi$, which does not contain $0$, and its fourth derivative $s(s-1)(s-2)(s-3)|y|^{s-4}$ is bounded there in interval arithmetic. The tail \ref{E1} with $R=60$ needs $s>2d/(d-1)$; this holds because $s\ge\frac12(q_d-1)$, which is $\frac{25}8>\frac{16}7$ for $d=8$, $\frac{15}4>\frac94$ for $d=9$ and $\frac{11}2>\frac{20}9$ for $d=10$. Only the upper ends are used.
\step (c) The quadrature on $[0,60]$ with $F(y)=|y|^c$, $c\in\{q_d-2,q_d\}$, and $w=\phi_\ell^2$, plus the tail \ref{T3}. Here $c\ge\frac{21}4$, so $F$ is four times continuously differentiable.
\step (d) As in Proposition~\ref{prop:stage1}(d), with \ref{T4} for $c=q_d-2$ and $c=q_d$. The suprema of $|\phi|^{q_d-2}r^{d-1}$ and $|\phi|^{q_d}r^{d-1}$ are at most $101.5052$ and $35.41047$ for $d=8$, $237.9567$ and $86.74143$ for $d=9$, and $203.2005$ and $92.82506$ for $d=10$. They are multiplied by the interval value of $\int_0^\infty\phi_9^2\dd r$, which is at most $1.393506\times10^{-4}$, $6.219627\times10^{-5}$ and $2.989003\times10^{-5}$ for $d=8,9,10$.
\gold{Certified by \texttt{stage1\_hd8.py}, which uses the quadrature engine \texttt{hdq.py} of dimensions four to seven; the enclosure of $I(q_d-\frac1{16})$ is added by \texttt{extra\_moment.py}. Both scripts, the logs \texttt{stage1\_d$d$.out} and the data files \texttt{stage1\_d$d$.json} are in the folder \texttt{numerics/large\_q/hd8/}. The scripts were written in the companion session and rerun from scratch in the supplied working record, with byte-identical data files (Subsection~\ref{sub:reproduce}).}
\end{argument}
\end{proof}

\begin{proposition}[Stage 2 for $d=8,9,10$]\label{prop:stage2hd8}
Let $d\in\{8,9,10\}$ and let $\alpha_d$ be the anchor \eqref{eq:alphad}. For every $q\in[q_d,q_d+2]$ and every $a\in[\alpha_d(q),1)$ there is $t\in(0,a]$ such that
\[
 \frac{1-a^{q-1}}{1-a}-1-t\,\frac{1-a^q}{1-a}\ >\ C^+_q(ta)\,t^{3-q}\,\lambda(q)\,(1+a).
\]
\end{proposition}

\begin{proof}
\begin{argument}
\step \emph{Notation for the strips.} For $0\le i\le31$ let $\Sigma_i=[q_d+\frac i{16},q_d+\frac{i+1}{16}]$ be the $i$-th strip, with left end $q_{a,i}=q_d+\frac i{16}$, and let $\alpha^{(i)}(q)$ be the right side of \eqref{eq:alphad} computed with $q_a=q_{a,i}$, for $q\in\Sigma_i$. By the definition of $\alpha_d$, every $q\in[q_d,q_d+2]$ lies in the strip $\Sigma_i$ whose index $i$ is the one used in \eqref{eq:alphad}, and $\alpha_d(q)=\alpha^{(i)}(q)$. (For $q$ a common end point of two strips this is the strip to its right, except at $q=q_d+2$.)
\step \emph{Monotone bounds on a box.} The first step of the proof of Proposition~\ref{prop:stage2} applies verbatim, because every box has $q_1\ge q_d>4$. So for a box $[q_1,q_2]\times[a_1,a_2]$ and $0<t\le a_1$, the quantity $\mathrm{LB}$ defined there, with $\overline C$ and $\overline\Lambda$ bounding $C^+_q(v)$ and $\lambda(q)$ for $q\in[q_1,q_2]$ and $v\in[ta_1,ta_2]$, is a lower bound for the left side minus the right side, for every $(q,a)$ in the box with $a<1$.
\step \emph{The anchor on a sub-strip.} Let $[u,v]\subset\Sigma_i$. Let $\ell_0$ be the certified lower bound for $\log I(q_{a,i})$ from Proposition~\ref{prop:stage1hd8}(a), and let $\underline\sigma=16\bigl(\ell_0-\log\overline I(q_{a,i}-\frac1{16})\bigr)$, where $\overline I(q_{a,i}-\frac1{16})$ is the certified upper bound for $I(q_{a,i}-\frac1{16})$. For $\delta\in\Delta$ let $\kappa_\delta$ be an upper bound for $\log\bigl(B(Q)^dI(Q/2)\bigr)$, $Q=q_{a,i}-\delta$, computed with the upper bound for $I(Q/2)$ from Proposition~\ref{prop:stage1hd8}(b). Then $\underline\sigma\le\sigma(q_{a,i})$, and for $q\in[u,v]$, where $q-q_{a,i}\ge0$ and $q-Q>0$,
\[
 g_\delta(q)=\frac{\ell_0+\underline\sigma\,(q-q_{a,i})-\kappa_\delta}{q-Q}
\]
is at most the exponent of the term $\delta$ in \eqref{eq:alphad}. Since $g_\delta(q)=\underline\sigma+(\ell_0-\kappa_\delta-\underline\sigma\delta)/(q-Q)$ is monotone in $q$, its minimum over $[u,v]$ is $\min\{g_\delta(u),g_\delta(v)\}$. The \emph{sub-strip anchor} is the interval lower bound for $\max_{\delta\in\Delta}\exp\bigl(\min\{g_\delta(u),g_\delta(v)\}\bigr)$; it is at most $\alpha^{(i)}(q)$ for every $q\in[u,v]$.
\step \emph{The spectral bound on a sub-strip.} By Lemma~\ref{lem:spectral} with $q_0=q_d$, Proposition~\ref{prop:stage1hd8}(c),(d), and the endpoint argument of the third step of the proof of Proposition~\ref{prop:stage2}, the numerator of $\lambda(q)$, $q\in[u,v]$, is at most the maximum of $A_\ell^{1-\theta}B_\ell^\theta$ over $\ell$ and over $\theta\in\{\frac{u-q_d}2,\frac{v-q_d}2\}\subset[0,1]$. The denominator satisfies $I(q)\ge I(v)$ because $I$ decreases ($|\phi|\le1$), and $I(v)$ is at least both the lower bound for $I(q_{a,i}+\frac1{16})$ and $\exp\bigl(\ell_0+\underline\sigma(v-q_{a,i})\bigr)$, the latter by the chord inequality in the last step of the proof of Lemma~\ref{lem:youngAnchor}. The larger of the two is used.
\step \emph{The curvature bound on a box.} $\overline C$ is computed as in Proposition~\ref{prop:stage2}.
\step \emph{The covering.} Each strip $\Sigma_i$ is first cut into boxes of height $\frac1{64}$ in $a$, from $\lfloor1024\,\underline\alpha_i\rfloor/1024$ to $1$, where $\underline\alpha_i$ is the sub-strip anchor of the whole strip. In each box a dyadic number $t$ with $\frac{32}{1024}\le t\le a_1$ is chosen by a floating-point search, and $\mathrm{LB}>0$ is verified in interval arithmetic. A box on which the verification fails is bisected, in $a$ if its height is at least a quarter of its width and in $q$ otherwise. For a box whose $q$-range $[u,v]$ is a proper part of its strip, the anchor and the spectral bound are recomputed on $[u,v]$ by the third and fourth steps, and the lower end of the box is raised to a dyadic number with denominator $2^{12}$ not exceeding the sub-strip anchor, when this is larger. The computation ends when every box is verified. For $d=8$ this took $21$ bisections and gave $869$ verified boxes; for $d=9$, $125$ bisections and $933$ boxes; for $d=10$, $731$ bisections and $1406$ boxes. No box lay entirely below its sub-strip anchor. The results are in Table~\ref{tab:stage2hd8}.
\step \emph{The boxes cover the claim.} For each $i$ the following holds throughout the computation: the boxes of $\Sigma_i$, verified or pending, cover every pair $(q,a)$ with $q\in\Sigma_i$ and $\alpha^{(i)}(q)\le a<1$. It holds at the start, because $\lfloor1024\,\underline\alpha_i\rfloor/1024\le\underline\alpha_i\le\alpha^{(i)}(q)$ for $q\in\Sigma_i$ by the third step. A bisection replaces a box by two boxes with the same union. Raising the lower end of a box with $q$-range $[u,v]$ removes only pairs with $a$ below the sub-strip anchor of $[u,v]$, hence below $\alpha^{(i)}(q)$. At the end every box is verified. Now let $q\in[q_d,q_d+2]$ and $\alpha_d(q)\le a<1$, and let $i$ be as in the first step. Then $(q,a)$ lies in a verified box $[q_1,q_2]\times[a_1,a_2]$ of $\Sigma_i$, and its $t$ satisfies $0<t\le a_1\le a$ and $\mathrm{LB}>0$, which by the second step is the claim.
\gold{Certified by \texttt{stage2\_hd8.py} with \texttt{cplus.py} and \texttt{elcheck.py} from \texttt{numerics/large\_q/}; for each $d$ the log is \texttt{stage2\_d$d$.out} and the boxes are in \texttt{stage2\_d$d$.json}. The supplied rerun gave identical output for $d=8,9$ and completed the run for $d=10$ for the first time (Subsection~\ref{sub:reproduce}). The covering argument of the last step is written here.}
\end{argument}
\end{proof}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{cccc}
\toprule
 & $d=8$ & $d=9$ & $d=10$\\
\midrule
first strip & $[\frac{29}4,\frac{117}{16}]$ & $[\frac{17}2,\frac{137}{16}]$ & $[12,\frac{193}{16}]$\\
best $\delta$, $Q=q_d-\delta$ & $\frac34$, $\frac{13}2$ & $\frac34$, $\frac{31}4$ & $\frac58$, $\frac{91}8$\\
$I(Q/2)\le$ & $948.80913$ & $3169.0047$ & $4079.9009$\\
$B(Q)^d\le$ & $0.090092183$ & $0.061753859$ & $0.039779740$\\
anchor on the first strip $\ge$ & $0.5359$ & $0.5775$ & $0.6564$\\
anchor on the last strip $\ge$ & $0.6377$ & $0.6448$ & $0.6967$\\
$\overline\Lambda$, first and last strip & $0.020451$, $0.012000$ & $0.014632$, $0.009278$ & $0.006953$, $0.005033$\\
verified boxes, bisections & $869$, $21$ & $933$, $125$ & $1406$, $731$\\
smallest $\mathrm{LB}$ & $1.8\times10^{-4}$ & $1.3\times10^{-4}$ & $7.1\times10^{-6}$\\
on the box $q\in$ & $[\frac{129}{16},\frac{65}8]$ & $[\frac{149}{16},\frac{299}{32}]$ & $[\frac{433}{32},\frac{867}{64}]$\\
\phantom{on the box }$a\in$ & $[\frac{151}{256},\frac{155}{256}]$ & $[\frac{2495}{4096},\frac{631}{1024}]$ & $[\frac{1411}{2048},\frac{2837}{4096}]$\\
its $t$, $\overline C$ & $\frac{447}{1024}$, $0.156$ & $\frac{499}{1024}$, $0.139$ & $\frac{77}{128}$, $0.126$\\
range of $t$ & $[\frac{45}{128},\frac{245}{512}]$ & $[\frac{211}{512},\frac{67}{128}]$ & $[\frac{543}{1024},\frac{39}{64}]$\\
\bottomrule
\end{tabular}
\caption{Stage 2 for $d=8,9,10$. The anchor on a strip is the certified sub-strip anchor of the whole strip, before rounding down to a multiple of $\frac1{1024}$. Every $\overline C$ is at most $0.238$.}\label{tab:stage2hd8}
\end{table}

\narrative{In dimensions eight and nine the margins are of the same size as on the circle (smallest lower bound $1.2\times10^{-4}$ there), and much smaller than in dimensions four to seven, although the anchors at the bottom of the windows, $0.5359$ and $0.5775$, are not lower than there. In dimension ten the margin is thinner still, $7.1\times10^{-6}$, and the covering needed $731$ bisections. As in $d=7$, the thinnest margins occur inside the windows, near $q=8.1$, $9.3$ and $13.5$. On every whole strip the best $\delta$ is $\frac34$ or $\frac58$.}

\subsection{Stage 3: the moment inequality}\label{sub:stage3}
\begin{proposition}[Stage 3]\label{prop:stage3}
Let $(d,P_d,q_d)$ be one of $(4,97,4)$, $(5,137,4)$, $(6,172,4)$, $(7,211,4)$, $(8,475,\frac{29}4)$, $(9,566,\frac{17}2)$, $(10,665,12)$. For every real $s\in[q_d,P_d-2]$, $(s+2d)M_{s+2}>(s+1)M_s$.
\end{proposition}

\begin{proof}
\begin{argument}
\step \emph{Monotonicity.} Since $|\phi|\le1$, $I(c)$ decreases in $c$. Hence for $s\in[s_1,s_2]$,
\[
 (s+2d)\,I(s+2)-(s+1)\,I(p)\ \ge\ (s_1+2d)\,I(s_2+2)-(s_2+1)\,I(s_1),
\]
and it suffices to certify that the right side is positive with a lower bound for $I(s_2+2)$ and an upper bound for $I(s_1)$. Multiplying by $S_d$ gives the statement for $M$.
\step \emph{Moments.} For dyadic $c\ge4$, $\int_0^R|\phi|^cr^{d-1}\dd r$ is enclosed by the quadrature of Subsection~\ref{sub:quadrature}. For $d\le7$, $R=60$ if $c<8$ and $R=30$ otherwise. For $d=8,9,10$, $R=60$ if $c<8$, $R=30$ if $8\le c<30$ and $R=15$ otherwise, and the negligible cells of step (7) of Subsection~\ref{sub:quadrature} are enclosed by the cheap rule. The lower bound for $I(c)$ is the lower end of this enclosure; the upper bound adds the tail \ref{E1} with the same $R$.
\step \emph{The covering.} Stage~3 starts from the intervals $[q_d+\frac k2,q_d+\frac{k+1}2]$, $k\ge0$, up to the first one that contains $P_d-2$, and bisects where needed. The results are in Table~\ref{tab:stage3}.
\gold{Certified by \texttt{stage3\_hd.py} for $d\le7$ and by \texttt{stage3\_hd8.py} for $d=8,9,10$ (in \texttt{numerics/large\_q/hd/} and \texttt{numerics/large\_q/hd8/}); for each $d$ the log is \texttt{stage3\_d$d$.out} and the data \texttt{stage3\_d$d$.json}.}
\end{argument}
\end{proof}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{cccccc}
\toprule
$d$ & range of $s$ & intervals & finest width & moment enclosures & smallest relative margin\\
\midrule
$4$ & $[4,95]$ & $190$ & $1/8$ & $200$ & $2.6\times10^{-3}$ on $[7.5,8]$\\
$5$ & $[4,135]$ & $273$ & $1/8$ & $284$ & $2.3\times10^{-3}$ on $[4.5,4.75]$\\
$6$ & $[4,170]$ & $351$ & $1/16$ & $368$ & $3.4\times10^{-3}$ on $[9.5,10]$\\
$7$ & $[4,209]$ & $452$ & $1/64$ & $487$ & $1.2\times10^{-3}$ on $[4.375,4.4375]$\\
$8$ & $[\frac{29}4,473]$ & $943$ & $1/8$ & $953$ & $3.2\times10^{-3}$ on $[7.5,7.75]$\\
$9$ & $[\frac{17}2,564]$ & $1121$ & $1/4$ & $1130$ & $1.2\times10^{-3}$ on $[8.5,8.75]$\\
$10$ & $[12,663]$ & $1308$ & $1/4$ & $1317$ & $5.7\times10^{-3}$ on $[15,15.5]$\\
\bottomrule
\end{tabular}
\caption{Stage 3. The relative margin of an interval $[s_1,s_2]$ is the certified lower bound for $\bigl((s_1+2d)I(s_2+2)-(s_2+1)I(s_1)\bigr)/\bigl((s_2+1)I(s_1)\bigr)$; it is smallest on coarse intervals, where the monotonicity step loses most.}\label{tab:stage3}
\end{table}

\subsection{Reproducibility}\label{sub:reproduce}
The scripts are in \path{numerics/large_q/hd/} of the supplementary archive, with a \texttt{README.md} giving the order of the stages; Stage~2 imports \texttt{cplus.py}, \texttt{fiv.py} and \texttt{elcheck.py} from the parent folder \texttt{numerics/large\_q/}. They were run on 9 December 2026 with Python~3.14.8, \texttt{mpmath}~1.3.0, \texttt{numpy}~2.5.5 and \texttt{scipy}~1.18.1 (the last only for the checks). For each dimension, Stage~1 (\texttt{stage1\_hd.py}) takes about three minutes after the Bessel data on $[0,60]$ have been tabulated and cached (\texttt{grid\_d$d$.pkl}, about $10$\,MB, not kept in the repository); Stage~2 (\texttt{stage2\_hd.py}) takes four to five minutes; Stage~3 (\texttt{stage3\_hd.py}) takes about eight, ten and thirteen minutes for $d=4,5,6$ and about one hundred minutes for $d=7$, where the bisection near $s=4$ needs many enclosures with $R=60$ (the four dimensions were run in parallel). The files \texttt{feas\_hd.py}, \texttt{feas2\_hd.py} and \texttt{kappa.py} are floating-point explorations and are not part of the certificate.

For $d=8,9,10$ the scripts are \texttt{stage1\_hd8.py}, \texttt{extra\_moment.py}, \texttt{stage2\_hd8.py} and \texttt{stage3\_hd8.py} in \texttt{numerics/large\_q/hd8/}, run in this order with the arguments $d$ and $q_d$ (as a fraction); they use \texttt{hdq.py} from \texttt{numerics/large\_q/hd/} and \texttt{cplus.py}, \texttt{elcheck.py} from \texttt{numerics/large\_q/}. They were written and first run in the companion session. On 9 December 2026 they were rerun in the supplied working record from scratch, in a fresh copy of the folders, with the interpreter and package versions above. For $d=8$ and $d=9$ all data files (\texttt{stage1\_d$d$.json}, \texttt{stage2\_d$d$.json}, \texttt{stage3\_d$d$.json}) are byte-identical to those of the companion run. For $d=10$, Stage~1 and Stage~3 are byte-identical, and Stage~2, which the companion run did not finish, completed with the results in Table~\ref{tab:stage2hd8}. The logs of the rerun are in the subfolder \texttt{rerun-2026-12-09/}. Running times, with the three dimensions in parallel: about six and a half minutes for Stage~1, including one minute of tabulation; four, five and a half, and seventeen minutes for Stage~2 in $d=8,9,10$; and about seven minutes for Stage~3. The files \texttt{feas\_hd8.py}, \texttt{ratio\_float.py} and \texttt{ratio\_threshold.py} are floating-point explorations and are not part of the certificate.

\FloatBarrier
\section{The low-degree circle bounds by contour rotation}\label{planar:sec:bessel}

The estimates for $A_k$ in the circle spectral bound (Lemma~\ref{circle:lem:spectral}) involve oscillatory integrals with only $r^{-2}$ decay. The planar proof note \cite[Section~6]{planar} obtains these bounds by rotating onto the imaginary axis. We reproduce the estimates used here so that this input does not require the separate sharp-circle proof. The remainder of that proof, including its peak deficit, is not needed for Theorem~\ref{thm:low}.

Each $J_m$ is the real part of the Hankel function $H^{(1)}_m=J_m+i Y_m$, which decays in the upper half-plane. If at least three of the six factors are replaced by Hankel functions, the product decays along every ray of the first quadrant, and the integral can be rotated onto the positive imaginary axis. There $J_m$ becomes the growing function $I_m$ and $H^{(1)}_m$ becomes the decaying function $K_m$, which are positive, so the resulting products are positive and can be compared term by term (the coefficients in the formula may carry signs). Algebra decides which combination of Hankel factors reproduces the product of real parts.

We use the following classical facts about Bessel functions of integer order $m\ge0$ (see Watson's treatise \cite{watson} or \cite[Chapter~10]{DLMF}). (a) $H^{(1)}_m$ is analytic in the open upper half-plane and continuous on its closure away from $0$; $J_m(z)=O(|z|^m)$, while $H^{(1)}_m(z)=O(|z|^{-m})$ for $m\ge1$ and $O(1+|\log|z||)$ for $m=0$, as $z\to0$ in the closed first quadrant. (b) Hankel's expansions give $|H^{(1)}_m(z)|\le c_m|z|^{-1/2}e^{-\operatorname{Im}z}$ and $|J_m(z)|\le c_m|z|^{-1/2}e^{\operatorname{Im}z}$ for $|z|\ge1$ in the closed first quadrant. (c) On the imaginary axis, $J_m(i y)=i^mI_m(y)$ and $H^{(1)}_m(i y)=\frac{2}{\pi}i^{-m-1}K_m(y)$ for $y>0$. (d) $I_m(r)=\sum_{j\ge0}(r/2)^{m+2j}/(j!(m+j)!)$, $K_0(r)=\int_0^\infty e^{-r\cosh v}\dd v$; both $I_m$ and $K_m$ solve $(r\partial_r)^2y=(m^2+r^2)y$; as $r\to0$, $K_m(r)\sim\frac12(m-1)!(2/r)^m$ for $m\ge1$ and $K_0(r)=\log(1/r)+O(1)$, $rK_0'(r)\to-1$; as $r\to\infty$, $I_m(r)\sim e^r/\sqrt{2\pi r}$ and $K_m(r)\sim\sqrt{\pi/(2r)}e^{-r}$, also after applying $r\partial_r$; and $I_{m-1}-I_{m+1}=(2m/r)I_m$.

\subsection{Rotation to the imaginary axis}\label{planar:sub:rotation}
\begin{lemma}[Imaginary-axis representation]\label{planar:lem:rotation}
Let $m_1,\ldots,m_5\ge0$ be integers and $n=m_1+\cdots+m_5$. Then
\begin{equation}\label{planar:eq:rotation}
 \int_0^\infty J_n\prod_{j=1}^5J_{m_j}\,r\dd r=\frac6{\pi^4}\int_0^\infty I_n\sum_{j=1}^5(-1)^{m_j}I_{m_j}\prod_{l\ne j}K_{m_l}\,r\dd r,
\end{equation}
both integrals converging absolutely.
\end{lemma}
\begin{proof}
\begin{argument}
\step For real $L$ and complex $W$ with $\Rea W=L$, writing $W=L+i Y$ and expanding shows
\[
 L^5=\tfrac52\Rea(L^2W^3)-\tfrac{15}8\Rea(LW^4)+\tfrac38\Rea(W^5):
\]
the coefficients of $L^5$, $L^3Y^2$, $LY^4$ on the right are $1$, $0$, $0$. Replace $L$ by $\sum_jt_jL_j$ and $W$ by $\sum_jt_jW_j$ with real $t_j$ and $\Rea W_j=L_j$, and take the coefficient of $t_1\cdots t_5$ divided by $5!$. With $L_j=J_{m_j}(r)$ and $W_j=H^{(1)}_{m_j}(r)$ on $(0,\infty)$ this gives
\[
 \prod_{j=1}^5J_{m_j}=\Rea\Big[\frac14\sum_{|S|=3}-\frac38\sum_{|S|=4}+\frac38\sum_{|S|=5}\Big]\prod_{j\notin S}J_{m_j}\prod_{j\in S}H^{(1)}_{m_j},
\]
the sums running over subsets $S\subset\{1,\ldots,5\}$; the coefficients are $\frac52\cdot\frac{2!3!}{5!}$, $\frac{15}8\cdot\frac{1!4!}{5!}$ and $\frac38$.
\step For each $S$ with $|S|\ge3$ consider the function
\begin{equation}\label{planar:eq:contour-integrand}
 zJ_n(z)\prod_{j\notin S}J_{m_j}(z)\prod_{j\in S}H^{(1)}_{m_j}(z),
\end{equation}
analytic in the open first quadrant and continuous on its closure away from $0$. By (a) and (b), its modulus is at most $c\,|z|\cdot|z|^{-3}e^{(6-2|S|)\operatorname{Im}z}\le c|z|^{-2}$ for $|z|\ge1$ in the closed first quadrant, because six Bessel factors appear, $|S|$ of them Hankel functions. Near $0$ it is at most $c|z|^{1+n+\sum_{j\notin S}m_j-\sum_{j\in S}m_j}(1+|\log|z||)^5\le c|z|(1+|\log|z||)^5$, since $n\ge\sum_{j\in S}m_j$. So the integrals of \eqref{planar:eq:contour-integrand} over the arcs $|z|=\varrho$ and $|z|=\epsilon$ of the quadrant tend to zero as $\varrho\to\infty$ and $\epsilon\to0$, and Cauchy's theorem shows that the integral of \eqref{planar:eq:contour-integrand} over $(0,\infty)$ equals $i$ times its integral along the positive imaginary axis, both absolutely convergent.
\step By (c), at $z=i y$ the function \eqref{planar:eq:contour-integrand} multiplied by $i$ equals
\[
 i^{2+n+\sum_{j\notin S}m_j-\sum_{j\in S}m_j-|S|}\Big(\frac2\pi\Big)^{|S|}\,y\,I_n(y)\prod_{j\notin S}I_{m_j}(y)\prod_{j\in S}K_{m_j}(y).
\] Since $n=\sum_jm_j$, the power of $i$ is $(-1)^{1+\sum_{j\notin S}m_j}i^{-|S|}$. For $|S|=3$ and $|S|=5$ this is purely imaginary and contributes nothing to the real part. For $|S|=4$, with $S$ the complement of $\{j\}$, it is $(-1)^{1+m_j}$. Multiplying the identity of the first step by $rJ_n(r)$, which is real, and integrating term by term, we get
\[
 \int_0^\infty J_n\prod_jJ_{m_j}\,r\dd r=-\frac38\Big(\frac2\pi\Big)^4\sum_{j=1}^5(-1)^{1+m_j}\int_0^\infty I_nI_{m_j}\prod_{l\ne j}K_{m_l}\,y\dd y,
\]
which is \eqref{planar:eq:rotation}.
\gold{This replaces \cite[Lemma~7.1]{zip}, which closes contours for the Legendre function of the second kind on the exterior rays $x>1$. The polarization identity and the coefficient $6/\pi^4$ are the same; in the plane the second solution is the Hankel function and the rotation goes to the imaginary axis directly, with no comparison between exterior Legendre solutions and modified Bessel functions.}
\end{argument}
\end{proof}

Taking $(m_j)=(0,0,0,0,0)$, $(0,0,0,0,m)$, and $(0,0,0,i,j)$ with $n=m$ and $n=i+j$:
\begin{equation}\label{planar:eq:three}
 \begin{aligned}
 \int_0^\infty J_0^6r\dd r&=\frac{30}{\pi^4}\int_0^\infty I_0^2K_0^4\,r\dd r,\\
 \int_0^\infty J_0^4J_m^2r\dd r&=\frac6{\pi^4}\int_0^\infty I_m\big(4I_0K_0^3K_m+(-1)^mI_mK_0^4\big)r\dd r,\\
 \int_0^\infty J_0^3J_iJ_jJ_{i+j}r\dd r&=\frac6{\pi^4}\int_0^\infty I_{i+j}K_0^2\big(3I_0K_iK_j+K_0\big[(-1)^iI_iK_j+(-1)^jI_jK_i\big]\big)r\dd r.
 \end{aligned}
\end{equation}

\subsection{How do \texorpdfstring{$I_m$}{I\_m} and \texorpdfstring{$K_m$}{K\_m} compare?}\label{planar:sub:IK}
In \eqref{planar:eq:three} the same-order product $I_mK_m$ and the mixed product $I_{i+j}K_iK_j$ must be bounded, and the cross terms in the cubic bracket must be compared with $I_0K_iK_j$. All three comparisons come from logarithmic derivatives in the variable $\log r$.

\begin{lemma}[Products of modified Bessel functions]\label{planar:lem:IK}
For integers $m\ge0$, $i,j\ge1$ and $r>0$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item $r\big(I_m'(r)K_m(r)-I_m(r)K_m'(r)\big)=1$;
\item $I_m(r)K_m(r)\le\big(m+\sqrt{m^2+r^2}\big)^{-1}$;
\item $I_m(r)K_0(r)\le I_0(r)K_m(r)$;
\item $I_{i+j}K_iK_j$ is nonincreasing in $r$ and bounded by $(i-1)!(j-1)!/(4(i+j)!)$;
\item $I_{m+2}\le I_m$; in particular $I_m\le I_2$ for even $m\ge2$.
\end{enumerate}
\end{lemma}
\begin{proof}
\begin{argument}
\step Write $D=r\partial_r$, so $D^2I_m=(m^2+r^2)I_m$ and $D^2K_m=(m^2+r^2)K_m$. The Wronskian $(DI_m)K_m-I_m(DK_m)$ has zero $D$-derivative, and its limit as $r\to0$ is $1$ by the small-argument behaviour in (d): for $m\ge1$ it is asymptotic to $2mI_mK_m\to1$, and for $m=0$, $DI_0\cdot K_0=O(r^2\log(1/r))$ and $-I_0DK_0\to1$. This is (i).
\step The logarithmic derivative $DI_m/I_m$ is nonnegative, tends to $m$ as $r\to0$, and satisfies the Riccati equation $D(DI_m/I_m)=m^2+r^2-(DI_m/I_m)^2$. Hence
\[
 D\Big(\sqrt{m^2+r^2}-\frac{DI_m}{I_m}\Big)+\Big(\sqrt{m^2+r^2}+\frac{DI_m}{I_m}\Big)\Big(\sqrt{m^2+r^2}-\frac{DI_m}{I_m}\Big)=\frac{r^2}{\sqrt{m^2+r^2}}\ge0 .
\]
Multiply by $\exp\int_1^r\big(\sqrt{m^2+\varrho^2}+DI_m(\varrho)/I_m(\varrho)\big)\dd\varrho/\varrho$, which is bounded on $(0,1]$ because the integrand is nonnegative. The product of this factor with $\sqrt{m^2+r^2}-DI_m/I_m$ is then nondecreasing in $r$ and tends to $0$ as $r\to0$, hence $DI_m/I_m\le\sqrt{m^2+r^2}$. In the same way $D(DI_m/I_m-m)+(DI_m/I_m+m)(DI_m/I_m-m)=r^2\ge0$ gives $DI_m/I_m\ge m$. For $K_m$, fix $r_0>0$. For $r\ge r_0$,
\[
 D\big(DK_m+\sqrt{m^2+r_0^2}\,K_m\big)-\sqrt{m^2+r_0^2}\big(DK_m+\sqrt{m^2+r_0^2}\,K_m\big)=(r^2-r_0^2)K_m\ge0,
\]
so $r^{-\sqrt{m^2+r_0^2}}\big(DK_m+\sqrt{m^2+r_0^2}\,K_m\big)$ is nondecreasing on $[r_0,\infty)$. It tends to zero as $r\to\infty$, hence it is nonpositive at $r_0$: $-DK_m(r_0)/K_m(r_0)\ge\sqrt{m^2+r_0^2}$. By (i), $1=I_mK_m\big(DI_m/I_m-DK_m/K_m\big)\ge I_mK_m\big(m+\sqrt{m^2+r^2}\big)$, which is (ii).
\step For (iii): $D\big((DI_m)I_0-I_m(DI_0)\big)=m^2I_mI_0\ge0$ and the bracket tends to $0$ as $r\to0$, so $DI_m/I_m\ge DI_0/I_0$. Also $D\big((DK_0)K_m-K_0(DK_m)\big)=-m^2K_0K_m\le0$ and the bracket tends to $0$ as $r\to\infty$, so $-DK_m/K_m\ge-DK_0/K_0$. Hence $\log\big(I_mK_0/(I_0K_m)\big)$ is nondecreasing; by the large-argument asymptotics its limit is $0$, so the quotient is at most $1$.
\step For (iv): the logarithmic $D$-derivative of $I_{i+j}K_iK_j$ is $DI_{i+j}/I_{i+j}+DK_i/K_i+DK_j/K_j\le\sqrt{(i+j)^2+r^2}-\sqrt{i^2+r^2}-\sqrt{j^2+r^2}\le0$ by the bounds of the second step; the inequality follows from $\sqrt{(i^2+r^2)(j^2+r^2)}\ge ij+r^2$. Its limit at $r=0$ is $\frac{(i-1)!(j-1)!\,2^{i+j-2}}{2^{i+j}(i+j)!}$ by (d). Part (v) is the recurrence in (d), whose right side is nonnegative.
\gold{The comparisons are those of \cite[\S7.3]{zip} (lower and upper solutions of the Riccati equation, two Wronskians, a mixed logarithmic derivative), applied directly to $I_m$ and $K_m$. The spherical versions needed an extra comparison with an exact spherical potential and the factors $\alpha_m$ and $\lambda^2=1+1/(12N^2)$; none of that is needed in the plane.}
\end{argument}
\end{proof}

\subsection{Which Bessel moments fix the margins?}\label{planar:sub:moments-bessel}
\begin{lemma}[Moments of products of $I_0$ and $K_0$]\label{planar:lem:bessel-moments}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item For $\alpha,\beta>0$,
\[
 K_0(\alpha r)K_0(\beta r)=\int_0^\infty K_0\big(r\sqrt{\alpha^2+\beta^2+2\alpha\beta\cosh v}\big)\dd v .
\]
\item $\int_0^\infty rK_0(\alpha r)K_0(\beta r)\dd r=\frac{\log(\alpha/\beta)}{\alpha^2-\beta^2}$ (read as $\frac1{2\alpha^2}$ at $\alpha=\beta$), and $\int_0^\infty rI_0(\alpha r)K_0(\beta r)\dd r=\frac1{\beta^2-\alpha^2}$ for $\beta>\alpha\ge0$.
\item $\int_0^\infty K_0^4r\dd r=\sum_{h\ge0}(2h+1)^{-3}$, $\int_0^\infty I_0K_0^3r\dd r=\pi^2/16$, and $\int_0^\infty I_0K_0^2r\dd r=\pi/(3\sqrt3)$.
\item The higher moments are
\[
\begin{aligned}
 \int_0^\infty K_0^4r^3\dd r&=\frac1{16}\Big(4\int_0^\infty K_0^4r\dd r-3\Big), &\qquad \int_0^\infty K_0^4r^5\dd r&=\frac1{64}\Big(28\int_0^\infty K_0^4r\dd r-27\Big),\\
 \int_0^\infty I_0K_0^3r^3\dd r&=\frac{\pi^2}{64}, &\qquad \int_0^\infty I_0K_0^3r^5\dd r&=\frac{7\pi^2}{256}.
\end{aligned}
\]
\item $\int_0^\infty K_0^4r^{2j+3}\dd r\le\frac{(j+1)^2}4\int_0^\infty K_0^4r^{2j+1}\dd r$ for $j\ge0$.
\item $1.0517<\int_0^\infty K_0^4r\dd r<1.0519$, $.0754<\int_0^\infty K_0^4r^3\dd r<.0755$, and $.0382<\int_0^\infty K_0^4r^5\dd r<.0384$.
\end{enumerate}
\end{lemma}
\begin{proof}
\begin{argument}
\step For (i), write $K_0(r)=\frac12\int_\R e^{-r\cosh t}\dd t$, multiply the two integrals, and substitute $t_1=t+v$, $t_2=t$. Since $\alpha\cosh(t+v)+\beta\cosh t=\sqrt{\alpha^2+\beta^2+2\alpha\beta\cosh v}\,\cosh(t+t_0)$ for some $t_0$ depending on $\alpha,\beta,v$, the $t$-integral is $2K_0$ of the displayed argument, and evenness in $v$ gives (i). For (ii), $(rF')'=\alpha^2rF$ for $F(r)=K_0(\alpha r)$ and likewise for $G(r)=K_0(\beta r)$, so $\big(r(F'G-FG')\big)'=(\alpha^2-\beta^2)rFG$. The bracket $r(F'G-FG')$ vanishes at infinity and tends to $\log(\beta/\alpha)$ at zero, because $rF'\to-1$, $rG'\to-1$ and $F-G\to\log(\beta/\alpha)$; integrating gives the first formula. The mixed formula is the same computation with $F=I_0(\alpha r)$, where the bracket tends to $1$ at zero and vanishes at infinity because $\beta>\alpha$.
\step For (iii), (i) with $\alpha=\beta=1$ gives $K_0(r)^2=2\int_0^\infty K_0(2r\cosh u)\dd u$. Squaring, (ii), and $\frac{\log x-\log y}{x-y}=\int_0^\infty\frac{\dd q}{(q+x)(q+y)}$ give
\[
 \int_0^\infty K_0^4r\dd r=\frac12\int_0^\infty\Big(\int_0^\infty\frac{\dd u}{q+\cosh^2u}\Big)^2\dd q=2\int_0^\infty\frac{y^2\dd y}{\sinh2y}=\sum_{h\ge0}\frac1{(2h+1)^3},
\]
using $\tanh u$ as variable in the inner integral (which becomes $y/(\sinh y\cosh y)$ after $q=\sinh^2y$) and expanding $1/\sinh2y=2\sum_he^{-2(2h+1)y}$. All integrands are positive, so the exchanges are justified. Next, two uses of (i) write $K_0^3$ as $2\int_0^\infty\!\int_0^\infty K_0(r\sqrt b)\dd u\dd v$ with $b=1+4\cosh u(\cosh u+\cosh v)$; (ii) gives $\int I_0K_0^3r\dd r=\frac12\iint\frac{\dd u\dd v}{\cosh u(\cosh u+\cosh v)}$, and symmetrizing in $u,v$ turns the integrand into $1/(2\cosh u\cosh v)$, so the value is $\frac14(\int_0^\infty\dd u/\cosh u)^2=\pi^2/16$. Finally $\int I_0K_0^2r\dd r=2\int_0^\infty\dd u/(4\cosh^2u-1)=2\int_0^1\dd\tau/(3+\tau^2)=\pi/(3\sqrt3)$.
\step For (iv), let $W$ be a solution of $(rW')'=rW$ on $(0,\infty)$; we use $W=K_0$ and $W=K_0+\epsilon I_0$. For integers $s\ge2$ and $0\le b\le4$, differentiating $r^sW^{4-b}(rW')^b$ with $W'=(rW')/r$ and $(rW')'=rW$, and integrating, gives
\begin{equation}\label{planar:eq:ibp-bessel}
 s\int_0^\infty r^{s-1}W^{4-b}(rW')^b\dd r+(4-b)\int_0^\infty r^{s-1}W^{3-b}(rW')^{b+1}\dd r+b\int_0^\infty r^{s+1}W^{5-b}(rW')^{b-1}\dd r=0 ,
\end{equation}
because $r^sW^{4-b}(rW')^b$ vanishes at both ends when $W=K_0$. For $W=K_0+\epsilon I_0$ every integrand is a polynomial in $\epsilon$, and \eqref{planar:eq:ibp-bessel} holds for the coefficients of $\epsilon^1$: the coefficient of $\epsilon^1$ in the differentiated function is the derivative of the coefficient of $\epsilon^1$ in $r^sW^{4-b}(rW')^b$, which contains one factor $I_0$ or $rI_0'$ and three decaying factors, so it is bounded by $e^{-2r}$ times a fixed power of $r$ at infinity and by $O(r^s|\log r|^4)$ at zero. Also $\big((rW')^4\big)'=4rW(rW')^3$; since $(rK_0')^4$ tends to $1$ at zero and to $0$ at infinity, while the coefficient of $\epsilon^1$ in $(rW')^4$ tends to $0$ at both ends,
\[
 \int_0^\infty rK_0(rK_0')^3\dd r=-\frac14.
\]
For $W=K_0+\epsilon I_0$, the coefficient of $\epsilon$ in $\int_0^\infty rW(rW')^3\dd r$ is zero. Now take $(s,b)=(s,0)$ for $s=2,4,6$; then $(2,1)$, $(2,2)$; then $(4,1)$, $(4,2)$, $(2,3)$, $(2,4)$. The first three give $\int r^{s-1}W^3(rW')=-\frac s4\int r^{s-1}W^4$. With these, $(2,1)$ and $(2,2)$ read
\[
 3\int rW^2(rW')^2=\int rW^4-\int r^3W^4,\qquad \int rW^2(rW')^2=\int r^3W^4-\int rW(rW')^3,
\]
hence $16\int r^3W^4=4\int rW^4+12\int rW(rW')^3$. The other four read
\[
\begin{aligned}
 3\int r^3W^2(rW')^2&=4\int r^3W^4-\int r^5W^4, \\
 \int r^3W(rW')^3&=-2\int r^3W^2(rW')^2+\frac32\int r^5W^4,\\
 \int r(rW')^4&=-2\int rW(rW')^3-3\int r^3W^2(rW')^2,\\
 \int r(rW')^4&=-2\int r^3W(rW')^3 ,
\end{aligned}
\]
and eliminating $\int r(rW')^4$, $\int r^3W(rW')^3$ and $\int r^3W^2(rW')^2$ gives $16\int r^5W^4=28\int r^3W^4+6\int rW(rW')^3$. For $W=K_0$ these read $16\int K_0^4r^3=4\int K_0^4r-3$ and $16\int K_0^4r^5=28\int K_0^4r^3-\frac32$, which are the two $K_0^4$ formulas. For the coefficients of $\epsilon^1$, where $\int r^kW^4$ contributes $4\int I_0K_0^3r^k$ and the last terms contribute nothing, they give $\int I_0K_0^3r^3=\frac14\int I_0K_0^3r$ and $\int I_0K_0^3r^5=\frac74\int I_0K_0^3r^3$, and (iii) gives the two mixed formulas.
\step For (v), (i) writes $K_0^4$ as a positive mixture of functions $K_0(\gamma r)$ with $\gamma\ge4$, since the argument in (i) is at least $\alpha+\beta$. Integration by parts with $(rK_0')'=rK_0$ gives $\int_0^\infty r^{2j+1}K_0(\gamma r)\dd r=4^j(j!)^2\gamma^{-2j-2}$, so for each mixture term the ratio of consecutive moments is $4(j+1)^2/\gamma^2\le(j+1)^2/4$.
\step For (vi), keep the terms $h\le3$ of $\sum(2h+1)^{-3}$. The function $(2h+1)^{-3}$ is convex and decreasing, so the remaining sum lies between $\int_4^\infty(2h+1)^{-3}\dd h+\frac12\cdot9^{-3}=\frac1{4\cdot81}+\frac1{2\cdot729}$ (trapezoids) and $\int_{7/2}^\infty(2h+1)^{-3}\dd h=\frac1{4\cdot64}$ (midpoints), while the terms $h\le3$ sum to $1+\frac1{27}+\frac1{125}+\frac1{343}$. This gives the first bracket, and (iv) gives the other two.
\gold{\cite[\S7.4]{zip}, where these moments of $K_0$ and $I_0K_0^3$ are proved in full; they were already Bessel-function facts there. The tail recursion (v) has the factor $(j+1)^2$ as in \cite[(7.11)]{zip}.}
\end{argument}
\end{proof}

\subsection{The mixed moments used in the starting interval}
\begin{lemma}\label{lem:circle-A}
For integer $k\ge2$, the constants $A_k$ of Lemma~\ref{circle:lem:spectral} bound $\int_0^\infty J_0^4J_k^2\,r\dd r$.
\end{lemma}
\begin{proof}
\begin{argument}
\step For even $m\ge2$ the second integral is at most $\int I_2^2K_0^4r\dd r$ by Lemma~\ref{planar:lem:IK}(v). Multiplying the two series of $I_2$, the coefficient of $r^{2j}$ in $I_2^2$ is $4^{-j}(2j)!/((j!)^2(j-2)!(j+2)!)$ for $j\ge2$, and it equals $1/64$ for $j=2$. By Lemma~\ref{planar:lem:bessel-moments}(v), consecutive terms of the resulting series for $\int I_2^2K_0^4r\dd r$ have ratio at most $\frac{(2j+2)(2j+1)}{16(j-1)(j+3)}\le\frac38$, the last inequality being $2(j+5)(j-2)\ge0$. So $\int I_2^2K_0^4r\dd r\le\frac{.0384}{64}\cdot\frac85=.00096$. For odd $m$ the second term is negative and is dropped.
\step In the middle identity of \eqref{planar:eq:three}, the term $4I_mK_m$ is at most $2/m$ by Lemma~\ref{planar:lem:IK}(ii). For $m=3$ the other term has negative sign; for $m\ge4$ its contribution is at most $0.00096$, from the preceding step, and $2/m\le1/2$. With $\int_0^\infty I_0K_0^3 r\dd r=\pi^2/16$, this gives the stated bounds for $m\ge3$.
\step For $m=2$ keep the $r$-dependence: Lemma~\ref{planar:lem:IK}(ii) gives $4I_2K_2\le4/(2+\sqrt{4+r^2})$, and
\[
 1-\frac{r^2}{16+2r^2}-\frac4{2+\sqrt{4+r^2}}=\frac{\big(\sqrt{4+r^2}-2\big)^3}{\big(2+\sqrt{4+r^2}\big)(16+2r^2)}\ge0 .
\] By Cauchy--Schwarz against the weight $I_0K_0^3r$, and Lemma~\ref{planar:lem:bessel-moments}(iv),
\[
 \int_0^\infty\frac{r^2}{16+2r^2}I_0K_0^3r\dd r\ge\frac{(\int I_0K_0^3r^3)^2}{16\int I_0K_0^3r^3+2\int I_0K_0^3r^5}=\frac1{78}\cdot\frac{\pi^2}{16}.
\]
Insert this gain and the bound $0.00096$ in the middle identity of \eqref{planar:eq:three} to obtain the stated bound for $m=2$.
\gold{The contour and moment comparisons are from the planar proof note \cite[Section~6]{planar}; the estimates use only its quadratic coefficients, not its sharp sixth-power theorem.}
\end{argument}
\end{proof}

\section{An alternative route through even exponents}\label{sec:motivation}

If sharp estimates are available at even exponents, can they be continued
to a real half-line? Here we record what the stability argument supplies
under a temporary sharp-even hypothesis. This subsection is not used in the main proofs. The lesson to retain is that controlling the full input interval is more useful than perturbing the exponent; return to the dimensional estimate in Section~\ref{sec:growth} for the consequences of this control. The
letter $n$ denotes an even output exponent, whereas $t$ remains an input
perturbation parameter.

\subsection{The initial programme: obtain discrete anchors, then make their neighborhoods meet}

Even output exponents are a natural place to begin. If $n=2k$, Plancherel
expresses $\norm{E f}_{2k}^{2k}$ as an $L^2$ norm of a convolution power.
Such identities underlie many sharp even-exponent results
\cite{Foschi,COeS,OeSQ}. They do not, by themselves, compare the sharp
constant at nearby non-even exponents. Nor should the low-dimensional
sharp theorems in these sources be read as a published all-dimensional
anchor family. Here the family is a starting hypothesis for the
exploration, to be removed from the final argument.

\Needspace{8\baselineskip}
To make that programme quantitative, we need a loss away from the
modulation family. For a unit input, let
\begin{equation}\label{eq:mot-deficit}
 D_s(f)=1-\frac{\norm{E f}_s^s}{M_s}.
\end{equation}
The stability needed is an inequality for every complex input, not merely
uniqueness of maximizers or a separation between critical values. A useful
target at the anchors is
\begin{equation}\label{eq:mot-even-stability}
 D_n(f)\ge\frac1{32}\min\{n\delta(f)^2,1\}
 \qquad(n\text{ sufficiently large and even}).
\end{equation}
The number $1/32$ is a sufficient coefficient, not the best stability
coefficient. It is also not a replacement for the $1/16$ in
Theorem~\ref{thm:stability}; the latter is the conclusion of the separate direct proof in Section~\ref{sec:proof-stability}.

Why use the clipped quantity $\min\{n\delta^2,1\}$? Near a modulation the
moment deficit has quadratic size $n\delta^2$, but a normalized moment
deficit is at most one. A global lower bound by a fixed positive multiple
of $n\delta^2$ is therefore the wrong target away from the modulation
family.

\subsection{How a sufficient even-exponent stability estimate emerges}

Searching for the best stability constant would introduce a new global
minimization problem, including possible splitting sequences. That is
more than the programme needs. The useful question is whether such
configurations can make a chosen stability quotient too small.

To formulate that question homogeneously, introduce the scalar-modulation
cone
\[
 \mathcal M=\{ce^{iy\cdot\omega}:c\in\C,\ y\in\R^d\}.
\]
If $\norm f_2=1$ and $a=\norm{E f}_\infty$, projection onto each unit
modulation gives
\begin{equation}\label{eq:mot-cone}
 x_f:=\operatorname{dist}(f,\mathcal M)^2
 =1-a^2=\frac{1+a}{2}\delta(f)^2.
\end{equation}
The squared-norm deficit, distinct from the moment deficit $D_n$, is
\[
 \Delta_n(f)=1-\frac{\norm{E f}_n^2}{M_n^{2/n}}.
\]
For $x_f>0$, we seek a reasonable lower bound for $\Delta_n(f)/x_f$,
not its exact infimum. The zero-distance case is a modulation.

Suppose that $Q=2\lfloor n/4\rfloor$ is one of the sharp even anchors.
Amplitude interpolation gives
\[
 \frac{\norm{E f}_n^2}{M_n^{2/n}}
 \le R_{Q,n}(1-x_f)^\lambda,
 \qquad R_{Q,n}=\left(\frac{M_Q}{M_n}\right)^{2/n},
 \quad\lambda=1-Q/n\ge\frac12.
\]
The comparison moment has the purely scalar asymptotic
\begin{equation}\label{eq:mot-profile}
 M_s\sim(2\pi d/s)^{d/2}\qquad(s\longrightarrow\infty).
\end{equation}
For orientation, the Bessel expansion gives
$\phi(z)=1-|z|^2/(2d)+O_d(|z|^4)$. Rescale by $z=y/\sqrt s$ and use the
local quadratic gap for Gaussian domination; the strict exterior gap and
one finite extension exponent make the remaining integral exponentially
small. This derives \eqref{eq:mot-profile} for the reference function only;
it does not assume a sharp inequality for arbitrary inputs at real $s$.
Consequently $n(R_{Q,n}-1)\to d\log2$. Concavity yields
\[
 \Delta_n(f)\ge\lambda R_{Q,n}x_f-(R_{Q,n}-1).
\]
Thus, with $L_d=d\log2+1$, a quotient smaller than $1/4$ forces
$x_f<4L_d/n$ for all sufficiently large anchors.

This is the relevant non-spreading conclusion. Splitting is not forbidden;
it simply cannot be harmful unless the input is already close to one
modulation. After placing an attained extension maximum at the origin,
that remaining input is
\[
 f=\frac{1+tg}{\sqrt{1+t^2}},\qquad
 t^2=\frac{x_f}{1-x_f},\qquad
 \norm g_2=1,\quad\int g\dd\mu=0,\quad
 \Ima\int\omega g\dd\mu=0.
\]
Only the imaginary first moments vanish. The local task is to control the
whole perturbation uniformly, even when $g$ is rough or highly oscillatory.

For even $n$, the numerator is a polynomial in $t$. Bounding its mixed
terms separately is wasteful: large terms can cancel, and evenness of $n$
does not eliminate every odd power of $t$. It is better to control the
whole power. Put $G=E g$. The estimate that emerges is
\begin{equation}\label{eq:mot-whole}
 H_n(t):=\frac1{M_n}\int|\phi+tG|^n
 \le1+\frac{K_d}{2}t^2\qquad(|t|\le\tau_d),
\end{equation}
with $K_d$ and the input radius $\tau_d>0$ independent of large $n$ and of
$g$. The curvature estimate in Proposition~\ref{prop:uniform} proves this
stronger fixed-neighborhood statement, including its real-exponent version.
For this exploration, first use only its restriction to even $n$.

\begin{proof}[The even-exponent stability calculation]
\begin{argument}
\step This calculation is conditional only on the exploratory even anchors and
the local estimate \eqref{eq:mot-whole}; it is not used in the proof of
Theorem~\ref{thm:stability}. We split the input according to $x_f$ and then
convert the squared-norm deficit back to the moment deficit.

\step Let $L_d=d\log2+1$. The preceding profile comparison gives
$R_{Q,n}-1\le L_d/n$ eventually. Since $R_{Q,n}\ge1$ and
$\lambda\ge1/2$,
\[
 \Delta_n(f)\ge\frac{x_f}{2}-\frac{L_d}{n}.
\]
Thus $x_f\ge4L_d/n$ gives $\Delta_n(f)\ge x_f/4$.

\step In the complementary range, the maximum alignment proved independently
in Lemma~\ref{lem:alignment} supplies the displayed coordinates, with
$t^2=x_f/(1-x_f)\le8L_d/n\le\tau_d^2$ for large $n$. If $x_f=0$,
Cauchy--Schwarz already identifies a unit modulation. Otherwise
\eqref{eq:mot-whole}, exact normalization, and concavity of the power
$2/n\le1$ give
\[
 \frac{\norm{E f}_n^2}{M_n^{2/n}}
 \le\frac{(1+K_dt^2/2)^{2/n}}{1+t^2}
 \le\frac{1+(K_d/n)t^2}{1+t^2}.
\]
For $n\ge2K_d$, this yields $\Delta_n(f)\ge x_f/2$.
The two ranges therefore establish the sufficient cone-distance estimate
\[
 \Delta_n(f)\ge\frac14x_f\ge\frac18\delta(f)^2.
\]
No assertion about the minimizing profile of the stability quotient is
needed. In particular, no splitting configuration has been excluded merely
by assumption.

\step To return to the moment deficit, keep the power exactly:
\[
 D_n(f)=1-(1-\Delta_n(f))^{n/2}
 \ge1-e^{-n\delta(f)^2/16}.
\]
Concavity on $0\le u\le1$ and monotonicity for $u\ge1$ give
\[
 1-e^{-u/16}\ge(1-e^{-1/16})\min\{u,1\}
 \ge\frac1{32}\min\{u,1\}.
\]
For the last inequality, $e^{1/16}\ge17/16$ implies
$1-e^{-1/16}\ge1/17>1/32$. This proves
\eqref{eq:mot-even-stability} for every complex unit input and every
sufficiently large even anchor.
\gold{Conditional calculation of the original manuscript, using a lower sharp even anchor and the independently proved whole-input-interval bound. This route is not needed for either large-exponent result.}
\end{argument}
\end{proof}

\subsection{A first continuation estimate is uniform, but its certified intervals do not meet}

The even stability estimate now supplies a positive margin. To preserve
sharpness when the exponent moves, an error must vanish at least
quadratically in the distance from modulations. An absolute exponent
variation bound alone cannot do that near an extremizer.

There is a crude calculation that does retain this distance factor.
Uniformly for $s\in[n-1,n+1]$, using the lower even anchor $Q$ above,
\begin{equation}\label{eq:mot-crude}
 |\partial_sD_s(f)|\le C_dn\delta(f)^2,
 \qquad |\partial_sD_s(f)|\le C_d/n.
\end{equation}
All exponent intervals here lie strictly above the available finite bound;
no endpoint boundedness is being inferred from stability. Combining the
two estimates according to whether $n\delta^2\le1$ or $n\delta^2\ge1$,
we may fix $A_d\ge1$, independent of the large even anchor, such that
\begin{equation}\label{eq:mot-uniform-cost}
 |\partial_sD_s(f)|\le A_d\min\{n\delta(f)^2,1\}
 \qquad(|s-n|\le1).
\end{equation}

Input derivatives in the following calculation are real derivatives on
the complex Hilbert space $L^2(\mu)$.

\begin{proof}[Why the crude exponent interval is uniform]
\begin{argument}
\step We justify both estimates in \eqref{eq:mot-crude}. Keep the lower even
$Q=2\lfloor n/4\rfloor$ fixed while $s\in[n-1,n+1]$. Sharpness at $Q$,
the bound $|E f|\le1$, and \eqref{eq:mot-profile} give
\[
 \int|E f|^s\le M_Q,\qquad
 \frac{M_Q}{M_s}\le C_d,\qquad s-Q\ge n/4
\]
for every sufficiently large even $n$. The elementary maximum
\[
 \sup_{0\le v\le1}v^\eta|\log v|=\frac1{e\eta}
 \qquad(\eta>0)
\]
controls all logarithmic terms, with continuous zero values at $v=0$.
It gives
\[
 -\frac{\dd}{\dd s}\int|E f|^s\le\frac{M_Q}{e(s-Q)},
 \qquad \kappa_s:=-\frac{M_s'}{M_s}
 \le\frac{M_Q}{e(s-Q)M_s}\le C_d/n.
\]
Differentiating the quotient in \eqref{eq:mot-deficit} now proves the
absolute bound $|\partial_sD_s(f)|\le C_d/n$. No sharp inequality at $s$
has been assumed.

\step To keep the distance factor, extend the raw normalized moment to arbitrary
inputs by
\[
 F_s(v)=\frac1{M_s}\int|E v|^s,\qquad v\in L^2(\mu).
\]
This expression does not divide by $\norm v_2^s$. On the input unit ball,
H\"older preserves both factors of the input direction $h$ and gives
\[
 \int|E v|^{s-2}|E h|^2\le M_Q\norm h_2^2,
\]
and the logarithmic maximum gives
\[
 \int|E v|^{s-2}|\log|E v||\,|E h|^2
 \le\frac{M_Q}{e(s-Q)}\norm h_2^2.
\]
Differentiate the ordinary complex-input Hessian of $F_s$ once in $s$.
The nonlogarithmic coefficients sum to at most $2s-1$, the logarithmic
coefficients to $s(s-1)$, and normalization contributes
$\kappa_s s(s-1)$. Therefore
\begin{align*}
 \bigl|\mathrm D^2\partial_sF_s(v)[h,h]\bigr|
 &\le\frac{M_Q}{M_s}\left\{2s-1+s(s-1)
 \left(\kappa_s+\frac1{e(s-Q)}\right)\right\}\norm h_2^2\\
 &\le C_dn\norm h_2^2.
\end{align*}
The same finite-$Q$ products justify the mixed derivatives on compact
exponent intervals above $Q$.

\step Finally let $u$ be a unit modulation and $h=f-u$. At $u=1$, the angular
mean of $Eh$ at radius $r$ is $\phi(r)\int h\,d\mu$. Inserting this into the
first derivative of the moment in the real direction $h$ gives
$\mathrm D F_s(1)[h]=s\Rea\int h\,d\mu$. Translation and phase give
$\mathrm D F_s(u)[h]=s\Rea\langle h,u\rangle$ at any unit modulation. Since
$F_s(u)=1$ for every $s$, differentiating in $s$ with $u,h$ fixed gives
\[
 \partial_sF_s(u)=0,\qquad
 \mathrm D\partial_sF_s(u)[h]=\Rea\langle h,u\rangle.
\]
The chord $u+th$ lies in the input unit ball, and its initial contribution
is exactly $\Rea\langle f-u,u\rangle=-\norm{f-u}_2^2/2$. Taylor's formula
and the mixed Hessian bound imply
\[
 |\partial_sD_s(f)|=|\partial_sF_s(f)|
 \le C_dn\norm{f-u}_2^2.
\]
Taking the infimum over unit modulations proves the distance-weighted
bound in \eqref{eq:mot-crude}. Using that bound when $n\delta^2\le1$ and
the absolute bound when $n\delta^2\ge1$ proves
\eqref{eq:mot-uniform-cost}, after fixing one sufficiently large $A_d\ge1$.
\gold{Conditional mixed derivative calculation of the original manuscript. The first variation on the unit chord gives a squared distance; the finite-$Q$ integrability pays for logarithms.}
\end{argument}
\end{proof}

Integrating the distance-weighted error from the stable anchor gives
\begin{equation}\label{eq:mot-short}
 |q-n|\le\varepsilon_d:=\frac1{64A_d}
 \quad\Longrightarrow\quad
 D_q(f)\ge\frac1{64}\min\{n\delta(f)^2,1\}.
\end{equation}
The radius is positive and uniform over all sufficiently large even
integers. It is an interval in the \emph{output exponent} $q$, not the
input interval $|t|\le\tau_d$ in \eqref{eq:mot-whole}.

Nevertheless, these certified intervals do not overlap: their centers are
two units apart, whereas $\varepsilon_d\le1/64$. This is a limitation of
the conservative continuation estimate, not evidence that sharpness fails
between the intervals or that larger intervals are impossible. Improving
the numerical stability coefficient alone does not remove the loss in
\eqref{eq:mot-crude}. The initial programme has not yet reached its goal.

\subsection{The decisive change: inspect the proof, not only the coefficient}

The useful question is now what more information the local argument
contains. A second variation at $t=0$ would not suffice, but
\eqref{eq:mot-whole} controls the entire fixed input interval. Its mechanism
is especially revealing. Maximum alignment gives
\[
 |G(z)|\le|z|,\qquad |\Rea G(z)|\le|z|^2/2.
\]
When $n=2k$, apply the scalar second-order bound for $v^k$ to
$u=\phi^2$ and $v=|\phi+tG|^2$. Angular averaging cancels the integrated
linear term. In the spatial core, the remaining terms are bounded by a
constant times
\[
 t^2\bigl(n|z|^2+n^2|z|^4\bigr)e^{-c_dn|z|^2}.
\]
Scaling by $\sqrt n$ and dividing by $M_n\ge c_dn^{-d/2}$ gives a constant
times $t^2$. On the exterior, a strict amplitude gap and one finite
extension bound pay the polynomial factors in $n$, again retaining $t^2$.
This is control of a nonlinear neighborhood, not merely an infinitesimal
Gaussian calculation.

At this point the apparent restriction to even integers disappears.
The scalar Taylor bound for $v^\alpha$ holds for every real
$\alpha\ge2$; it does not rely on a finite binomial expansion. Set
$\alpha=q/2$. The first-order cancellation must be written correctly as
\[
 \int\phi|\phi|^{q-2}\Rea G=0,
\]
not as a noninteger power $\phi^{q-1}$ where $\phi$ is negative. The core
and exterior estimates then remain uniform for every sufficiently large
real $q$. The same proof therefore gives \eqref{eq:mot-whole} with $n$
replaced by $q$.

One can already finish the anchor programme this way. Keep a single lower
even $Q=2\lfloor n/4\rfloor$ while $q$ ranges over $[n,2n]$. The profile
ratio $M_Q/M_q$ stays bounded by the scalar asymptotic
\eqref{eq:mot-profile}, since $q/Q\le4+o(1)$. Thus
$0\le (M_Q/M_q)^{2/q}-1\le C_d/q$ uniformly on the interval. The same
amplitude comparison gives
\[
 1-\frac{\norm{Ef}_q^2}{M_q^{2/q}}\ge\frac{1-a^2}{2}-\frac{C_d}{q},
\]
using $1-Q/q\ge1/2$. This suffices for $1-a^2\ge 4C_d/q$. In the other
range $t^2=(1-a^2)/a^2\le8C_d/q$ for large $q$, so the fixed real-power
local estimate applies. These intervals have length $n$, and
\[
 [n,2n]\cap[n+2,2n+4]=[n+2,2n]\ne\varnothing
 \qquad(n\ge2).
\]
Thus it is the stronger local proof, not the small fixed interval in
\eqref{eq:mot-short}, that supplies overlap. No assertion about the
optimal continuation radius is needed.

\subsection{The resulting dichotomy, and the direct proof we retain}

The exploration has revealed that even the sharp anchors can be removed.
The local estimate works on a fixed input neighborhood. Outside that
neighborhood the maximum modulus is separated from one, so an arbitrary
nonsharp finite bound supplies the factor $a^{q-Q_d}$. Its exponential
loss beats the polynomial size of $M_q$. The exact division for the formal
proof is therefore
\[
 \begin{cases}
 a\le(1+\tau_d^2)^{-1/2}:&\text{a fixed non-local amplitude loss},\\
 a\ge(1+\tau_d^2)^{-1/2}:&\text{an aligned input with }0\le t\le\tau_d.
 \end{cases}
\]
The first case is excluded by interpolation. In the second, numerator
growth is bounded by $K_dt^2/2$, while exact normalization gains a multiple
of $qt^2$. The case $a=1$ is the modulation family itself.

This is the strategy of the proof above: the exact second derivative in
the input parameter $t$ controls the whole power, without differentiating
a putative sharp constant in $q$.

Two divisions must remain distinct. Local and non-local above concern the
\emph{input's distance from modulations}. The spatial core and exterior
used to prove the local estimate concern the \emph{integration variable}
inside that one case. Likewise, a fixed neighborhood in $t$ is not a
fixed continuation interval in $q$. These distinctions explain both why
the initial interval calculation stalled and why the final direct proof
covers a whole real half-line.

\FloatBarrier


\begin{thebibliography}{99}
\bibitem{DLMF}
NIST Digital Library of Mathematical Functions,
\emph{NIST Digital Library of Mathematical Functions}, Chapters 3, 5, 10 and 18; formulas cited by equation number. \url{https://dlmf.nist.gov/}.

\bibitem{Foschi}
D.~Foschi,
\emph{Global maximizers for the sphere adjoint Fourier restriction inequality},
J. Funct. Anal. 268 (2015), no.~3, 690--702.
\href{https://arxiv.org/abs/1310.2510v3}{arXiv:1310.2510v3}.

\bibitem{COeS}
E.~Carneiro and D.~Oliveira e Silva,
\emph{Some sharp restriction inequalities on the sphere},
Int. Math. Res. Not. IMRN (2015), no.~17, 8233--8267.
\href{https://arxiv.org/abs/1404.1106}{arXiv:1404.1106}.

\bibitem{OeSQ}
D.~Oliveira e Silva and R.~Quilodr\'an,
\emph{Global maximizers for adjoint Fourier restriction inequalities on low
dimensional spheres},
J. Funct. Anal. 280 (2021), no.~7, 108825.
\href{https://arxiv.org/abs/1909.10230v2}{arXiv:1909.10230v2}.

\bibitem{CFOeST}
E.~Carneiro, D.~Foschi, D.~Oliveira e Silva, and C.~Thiele,
\emph{A sharp trilinear inequality related to Fourier restriction on the circle}.
\href{https://arxiv.org/abs/1509.06674v1}{arXiv:1509.06674v1}.

\bibitem{CS}
V.~Ciccone and M.~Sousa,
\emph{Global and local maximizers for some Fourier extension estimates on the sphere}.
\href{https://arxiv.org/abs/2312.07309v2}{arXiv:2312.07309v2}.

\bibitem{FOeS}
D.~Foschi and D.~Oliveira e Silva,
\emph{Some recent progress on sharp Fourier restriction theory}.
\href{https://arxiv.org/abs/1701.06895v1}{arXiv:1701.06895v1}.

\bibitem{NOT}
G.~Negro, D.~Oliveira e Silva, and C.~Thiele,
\emph{When does $e^{-|\tau|}$ maximize Fourier extension for a conic section?}
\href{https://arxiv.org/abs/2209.03916v1}{arXiv:2209.03916v1}.
\bibitem{COS}
E.~Carneiro, D.~Oliveira e Silva, and M.~Sousa,
\emph{Sharp mixed norm spherical restriction}.
\href{https://arxiv.org/abs/1710.10365}{arXiv:1710.10365}.

\bibitem{CNO}
E.~Carneiro, G.~Negro, and D.~Oliveira e Silva,
\emph{On sharp Fourier extension from spheres in arbitrary dimensions}.
\href{https://arxiv.org/abs/2410.23106v2}{arXiv:2410.23106v2}.

\bibitem{TangXu}
H.~Tang and Z.~Xu,
\emph{Sharp Fourier extension inequalities on $\mathbb S^2$ for all $q>4$},
preprint (2026). \href{https://arxiv.org/abs/2611.20898v2}{arXiv:2611.20898v2}.

\bibitem{Wang}
Y.~Wang, \emph{Sharp endpoint Stein--Tomas inequality on the circle},
preprint (2026). \href{https://arxiv.org/abs/2611.01318v2}{arXiv:2611.01318v2}.

\bibitem{Xu}
Z.~Xu, \emph{Sharp radial--angular mixed norm Fourier extension and global
stability on spheres}, preprint (2026).
\href{https://arxiv.org/abs/2610.19648v1}{arXiv:2610.19648v1}.

\bibitem{Tomas75}
P.~A. Tomas, \emph{A restriction theorem for the Fourier transform},
Bull. Amer. Math. Soc. 81 (1975), no.~2, 477--478.
\href{https://doi.org/10.1090/S0002-9904-1975-13790-6}{DOI}.

\bibitem{Stein93}
E.~M. Stein, \emph{Harmonic Analysis: Real-Variable Methods, Orthogonality,
and Oscillatory Integrals}, Princeton Mathematical Series, vol.~43,
Princeton University Press, Princeton, NJ, 1993, Chapter~VIII.

\bibitem{FVV}
L.~Fanelli, L.~Vega, and N.~Visciglia,
\emph{On the existence of maximizers for a family of restriction theorems},
Bull. Lond. Math. Soc. 43 (2011), no.~4, 811--817.
\href{https://arxiv.org/abs/1007.2063}{arXiv:1007.2063}.

\bibitem{ChristShao}
M.~Christ and S.~Shao, \emph{Existence of extremals for a Fourier
restriction inequality}, Anal. PDE 5 (2012), 261--312.
\href{https://arxiv.org/abs/1006.4319}{arXiv:1006.4319}.

\bibitem{ChristShaoPhase}
M.~Christ and S.~Shao, \emph{On the extremizers of an adjoint Fourier
restriction inequality}, Adv. Math. 230 (2012), 957--977.
\href{https://arxiv.org/abs/1006.4318}{arXiv:1006.4318}.

\bibitem{ShaoCircle}
S.~Shao, \emph{On existence of extremizers for the Tomas--Stein inequality
for $S^1$}, J. Funct. Anal. 270 (2016), no.~10, 3996--4038.
\href{https://arxiv.org/abs/1507.04302}{arXiv:1507.04302}.

\bibitem{FLS}
R.~L. Frank, E.~H. Lieb, and J.~Sabin,
\emph{Maximizers for the Stein--Tomas inequality}, Geom. Funct. Anal.
26 (2016), no.~4, 1095--1134.
\href{https://arxiv.org/abs/1603.07658}{arXiv:1603.07658}.

\bibitem{CNOweights}
E.~Carneiro, G.~Negro, and D.~Oliveira e Silva,
\emph{Stability of sharp Fourier restriction to spheres},
J. Fourier Anal. Appl. 30 (2024), article~70.
\href{https://arxiv.org/abs/2108.03412}{arXiv:2108.03412}.

\bibitem{OTZ}
D.~Oliveira e Silva, C.~Thiele, and P.~Zorin-Kranich,
\emph{Band-limited maximizers for a Fourier extension inequality on the circle},
Exp. Math. 31 (2022), no.~1, 192--198.
\href{https://arxiv.org/abs/1806.06605}{arXiv:1806.06605}.

\bibitem{Becker}
L.~Becker, \emph{Sharp Fourier extension for functions with localized
support on the circle}, Rev. Mat. Iberoam. 41 (2025), no.~6, 2145--2166.
\href{https://arxiv.org/abs/2304.02345}{arXiv:2304.02345}.

\bibitem{GoncalvesNegro}
F.~Gon\c calves and G.~Negro,
\emph{Local maximizers of adjoint Fourier restriction estimates for the cone,
paraboloid and sphere}, Anal. PDE 15 (2022), no.~4, 1097--1130.
\href{https://arxiv.org/abs/2003.11955}{arXiv:2003.11955}.

\bibitem{OW}
D.~Oliveira e Silva and B. Wro\'bel,
\emph{Dimension-free Fourier restriction inequalities}.
\href{https://arxiv.org/abs/2412.03942v3}{arXiv:2412.03942v3}.

\bibitem{OSSurvey}
D.~Oliveira e Silva, \emph{Sharp restriction theory},
Commun. Math. 32 (2024), no.~3, 119--170.
\href{https://doi.org/10.46298/cm.12415}{DOI}.

\bibitem{AH}
K.~Atkinson and W.~Han,
\emph{Spherical Harmonics and Approximations on the Unit Sphere: An Introduction},
Lecture Notes in Mathematics, vol.~2044, Springer, 2012.

\bibitem{AZ}
J.~Appell and P.~P.~Zabrejko,
\emph{Nonlinear Superposition Operators},
Cambridge University Press, 1990.

\bibitem{Barthe98}
F.~Barthe,
\emph{Optimal Young's inequality and its converse: a simple proof},
Geom. Funct. Anal. 8 (1998), no.~2, 234--242.
arXiv:math/9704210.

\bibitem{Beckner75}
W.~Beckner,
\emph{Inequalities in Fourier analysis},
Ann. of Math. (2) 102 (1975), no.~1, 159--182.

\bibitem{BL76}
H.~J.~Brascamp and E.~H.~Lieb,
\emph{Best constants in Young's inequality, its converse, and its generalization to more than three functions},
Adv. Math. 20 (1976), no.~2, 151--173.

\bibitem{circle}
\emph{Constants maximize the circle extension inequality at every real exponent $q\ge6$: an anchored Euler--Lagrange window and propagation by two},
research note, 9 December 2026; \texttt{large-q/} in the supplementary research archive.

\bibitem{MRS}
R.~Motta, J.~P.~G.~Ramos and M.~Sousa,
\emph{Sharp Fourier extension on spheres at large real exponents},
Hexagon preprint \href{https://hexagonmath.org/2612.00245v1}{2612.00245v1} (2026).

\bibitem{planar}
\emph{The sixth-power circle extension inequality, proved in the plane: a zero-curvature form of the zonal-harmonic argument},
research note, 8 December 2026; \texttt{planar/} in the supplementary research archive.

\bibitem{watson} G. N. Watson, \emph{A Treatise on the Theory of Bessel Functions}, 2nd ed., Cambridge University Press, 1944.

\bibitem{zip} \emph{Zonal harmonics at the sixth-norm endpoint. A uniform deficit and its circle limit}. Research note dated 8 December 2026, supplied as \texttt{circle-restriction-research(1).zip} (no byline); cited by section, equation and result number of its \texttt{standalone/manuscript.tex}.

\bibitem{FangQuartic}
Y.~Fang, \emph{The sharp unweighted $L^2$-to-$L^4$ Fourier extension inequality on $S^7$}, Zenodo preprint record (2026), \href{https://doi.org/10.5281/zenodo.24596364}{doi:10.5281/zenodo.24596364}.

\bibitem{HeQuartic}
Z.~He, \emph{Sharp unweighted quartic Fourier extension on spheres in every dimension}, Zenodo preprint record (2026), \href{https://doi.org/10.5281/zenodo.24803946}{doi:10.5281/zenodo.24803946}.
\end{thebibliography}
\end{document}